\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  10pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1.8cm]{geometry}
\usepackage{color}
\usepackage{fancyvrb}

\DefineVerbatimEnvironment{Highlighting}{Verbatim}{commandchars=\\\{\}}
\newenvironment{Shaded}{}{}

\newcommand{\AttributeTok}[1]{\textcolor[rgb]{0.49,0.56,0.16}{#1}}

\newcommand{\BuiltInTok}[1]{\textcolor[rgb]{0.00,0.50,0.00}{#1}}

\newcommand{\CommentTok}[1]{\textcolor[rgb]{0.38,0.63,0.69}{\textit{#1}}}

\newcommand{\ControlFlowTok}[1]{\textcolor[rgb]{0.00,0.44,0.13}{\textbf{#1}}}

\newcommand{\ExtensionTok}[1]{#1}

\newcommand{\KeywordTok}[1]{\textcolor[rgb]{0.00,0.44,0.13}{\textbf{#1}}}
\newcommand{\NormalTok}[1]{#1}
\newcommand{\OperatorTok}[1]{\textcolor[rgb]{0.40,0.40,0.40}{#1}}

\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\makeatletter
\def\fps@figure{htbp}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\makeatletter
\newbox\HAIbox
\newif\ifHAIopen
\def\HAIbold{b}\def\HAIboldx{bx}
\protected\def\HAIchar#1#2#3#4{%
  \leavevmode
  \ifHAIopen\else\ifnum#1=1 \else\hskip0pt plus .05em\relax\fi\fi
  \ifnum#1=2 \HAIopentrue\else\HAIopenfalse\fi
  \begingroup
  \ifx\f@series\HAIbold \def\HAIstyle{B}\def\HAIid{#3}%
  \else\ifx\f@series\HAIboldx \def\HAIstyle{B}\def\HAIid{#3}%
  \else \def\HAIstyle{R}\def\HAIid{#2}\fi\fi
  \edef\HAIkey{HAIglyph@\HAIstyle @\HAIid}%
  \ifcsname\HAIkey\endcsname\else
    \setbox\HAIbox=\hbox to \dimexpr #4pt/100\relax{\vrule width0pt height8.8pt depth1.2pt%
      \pdfliteral{BT /HC 9.9626 Tf <\HAIid> Tj ET}\hss}%
    \immediate\pdfxform resources{/Font << /HC \csname HAIfont\HAIstyle\endcsname\space >>}\HAIbox
    \expandafter\xdef\csname\HAIkey\endcsname{\the\pdflastxform}%
  \fi
  \dimen@=\f@size pt\dimen@=.095\dimen@
  \scalebox{\strip@pt\dimen@}{\pdfrefxform\csname\HAIkey\endcsname\relax}%
  \endgroup}
\makeatother
\begingroup\pdfcompresslevel=0
\immediate\pdfobj stream attr {/Length1 64444 /Filter [/ASCIIHexDecode /FlateDecode]} {%
...
6EE437C4%
>}
\edef\HAIfile{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /FontDescriptor /FontName /HAISUBR+HAISansSC /Flags 4 /FontBBox [-1000 -1000 2500 2000] /Ascent 880 /Descent -120 /StemV 80 /CapHeight 740 /ItalicAngle 0 /FontFile2 \HAIfile\space >>}
\edef\HAIdesc{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /CIDFontType2 /BaseFont /HAISUBR+HAISansSC /CIDSystemInfo << /Registry (Adobe) /Ordering (Identity) /Supplement 0 >> /CIDToGIDMap /Identity /DW 1000 /W [1 [1000] 2 [1000] 3 [1000] 4 [1000] 5 [1000] 6 [1000] 7 [1000] 8 [1000] 9 [1000] 10 [1000] 11 [1000] 12 [1000] 13 [1000] 14 [1000] 15 [1000] 16 [1000] 17 [1000] 18 [1000] 19 [1000] 20 [1000] 21 [1000] 22 [1000] 23 [1000] 24 [1000] 25 [1000] 26 [1000] 27 [1000] 28 [1000] 29 [1000] 30 [1000] 31 [1000] 32 [1000] 33 [1000] 34 [1000] 35 [1000] 36 [1000] 37 [1000] 38 [1000] 240 [1000] 39 [1000] 40 [1000] 41 [1000] 42 [1000] 43 [1000] 44 [1000] 45 [1000] 46 [1000] 47 [1000] 48 [1000] 49 [1000] 50 [1000] 51 [1000] 52 [1000] 53 [1000] 54 [1000] 55 [1000] 56 [1000] 57 [1000] 58 [1000] 59 [1000] 60 [1000] 61 [1000] 62 [1000] 63 [1000] 64 [1000] 65 [1000] 66 [1000] 67 [1000] 68 [1000] 236 [1000] 69 [1000] 70 [1000] 71 [1000] 72 [1000] 73 [1000] 74 [1000] 75 [1000] 76 [1000] 77 [1000] 78 [1000] 79 [1000] 80 [1000] 81 [1000] 82 [1000] 83 [1000] 84 [1000] 85 [1000] 86 [1000] 87 [1000] 88 [1000] 89 [1000] 90 [1000] 91 [1000] 92 [1000] 93 [1000] 94 [1000] 95 [1000] 96 [1000] 97 [1000] 98 [1000] 99 [1000] 100 [1000] 101 [1000] 102 [1000] 103 [1000] 104 [1000] 105 [1000] 106 [1000] 107 [1000] 108 [1000] 109 [1000] 110 [1000] 111 [1000] 112 [1000] 113 [1000] 114 [1000] 115 [1000] 116 [1000] 117 [1000] 118 [1000] 119 [1000] 120 [1000] 121 [1000] 122 [1000] 123 [1000] 124 [1000] 125 [1000] 126 [1000] 127 [1000] 128 [1000] 129 [1000] 130 [1000] 131 [1000] 132 [1000] 133 [1000] 134 [1000] 135 [1000] 136 [1000] 137 [1000] 138 [1000] 139 [1000] 140 [1000] 141 [1000] 142 [1000] 143 [1000] 144 [1000] 145 [1000] 146 [1000] 147 [1000] 148 [1000] 149 [1000] 150 [1000] 151 [1000] 152 [1000] 153 [1000] 154 [1000] 155 [1000] 156 [1000] 157 [1000] 158 [1000] 159 [1000] 160 [1000] 161 [1000] 162 [1000] 163 [1000] 164 [1000] 165 [1000] 166 [1000] 167 [1000] 168 [1000] 169 [1000] 170 [1000] 171 [1000] 172 [1000] 173 [1000] 174 [1000] 175 [1000] 176 [1000] 177 [1000] 178 [1000] 179 [1000] 180 [1000] 181 [1000] 182 [1000] 183 [1000] 184 [1000] 185 [1000] 186 [1000] 187 [1000] 188 [1000] 189 [1000] 190 [1000] 191 [1000] 192 [1000] 193 [1000] 194 [1000] 195 [1000] 196 [1000] 197 [1000] 198 [1000] 199 [1000] 200 [1000] 201 [1000] 202 [1000] 203 [1000] 204 [1000] 205 [1000] 206 [1000] 207 [1000] 208 [1000] 209 [1000] 210 [1000] 211 [1000] 212 [1000] 213 [1000] 214 [1000] 215 [1000] 216 [1000] 217 [1000] 218 [1000] 219 [1000] 220 [1000] 221 [1000] 222 [1000] 223 [1000] 224 [1000] 225 [1000] 226 [1000] 227 [1000] 228 [1000] 235 [1000] 229 [1000] 230 [1000] 231 [1000] 232 [1000] 233 [1000] 234 [1000] 237 [1000] 238 [1000] 239 [1000] 241 [1000] 242 [1000]] /FontDescriptor \HAIdesc\space >>}
\edef\HAIcid{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream { /CIDInit /ProcSet findresource begin 12 dict begin begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /HAIUCSR def /CMapType 2 def
1 begincodespacerange <0000> <FFFF> endcodespacerange
90 beginbfchar
<0001> <203B>
<0002> <3001>
<0003> <3002>
<0004> <4E00>
<0005> <4E01>
<0006> <4E0B>
<0007> <4E0D>
<0008> <4E0E>
<0009> <4E24>
<000A> <4E2A>
<000B> <4E2D>
<000C> <4E3A>
<000D> <4E3B>
<000E> <4E4B>
<000F> <4E5F>
<0010> <4E66>
<0011> <4E8C>
<0012> <4E8E>
<0013> <4E94>
<0014> <4EA4>
<0015> <4EBA>
<0016> <4ECD>
<0017> <4EE3>
<0018> <4EE5>
<0019> <4EF6>
<001A> <4F18>
<001B> <4F4D>
<001C> <4F5C>
<001D> <4F8B>
<001E> <4F9B>
<001F> <505A>
<0020> <5076>
<0021> <5148>
<0022> <5165>
<0023> <5168>
<0024> <516C>
<0025> <5173>
<0026> <5176>
<00F0> <5177>
<0027> <5185>
<0028> <51BB>
<0029> <51C6>
<002A> <51FA>
<002B> <5206>
<002C> <5217>
<002D> <5219>
<002E> <521B>
<002F> <5224>
<0030> <5230>
<0031> <524D>
<0032> <5340>
<0033> <534A>
<0034> <5355>
<0035> <5373>
<0036> <539F>
<0037> <53C2>
<0038> <53CA>
<0039> <53CD>
<003A> <53E3>
<003B> <53E5>
<003C> <53E6>
<003D> <53EA>
<003E> <53EF>
<003F> <53F7>
<0040> <5408>
<0041> <540C>
<0042> <540D>
<0043> <540E>
<0044> <547D>
<00EC> <5668>
<0045> <56DE>
<0046> <5728>
<0047> <578B>
<0048> <5904>
<0049> <590D>
<004A> <591A>
<004B> <5931>
<004C> <5947>
<004D> <5B50>
<004E> <5B57>
<004F> <5B58>
<0050> <5B64>
<0051> <5B78>
<0052> <5B9A>
<0053> <5B9E>
<0054> <5BB6>
<0055> <5BEB>
<0056> <5BF9>
<0057> <5BFC>
<0058> <5C0F>
endbfchar
90 beginbfchar
<0059> <5C1A>
<005A> <5C42>
<005B> <5D4C>
<005C> <5DE5>
<005D> <5DF2>
<005E> <5E2D>
<005F> <5E8F>
<0060> <5E95>
<0061> <5F0F>
<0062> <5F20>
<0063> <5F31>
<0064> <5F55>
<0065> <5F97>
<0066> <5FF5>
<0067> <600E>
<0068> <6027>
<0069> <610F>
<006A> <6210>
<006B> <6216>
<006C> <624B>
<006D> <624D>
<006E> <627E>
<006F> <628A>
<0070> <6301>
<0071> <6309>
<0072> <636E>
<0073> <63A5>
<0074> <63A8>
<0075> <63D0>
<0076> <6458>
<0077> <64B0>
<0078> <64DA>
<0079> <64EC>
<007A> <6539>
<007B> <653E>
<007C> <6574>
<007D> <6578>
<007E> <6587>
<007F> <65B9>
<0080> <65CF>
<0081> <65E0>
<0082> <65E5>
<0083> <65E9>
<0084> <660E>
<0085> <662F>
<0086> <66B4>
<0087> <6700>
<0088> <6709>
<0089> <671F>
<008A> <672A>
<008B> <672C>
<008C> <6743>
<008D> <6761>
<008E> <6784>
<008F> <679C>
<0090> <67E5>
<0091> <6807>
<0092> <6837>
<0093> <6838>
<0094> <683C>
<0095> <6848>
<0096> <6863>
<0097> <6A21>
<0098> <6B21>
<0099> <6BCF>
<009A> <6BD4>
<009B> <6CA1>
<009C> <6E2C>
<009D> <6E90>
<009E> <7167>
<009F> <732E>
<00A0> <7368>
<00A1> <7406>
<00A2> <7528>
<00A3> <7531>
<00A4> <754C>
<00A5> <7684>
<00A6> <76EE>
<00A7> <76F8>
<00A8> <78BC>
<00A9> <7ACB>
<00AA> <7AEF>
<00AB> <7B14>
<00AC> <7B2C>
<00AD> <7B5B>
<00AE> <7B7E>
<00AF> <7B97>
<00B0> <7BB1>
<00B1> <7BE9>
<00B2> <7D66>
endbfchar
62 beginbfchar
<00B3> <7EBF>
<00B4> <7EC8>
<00B5> <7ECF>
<00B6> <7ED3>
<00B7> <7EF4>
<00B8> <7F16>
<00B9> <7F3A>
<00BA> <7F51>
<00BB> <8005>
<00BC> <80CC>
<00BD> <80FD>
<00BE> <8207>
<00BF> <8655>
<00C0> <884C>
<00C1> <8865>
<00C2> <8907>
<00C3> <8981>
<00C4> <89C0>
<00C5> <89C1>
<00C6> <89C4>
<00C7> <8A66>
<00C8> <8B49>
<00C9> <8B70>
<00CA> <8BA4>
<00CB> <8BC1>
<00CC> <8BD1>
<00CD> <8BDD>
<00CE> <8BF4>
<00CF> <8D25>
<00D0> <8DD1>
<00D1> <8EAB>
<00D2> <8F93>
<00D3> <8FC7>
<00D4> <8FD1>
<00D5> <8FD4>
<00D6> <8FF0>
<00D7> <9009>
<00D8> <9010>
<00D9> <901A>
<00DA> <904E>
<00DB> <9078>
<00DC> <908A>
<00DD> <90E8>
<00DE> <90FD>
<00DF> <91CD>
<00E0> <9593>
<00E1> <9644>
<00E2> <9648>
<00E3> <9732>
<00E4> <9762>
<00EB> <985E>
<00E5> <9879>
<00E6> <987A>
<00E7> <987B>
<00E8> <9898>
<00E9> <9B54>
<00EA> <9ED8>
<00ED> <FF08>
<00EE> <FF09>
<00EF> <FF0C>
<00F1> <FF1A>
<00F2> <FF1B>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end }
\edef\HAIuni{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /Type0 /BaseFont /HAISUBR+HAISansSC-Identity-H /Encoding /Identity-H /DescendantFonts [\HAIcid] /ToUnicode \HAIuni\space >>}
\xdef\HAIfontR{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream attr {/Length1 64364 /Filter [/ASCIIHexDecode /FlateDecode]} {%
...
>}
\edef\HAIfile{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /FontDescriptor /FontName /HAISUBB+HAISansSC-Bold /Flags 4 /FontBBox [-1000 -1000 2500 2000] /Ascent 880 /Descent -120 /StemV 120 /CapHeight 740 /ItalicAngle 0 /FontFile2 \HAIfile\space >>}
\edef\HAIdesc{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /CIDFontType2 /BaseFont /HAISUBB+HAISansSC-Bold /CIDSystemInfo << /Registry (Adobe) /Ordering (Identity) /Supplement 0 >> /CIDToGIDMap /Identity /DW 1000 /W [1 [1000] 2 [1000] 3 [1000] 4 [1000] 5 [1000] 6 [1000] 7 [1000] 8 [1000] 9 [1000] 10 [1000] 11 [1000] 12 [1000] 13 [1000] 14 [1000] 15 [1000] 16 [1000] 17 [1000] 18 [1000] 19 [1000] 20 [1000] 21 [1000] 22 [1000] 23 [1000] 24 [1000] 25 [1000] 26 [1000] 27 [1000] 28 [1000] 29 [1000] 30 [1000] 31 [1000] 32 [1000] 33 [1000] 34 [1000] 35 [1000] 36 [1000] 37 [1000] 38 [1000] 240 [1000] 39 [1000] 40 [1000] 41 [1000] 42 [1000] 43 [1000] 44 [1000] 45 [1000] 46 [1000] 47 [1000] 48 [1000] 49 [1000] 50 [1000] 51 [1000] 52 [1000] 53 [1000] 54 [1000] 55 [1000] 56 [1000] 57 [1000] 58 [1000] 59 [1000] 60 [1000] 61 [1000] 62 [1000] 63 [1000] 64 [1000] 65 [1000] 66 [1000] 67 [1000] 68 [1000] 236 [1000] 69 [1000] 70 [1000] 71 [1000] 72 [1000] 73 [1000] 74 [1000] 75 [1000] 76 [1000] 77 [1000] 78 [1000] 79 [1000] 80 [1000] 81 [1000] 82 [1000] 83 [1000] 84 [1000] 85 [1000] 86 [1000] 87 [1000] 88 [1000] 89 [1000] 90 [1000] 91 [1000] 92 [1000] 93 [1000] 94 [1000] 95 [1000] 96 [1000] 97 [1000] 98 [1000] 99 [1000] 100 [1000] 101 [1000] 102 [1000] 103 [1000] 104 [1000] 105 [1000] 106 [1000] 107 [1000] 108 [1000] 109 [1000] 110 [1000] 111 [1000] 112 [1000] 113 [1000] 114 [1000] 115 [1000] 116 [1000] 117 [1000] 118 [1000] 119 [1000] 120 [1000] 121 [1000] 122 [1000] 123 [1000] 124 [1000] 125 [1000] 126 [1000] 127 [1000] 128 [1000] 129 [1000] 130 [1000] 131 [1000] 132 [1000] 133 [1000] 134 [1000] 135 [1000] 136 [1000] 137 [1000] 138 [1000] 139 [1000] 140 [1000] 141 [1000] 142 [1000] 143 [1000] 144 [1000] 145 [1000] 146 [1000] 147 [1000] 148 [1000] 149 [1000] 150 [1000] 151 [1000] 152 [1000] 153 [1000] 154 [1000] 155 [1000] 156 [1000] 157 [1000] 158 [1000] 159 [1000] 160 [1000] 161 [1000] 162 [1000] 163 [1000] 164 [1000] 165 [1000] 166 [1000] 167 [1000] 168 [1000] 169 [1000] 170 [1000] 171 [1000] 172 [1000] 173 [1000] 174 [1000] 175 [1000] 176 [1000] 177 [1000] 178 [1000] 179 [1000] 180 [1000] 181 [1000] 182 [1000] 183 [1000] 184 [1000] 185 [1000] 186 [1000] 187 [1000] 188 [1000] 189 [1000] 190 [1000] 191 [1000] 192 [1000] 193 [1000] 194 [1000] 195 [1000] 196 [1000] 197 [1000] 198 [1000] 199 [1000] 200 [1000] 201 [1000] 202 [1000] 203 [1000] 204 [1000] 205 [1000] 206 [1000] 207 [1000] 208 [1000] 209 [1000] 210 [1000] 211 [1000] 212 [1000] 213 [1000] 214 [1000] 215 [1000] 216 [1000] 217 [1000] 218 [1000] 219 [1000] 220 [1000] 221 [1000] 222 [1000] 223 [1000] 224 [1000] 225 [1000] 226 [1000] 227 [1000] 228 [1000] 235 [1000] 229 [1000] 230 [1000] 231 [1000] 232 [1000] 233 [1000] 234 [1000] 237 [1000] 238 [1000] 239 [1000] 241 [1000] 242 [1000]] /FontDescriptor \HAIdesc\space >>}
\edef\HAIcid{\the\pdflastobj\space 0 R}
\immediate\pdfobj stream { /CIDInit /ProcSet findresource begin 12 dict begin begincmap
/CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /HAIUCSB def /CMapType 2 def
1 begincodespacerange <0000> <FFFF> endcodespacerange
90 beginbfchar
<0001> <203B>
<0002> <3001>
<0003> <3002>
<0004> <4E00>
<0005> <4E01>
<0006> <4E0B>
<0007> <4E0D>
<0008> <4E0E>
<0009> <4E24>
<000A> <4E2A>
<000B> <4E2D>
<000C> <4E3A>
<000D> <4E3B>
<000E> <4E4B>
<000F> <4E5F>
<0010> <4E66>
<0011> <4E8C>
<0012> <4E8E>
<0013> <4E94>
<0014> <4EA4>
<0015> <4EBA>
<0016> <4ECD>
<0017> <4EE3>
<0018> <4EE5>
<0019> <4EF6>
<001A> <4F18>
<001B> <4F4D>
<001C> <4F5C>
<001D> <4F8B>
<001E> <4F9B>
<001F> <505A>
<0020> <5076>
<0021> <5148>
<0022> <5165>
<0023> <5168>
<0024> <516C>
<0025> <5173>
<0026> <5176>
<00F0> <5177>
<0027> <5185>
<0028> <51BB>
<0029> <51C6>
<002A> <51FA>
<002B> <5206>
<002C> <5217>
<002D> <5219>
<002E> <521B>
<002F> <5224>
<0030> <5230>
<0031> <524D>
<0032> <5340>
<0033> <534A>
<0034> <5355>
<0035> <5373>
<0036> <539F>
<0037> <53C2>
<0038> <53CA>
<0039> <53CD>
<003A> <53E3>
<003B> <53E5>
<003C> <53E6>
<003D> <53EA>
<003E> <53EF>
<003F> <53F7>
<0040> <5408>
<0041> <540C>
<0042> <540D>
<0043> <540E>
<0044> <547D>
<00EC> <5668>
<0045> <56DE>
<0046> <5728>
<0047> <578B>
<0048> <5904>
<0049> <590D>
<004A> <591A>
<004B> <5931>
<004C> <5947>
<004D> <5B50>
<004E> <5B57>
<004F> <5B58>
<0050> <5B64>
<0051> <5B78>
<0052> <5B9A>
<0053> <5B9E>
<0054> <5BB6>
<0055> <5BEB>
<0056> <5BF9>
<0057> <5BFC>
<0058> <5C0F>
endbfchar
90 beginbfchar
<0059> <5C1A>
<005A> <5C42>
<005B> <5D4C>
<005C> <5DE5>
<005D> <5DF2>
<005E> <5E2D>
<005F> <5E8F>
<0060> <5E95>
<0061> <5F0F>
<0062> <5F20>
<0063> <5F31>
<0064> <5F55>
<0065> <5F97>
<0066> <5FF5>
<0067> <600E>
<0068> <6027>
<0069> <610F>
<006A> <6210>
<006B> <6216>
<006C> <624B>
<006D> <624D>
<006E> <627E>
<006F> <628A>
<0070> <6301>
<0071> <6309>
<0072> <636E>
<0073> <63A5>
<0074> <63A8>
<0075> <63D0>
<0076> <6458>
<0077> <64B0>
<0078> <64DA>
<0079> <64EC>
<007A> <6539>
<007B> <653E>
<007C> <6574>
<007D> <6578>
<007E> <6587>
<007F> <65B9>
<0080> <65CF>
<0081> <65E0>
<0082> <65E5>
<0083> <65E9>
<0084> <660E>
<0085> <662F>
<0086> <66B4>
<0087> <6700>
<0088> <6709>
<0089> <671F>
<008A> <672A>
<008B> <672C>
<008C> <6743>
<008D> <6761>
<008E> <6784>
<008F> <679C>
<0090> <67E5>
<0091> <6807>
<0092> <6837>
<0093> <6838>
<0094> <683C>
<0095> <6848>
<0096> <6863>
<0097> <6A21>
<0098> <6B21>
<0099> <6BCF>
<009A> <6BD4>
<009B> <6CA1>
<009C> <6E2C>
<009D> <6E90>
<009E> <7167>
<009F> <732E>
<00A0> <7368>
<00A1> <7406>
<00A2> <7528>
<00A3> <7531>
<00A4> <754C>
<00A5> <7684>
<00A6> <76EE>
<00A7> <76F8>
<00A8> <78BC>
<00A9> <7ACB>
<00AA> <7AEF>
<00AB> <7B14>
<00AC> <7B2C>
<00AD> <7B5B>
<00AE> <7B7E>
<00AF> <7B97>
<00B0> <7BB1>
<00B1> <7BE9>
<00B2> <7D66>
endbfchar
62 beginbfchar
<00B3> <7EBF>
<00B4> <7EC8>
<00B5> <7ECF>
<00B6> <7ED3>
<00B7> <7EF4>
<00B8> <7F16>
<00B9> <7F3A>
<00BA> <7F51>
<00BB> <8005>
<00BC> <80CC>
<00BD> <80FD>
<00BE> <8207>
<00BF> <8655>
<00C0> <884C>
<00C1> <8865>
<00C2> <8907>
<00C3> <8981>
<00C4> <89C0>
<00C5> <89C1>
<00C6> <89C4>
<00C7> <8A66>
<00C8> <8B49>
<00C9> <8B70>
<00CA> <8BA4>
<00CB> <8BC1>
<00CC> <8BD1>
<00CD> <8BDD>
<00CE> <8BF4>
<00CF> <8D25>
<00D0> <8DD1>
<00D1> <8EAB>
<00D2> <8F93>
<00D3> <8FC7>
<00D4> <8FD1>
<00D5> <8FD4>
<00D6> <8FF0>
<00D7> <9009>
<00D8> <9010>
<00D9> <901A>
<00DA> <904E>
<00DB> <9078>
<00DC> <908A>
<00DD> <90E8>
<00DE> <90FD>
<00DF> <91CD>
<00E0> <9593>
<00E1> <9644>
<00E2> <9648>
<00E3> <9732>
<00E4> <9762>
<00EB> <985E>
<00E5> <9879>
<00E6> <987A>
<00E7> <987B>
<00E8> <9898>
<00E9> <9B54>
<00EA> <9ED8>
<00ED> <FF08>
<00EE> <FF09>
<00EF> <FF0C>
<00F1> <FF1A>
<00F2> <FF1B>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end }
\edef\HAIuni{\the\pdflastobj\space 0 R}
\immediate\pdfobj{<< /Type /Font /Subtype /Type0 /BaseFont /HAISUBB+HAISansSC-Bold-Identity-H /Encoding /Identity-H /DescendantFonts [\HAIcid] /ToUnicode \HAIuni\space >>}
\xdef\HAIfontB{\the\pdflastobj\space 0 R}
\endgroup
\DeclareUnicodeCharacter{203B}{\HAIchar{1}{0001}{0001}{1000}}% ※
\DeclareUnicodeCharacter{3001}{\HAIchar{1}{0002}{0002}{1000}\allowbreak{}}% 、
\DeclareUnicodeCharacter{3002}{\HAIchar{1}{0003}{0003}{1000}\allowbreak{}}% 。
\DeclareUnicodeCharacter{4E00}{\HAIchar{0}{0004}{0004}{1000}}% 一
\DeclareUnicodeCharacter{4E01}{\HAIchar{0}{0005}{0005}{1000}}% 丁
\DeclareUnicodeCharacter{4E0B}{\HAIchar{0}{0006}{0006}{1000}}% 下
\DeclareUnicodeCharacter{4E0D}{\HAIchar{0}{0007}{0007}{1000}}% 不
\DeclareUnicodeCharacter{4E0E}{\HAIchar{0}{0008}{0008}{1000}}% 与
\DeclareUnicodeCharacter{4E24}{\HAIchar{0}{0009}{0009}{1000}}% 两
\DeclareUnicodeCharacter{4E2A}{\HAIchar{0}{000A}{000A}{1000}}% 个
\DeclareUnicodeCharacter{4E2D}{\HAIchar{0}{000B}{000B}{1000}}% 中
\DeclareUnicodeCharacter{4E3A}{\HAIchar{0}{000C}{000C}{1000}}% 为
\DeclareUnicodeCharacter{4E3B}{\HAIchar{0}{000D}{000D}{1000}}% 主
\DeclareUnicodeCharacter{4E4B}{\HAIchar{0}{000E}{000E}{1000}}% 之
\DeclareUnicodeCharacter{4E5F}{\HAIchar{0}{000F}{000F}{1000}}% 也
\DeclareUnicodeCharacter{4E66}{\HAIchar{0}{0010}{0010}{1000}}% 书
\DeclareUnicodeCharacter{4E8C}{\HAIchar{0}{0011}{0011}{1000}}% 二
\DeclareUnicodeCharacter{4E8E}{\HAIchar{0}{0012}{0012}{1000}}% 于
\DeclareUnicodeCharacter{4E94}{\HAIchar{0}{0013}{0013}{1000}}% 五
\DeclareUnicodeCharacter{4EA4}{\HAIchar{0}{0014}{0014}{1000}}% 交
\DeclareUnicodeCharacter{4EBA}{\HAIchar{0}{0015}{0015}{1000}}% 人
\DeclareUnicodeCharacter{4ECD}{\HAIchar{0}{0016}{0016}{1000}}% 仍
\DeclareUnicodeCharacter{4EE3}{\HAIchar{0}{0017}{0017}{1000}}% 代
\DeclareUnicodeCharacter{4EE5}{\HAIchar{0}{0018}{0018}{1000}}% 以
\DeclareUnicodeCharacter{4EF6}{\HAIchar{0}{0019}{0019}{1000}}% 件
\DeclareUnicodeCharacter{4F18}{\HAIchar{0}{001A}{001A}{1000}}% 优
\DeclareUnicodeCharacter{4F4D}{\HAIchar{0}{001B}{001B}{1000}}% 位
\DeclareUnicodeCharacter{4F5C}{\HAIchar{0}{001C}{001C}{1000}}% 作
\DeclareUnicodeCharacter{4F8B}{\HAIchar{0}{001D}{001D}{1000}}% 例
\DeclareUnicodeCharacter{4F9B}{\HAIchar{0}{001E}{001E}{1000}}% 供
\DeclareUnicodeCharacter{505A}{\HAIchar{0}{001F}{001F}{1000}}% 做
\DeclareUnicodeCharacter{5076}{\HAIchar{0}{0020}{0020}{1000}}% 偶
\DeclareUnicodeCharacter{5148}{\HAIchar{0}{0021}{0021}{1000}}% 先
\DeclareUnicodeCharacter{5165}{\HAIchar{0}{0022}{0022}{1000}}% 入
\DeclareUnicodeCharacter{5168}{\HAIchar{0}{0023}{0023}{1000}}% 全
\DeclareUnicodeCharacter{516C}{\HAIchar{0}{0024}{0024}{1000}}% 公
\DeclareUnicodeCharacter{5173}{\HAIchar{0}{0025}{0025}{1000}}% 关
\DeclareUnicodeCharacter{5176}{\HAIchar{0}{0026}{0026}{1000}}% 其
\DeclareUnicodeCharacter{5177}{\HAIchar{0}{00F0}{00F0}{1000}}% 具
\DeclareUnicodeCharacter{5185}{\HAIchar{0}{0027}{0027}{1000}}% 内
\DeclareUnicodeCharacter{51BB}{\HAIchar{0}{0028}{0028}{1000}}% 冻
\DeclareUnicodeCharacter{51C6}{\HAIchar{0}{0029}{0029}{1000}}% 准
\DeclareUnicodeCharacter{51FA}{\HAIchar{0}{002A}{002A}{1000}}% 出
\DeclareUnicodeCharacter{5206}{\HAIchar{0}{002B}{002B}{1000}}% 分
\DeclareUnicodeCharacter{5217}{\HAIchar{0}{002C}{002C}{1000}}% 列
\DeclareUnicodeCharacter{5219}{\HAIchar{0}{002D}{002D}{1000}}% 则
\DeclareUnicodeCharacter{521B}{\HAIchar{0}{002E}{002E}{1000}}% 创
\DeclareUnicodeCharacter{5224}{\HAIchar{0}{002F}{002F}{1000}}% 判
\DeclareUnicodeCharacter{5230}{\HAIchar{0}{0030}{0030}{1000}}% 到
\DeclareUnicodeCharacter{524D}{\HAIchar{0}{0031}{0031}{1000}}% 前
\DeclareUnicodeCharacter{5340}{\HAIchar{0}{0032}{0032}{1000}}% 區
\DeclareUnicodeCharacter{534A}{\HAIchar{0}{0033}{0033}{1000}}% 半
\DeclareUnicodeCharacter{5355}{\HAIchar{0}{0034}{0034}{1000}}% 单
\DeclareUnicodeCharacter{5373}{\HAIchar{0}{0035}{0035}{1000}}% 即
\DeclareUnicodeCharacter{539F}{\HAIchar{0}{0036}{0036}{1000}}% 原
\DeclareUnicodeCharacter{53C2}{\HAIchar{0}{0037}{0037}{1000}}% 参
\DeclareUnicodeCharacter{53CA}{\HAIchar{0}{0038}{0038}{1000}}% 及
\DeclareUnicodeCharacter{53CD}{\HAIchar{0}{0039}{0039}{1000}}% 反
\DeclareUnicodeCharacter{53E3}{\HAIchar{0}{003A}{003A}{1000}}% 口
\DeclareUnicodeCharacter{53E5}{\HAIchar{0}{003B}{003B}{1000}}% 句
\DeclareUnicodeCharacter{53E6}{\HAIchar{0}{003C}{003C}{1000}}% 另
\DeclareUnicodeCharacter{53EA}{\HAIchar{0}{003D}{003D}{1000}}% 只
\DeclareUnicodeCharacter{53EF}{\HAIchar{0}{003E}{003E}{1000}}% 可
\DeclareUnicodeCharacter{53F7}{\HAIchar{0}{003F}{003F}{1000}}% 号
\DeclareUnicodeCharacter{5408}{\HAIchar{0}{0040}{0040}{1000}}% 合
\DeclareUnicodeCharacter{540C}{\HAIchar{0}{0041}{0041}{1000}}% 同
\DeclareUnicodeCharacter{540D}{\HAIchar{0}{0042}{0042}{1000}}% 名
\DeclareUnicodeCharacter{540E}{\HAIchar{0}{0043}{0043}{1000}}% 后
\DeclareUnicodeCharacter{547D}{\HAIchar{0}{0044}{0044}{1000}}% 命
\DeclareUnicodeCharacter{5668}{\HAIchar{0}{00EC}{00EC}{1000}}% 器
\DeclareUnicodeCharacter{56DE}{\HAIchar{0}{0045}{0045}{1000}}% 回
\DeclareUnicodeCharacter{5728}{\HAIchar{0}{0046}{0046}{1000}}% 在
\DeclareUnicodeCharacter{578B}{\HAIchar{0}{0047}{0047}{1000}}% 型
\DeclareUnicodeCharacter{5904}{\HAIchar{0}{0048}{0048}{1000}}% 处
\DeclareUnicodeCharacter{590D}{\HAIchar{0}{0049}{0049}{1000}}% 复
\DeclareUnicodeCharacter{591A}{\HAIchar{0}{004A}{004A}{1000}}% 多
\DeclareUnicodeCharacter{5931}{\HAIchar{0}{004B}{004B}{1000}}% 失
\DeclareUnicodeCharacter{5947}{\HAIchar{0}{004C}{004C}{1000}}% 奇
\DeclareUnicodeCharacter{5B50}{\HAIchar{0}{004D}{004D}{1000}}% 子
\DeclareUnicodeCharacter{5B57}{\HAIchar{0}{004E}{004E}{1000}}% 字
\DeclareUnicodeCharacter{5B58}{\HAIchar{0}{004F}{004F}{1000}}% 存
\DeclareUnicodeCharacter{5B64}{\HAIchar{0}{0050}{0050}{1000}}% 孤
\DeclareUnicodeCharacter{5B78}{\HAIchar{0}{0051}{0051}{1000}}% 學
\DeclareUnicodeCharacter{5B9A}{\HAIchar{0}{0052}{0052}{1000}}% 定
\DeclareUnicodeCharacter{5B9E}{\HAIchar{0}{0053}{0053}{1000}}% 实
\DeclareUnicodeCharacter{5BB6}{\HAIchar{0}{0054}{0054}{1000}}% 家
\DeclareUnicodeCharacter{5BEB}{\HAIchar{0}{0055}{0055}{1000}}% 寫
\DeclareUnicodeCharacter{5BF9}{\HAIchar{0}{0056}{0056}{1000}}% 对
\DeclareUnicodeCharacter{5BFC}{\HAIchar{0}{0057}{0057}{1000}}% 导
\DeclareUnicodeCharacter{5C0F}{\HAIchar{0}{0058}{0058}{1000}}% 小
\DeclareUnicodeCharacter{5C1A}{\HAIchar{0}{0059}{0059}{1000}}% 尚
\DeclareUnicodeCharacter{5C42}{\HAIchar{0}{005A}{005A}{1000}}% 层
\DeclareUnicodeCharacter{5D4C}{\HAIchar{0}{005B}{005B}{1000}}% 嵌
\DeclareUnicodeCharacter{5DE5}{\HAIchar{0}{005C}{005C}{1000}}% 工
\DeclareUnicodeCharacter{5DF2}{\HAIchar{0}{005D}{005D}{1000}}% 已
\DeclareUnicodeCharacter{5E2D}{\HAIchar{0}{005E}{005E}{1000}}% 席
\DeclareUnicodeCharacter{5E8F}{\HAIchar{0}{005F}{005F}{1000}}% 序
\DeclareUnicodeCharacter{5E95}{\HAIchar{0}{0060}{0060}{1000}}% 底
\DeclareUnicodeCharacter{5F0F}{\HAIchar{0}{0061}{0061}{1000}}% 式
\DeclareUnicodeCharacter{5F20}{\HAIchar{0}{0062}{0062}{1000}}% 张
\DeclareUnicodeCharacter{5F31}{\HAIchar{0}{0063}{0063}{1000}}% 弱
\DeclareUnicodeCharacter{5F55}{\HAIchar{0}{0064}{0064}{1000}}% 录
\DeclareUnicodeCharacter{5F97}{\HAIchar{0}{0065}{0065}{1000}}% 得
\DeclareUnicodeCharacter{5FF5}{\HAIchar{0}{0066}{0066}{1000}}% 念
\DeclareUnicodeCharacter{600E}{\HAIchar{0}{0067}{0067}{1000}}% 怎
\DeclareUnicodeCharacter{6027}{\HAIchar{0}{0068}{0068}{1000}}% 性
\DeclareUnicodeCharacter{610F}{\HAIchar{0}{0069}{0069}{1000}}% 意
\DeclareUnicodeCharacter{6210}{\HAIchar{0}{006A}{006A}{1000}}% 成
\DeclareUnicodeCharacter{6216}{\HAIchar{0}{006B}{006B}{1000}}% 或
\DeclareUnicodeCharacter{624B}{\HAIchar{0}{006C}{006C}{1000}}% 手
\DeclareUnicodeCharacter{624D}{\HAIchar{0}{006D}{006D}{1000}}% 才
\DeclareUnicodeCharacter{627E}{\HAIchar{0}{006E}{006E}{1000}}% 找
\DeclareUnicodeCharacter{628A}{\HAIchar{0}{006F}{006F}{1000}}% 把
\DeclareUnicodeCharacter{6301}{\HAIchar{0}{0070}{0070}{1000}}% 持
\DeclareUnicodeCharacter{6309}{\HAIchar{0}{0071}{0071}{1000}}% 按
\DeclareUnicodeCharacter{636E}{\HAIchar{0}{0072}{0072}{1000}}% 据
\DeclareUnicodeCharacter{63A5}{\HAIchar{0}{0073}{0073}{1000}}% 接
\DeclareUnicodeCharacter{63A8}{\HAIchar{0}{0074}{0074}{1000}}% 推
\DeclareUnicodeCharacter{63D0}{\HAIchar{0}{0075}{0075}{1000}}% 提
\DeclareUnicodeCharacter{6458}{\HAIchar{0}{0076}{0076}{1000}}% 摘
\DeclareUnicodeCharacter{64B0}{\HAIchar{0}{0077}{0077}{1000}}% 撰
\DeclareUnicodeCharacter{64DA}{\HAIchar{0}{0078}{0078}{1000}}% 據
\DeclareUnicodeCharacter{64EC}{\HAIchar{0}{0079}{0079}{1000}}% 擬
\DeclareUnicodeCharacter{6539}{\HAIchar{0}{007A}{007A}{1000}}% 改
\DeclareUnicodeCharacter{653E}{\HAIchar{0}{007B}{007B}{1000}}% 放
\DeclareUnicodeCharacter{6574}{\HAIchar{0}{007C}{007C}{1000}}% 整
\DeclareUnicodeCharacter{6578}{\HAIchar{0}{007D}{007D}{1000}}% 數
\DeclareUnicodeCharacter{6587}{\HAIchar{0}{007E}{007E}{1000}}% 文
\DeclareUnicodeCharacter{65B9}{\HAIchar{0}{007F}{007F}{1000}}% 方
\DeclareUnicodeCharacter{65CF}{\HAIchar{0}{0080}{0080}{1000}}% 族
\DeclareUnicodeCharacter{65E0}{\HAIchar{0}{0081}{0081}{1000}}% 无
\DeclareUnicodeCharacter{65E5}{\HAIchar{0}{0082}{0082}{1000}}% 日
\DeclareUnicodeCharacter{65E9}{\HAIchar{0}{0083}{0083}{1000}}% 早
\DeclareUnicodeCharacter{660E}{\HAIchar{0}{0084}{0084}{1000}}% 明
\DeclareUnicodeCharacter{662F}{\HAIchar{0}{0085}{0085}{1000}}% 是
\DeclareUnicodeCharacter{66B4}{\HAIchar{0}{0086}{0086}{1000}}% 暴
\DeclareUnicodeCharacter{6700}{\HAIchar{0}{0087}{0087}{1000}}% 最
\DeclareUnicodeCharacter{6709}{\HAIchar{0}{0088}{0088}{1000}}% 有
\DeclareUnicodeCharacter{671F}{\HAIchar{0}{0089}{0089}{1000}}% 期
\DeclareUnicodeCharacter{672A}{\HAIchar{0}{008A}{008A}{1000}}% 未
\DeclareUnicodeCharacter{672C}{\HAIchar{0}{008B}{008B}{1000}}% 本
\DeclareUnicodeCharacter{6743}{\HAIchar{0}{008C}{008C}{1000}}% 权
\DeclareUnicodeCharacter{6761}{\HAIchar{0}{008D}{008D}{1000}}% 条
\DeclareUnicodeCharacter{6784}{\HAIchar{0}{008E}{008E}{1000}}% 构
\DeclareUnicodeCharacter{679C}{\HAIchar{0}{008F}{008F}{1000}}% 果
\DeclareUnicodeCharacter{67E5}{\HAIchar{0}{0090}{0090}{1000}}% 查
\DeclareUnicodeCharacter{6807}{\HAIchar{0}{0091}{0091}{1000}}% 标
\DeclareUnicodeCharacter{6837}{\HAIchar{0}{0092}{0092}{1000}}% 样
\DeclareUnicodeCharacter{6838}{\HAIchar{0}{0093}{0093}{1000}}% 核
\DeclareUnicodeCharacter{683C}{\HAIchar{0}{0094}{0094}{1000}}% 格
\DeclareUnicodeCharacter{6848}{\HAIchar{0}{0095}{0095}{1000}}% 案
\DeclareUnicodeCharacter{6863}{\HAIchar{0}{0096}{0096}{1000}}% 档
\DeclareUnicodeCharacter{6A21}{\HAIchar{0}{0097}{0097}{1000}}% 模
\DeclareUnicodeCharacter{6B21}{\HAIchar{0}{0098}{0098}{1000}}% 次
\DeclareUnicodeCharacter{6BCF}{\HAIchar{0}{0099}{0099}{1000}}% 每
\DeclareUnicodeCharacter{6BD4}{\HAIchar{0}{009A}{009A}{1000}}% 比
\DeclareUnicodeCharacter{6CA1}{\HAIchar{0}{009B}{009B}{1000}}% 没
\DeclareUnicodeCharacter{6E2C}{\HAIchar{0}{009C}{009C}{1000}}% 測
\DeclareUnicodeCharacter{6E90}{\HAIchar{0}{009D}{009D}{1000}}% 源
\DeclareUnicodeCharacter{7167}{\HAIchar{0}{009E}{009E}{1000}}% 照
\DeclareUnicodeCharacter{732E}{\HAIchar{0}{009F}{009F}{1000}}% 献
\DeclareUnicodeCharacter{7368}{\HAIchar{0}{00A0}{00A0}{1000}}% 獨
\DeclareUnicodeCharacter{7406}{\HAIchar{0}{00A1}{00A1}{1000}}% 理
\DeclareUnicodeCharacter{7528}{\HAIchar{0}{00A2}{00A2}{1000}}% 用
\DeclareUnicodeCharacter{7531}{\HAIchar{0}{00A3}{00A3}{1000}}% 由
\DeclareUnicodeCharacter{754C}{\HAIchar{0}{00A4}{00A4}{1000}}% 界
\DeclareUnicodeCharacter{7684}{\HAIchar{0}{00A5}{00A5}{1000}}% 的
\DeclareUnicodeCharacter{76EE}{\HAIchar{0}{00A6}{00A6}{1000}}% 目
\DeclareUnicodeCharacter{76F8}{\HAIchar{0}{00A7}{00A7}{1000}}% 相
\DeclareUnicodeCharacter{78BC}{\HAIchar{0}{00A8}{00A8}{1000}}% 碼
\DeclareUnicodeCharacter{7ACB}{\HAIchar{0}{00A9}{00A9}{1000}}% 立
\DeclareUnicodeCharacter{7AEF}{\HAIchar{0}{00AA}{00AA}{1000}}% 端
\DeclareUnicodeCharacter{7B14}{\HAIchar{0}{00AB}{00AB}{1000}}% 笔
\DeclareUnicodeCharacter{7B2C}{\HAIchar{0}{00AC}{00AC}{1000}}% 第
\DeclareUnicodeCharacter{7B5B}{\HAIchar{0}{00AD}{00AD}{1000}}% 筛
\DeclareUnicodeCharacter{7B7E}{\HAIchar{0}{00AE}{00AE}{1000}}% 签
\DeclareUnicodeCharacter{7B97}{\HAIchar{0}{00AF}{00AF}{1000}}% 算
\DeclareUnicodeCharacter{7BB1}{\HAIchar{0}{00B0}{00B0}{1000}}% 箱
\DeclareUnicodeCharacter{7BE9}{\HAIchar{0}{00B1}{00B1}{1000}}% 篩
\DeclareUnicodeCharacter{7D66}{\HAIchar{0}{00B2}{00B2}{1000}}% 給
\DeclareUnicodeCharacter{7EBF}{\HAIchar{0}{00B3}{00B3}{1000}}% 线
\DeclareUnicodeCharacter{7EC8}{\HAIchar{0}{00B4}{00B4}{1000}}% 终
\DeclareUnicodeCharacter{7ECF}{\HAIchar{0}{00B5}{00B5}{1000}}% 经
\DeclareUnicodeCharacter{7ED3}{\HAIchar{0}{00B6}{00B6}{1000}}% 结
\DeclareUnicodeCharacter{7EF4}{\HAIchar{0}{00B7}{00B7}{1000}}% 维
\DeclareUnicodeCharacter{7F16}{\HAIchar{0}{00B8}{00B8}{1000}}% 编
\DeclareUnicodeCharacter{7F3A}{\HAIchar{0}{00B9}{00B9}{1000}}% 缺
\DeclareUnicodeCharacter{7F51}{\HAIchar{0}{00BA}{00BA}{1000}}% 网
\DeclareUnicodeCharacter{8005}{\HAIchar{0}{00BB}{00BB}{1000}}% 者
\DeclareUnicodeCharacter{80CC}{\HAIchar{0}{00BC}{00BC}{1000}}% 背
\DeclareUnicodeCharacter{80FD}{\HAIchar{0}{00BD}{00BD}{1000}}% 能
\DeclareUnicodeCharacter{8207}{\HAIchar{0}{00BE}{00BE}{1000}}% 與
\DeclareUnicodeCharacter{8655}{\HAIchar{0}{00BF}{00BF}{1000}}% 處
\DeclareUnicodeCharacter{884C}{\HAIchar{0}{00C0}{00C0}{1000}}% 行
\DeclareUnicodeCharacter{8865}{\HAIchar{0}{00C1}{00C1}{1000}}% 补
\DeclareUnicodeCharacter{8907}{\HAIchar{0}{00C2}{00C2}{1000}}% 複
\DeclareUnicodeCharacter{8981}{\HAIchar{0}{00C3}{00C3}{1000}}% 要
\DeclareUnicodeCharacter{89C0}{\HAIchar{0}{00C4}{00C4}{1000}}% 觀
\DeclareUnicodeCharacter{89C1}{\HAIchar{0}{00C5}{00C5}{1000}}% 见
\DeclareUnicodeCharacter{89C4}{\HAIchar{0}{00C6}{00C6}{1000}}% 规
\DeclareUnicodeCharacter{8A66}{\HAIchar{0}{00C7}{00C7}{1000}}% 試
\DeclareUnicodeCharacter{8B49}{\HAIchar{0}{00C8}{00C8}{1000}}% 證
\DeclareUnicodeCharacter{8B70}{\HAIchar{0}{00C9}{00C9}{1000}}% 議
\DeclareUnicodeCharacter{8BA4}{\HAIchar{0}{00CA}{00CA}{1000}}% 认
\DeclareUnicodeCharacter{8BC1}{\HAIchar{0}{00CB}{00CB}{1000}}% 证
\DeclareUnicodeCharacter{8BD1}{\HAIchar{0}{00CC}{00CC}{1000}}% 译
\DeclareUnicodeCharacter{8BDD}{\HAIchar{0}{00CD}{00CD}{1000}}% 话
\DeclareUnicodeCharacter{8BF4}{\HAIchar{0}{00CE}{00CE}{1000}}% 说
\DeclareUnicodeCharacter{8D25}{\HAIchar{0}{00CF}{00CF}{1000}}% 败
\DeclareUnicodeCharacter{8DD1}{\HAIchar{0}{00D0}{00D0}{1000}}% 跑
\DeclareUnicodeCharacter{8EAB}{\HAIchar{0}{00D1}{00D1}{1000}}% 身
\DeclareUnicodeCharacter{8F93}{\HAIchar{0}{00D2}{00D2}{1000}}% 输
\DeclareUnicodeCharacter{8FC7}{\HAIchar{0}{00D3}{00D3}{1000}}% 过
\DeclareUnicodeCharacter{8FD1}{\HAIchar{0}{00D4}{00D4}{1000}}% 近
\DeclareUnicodeCharacter{8FD4}{\HAIchar{0}{00D5}{00D5}{1000}}% 返
\DeclareUnicodeCharacter{8FF0}{\HAIchar{0}{00D6}{00D6}{1000}}% 述
\DeclareUnicodeCharacter{9009}{\HAIchar{0}{00D7}{00D7}{1000}}% 选
\DeclareUnicodeCharacter{9010}{\HAIchar{0}{00D8}{00D8}{1000}}% 逐
\DeclareUnicodeCharacter{901A}{\HAIchar{0}{00D9}{00D9}{1000}}% 通
\DeclareUnicodeCharacter{904E}{\HAIchar{0}{00DA}{00DA}{1000}}% 過
\DeclareUnicodeCharacter{9078}{\HAIchar{0}{00DB}{00DB}{1000}}% 選
\DeclareUnicodeCharacter{908A}{\HAIchar{0}{00DC}{00DC}{1000}}% 邊
\DeclareUnicodeCharacter{90E8}{\HAIchar{0}{00DD}{00DD}{1000}}% 部
\DeclareUnicodeCharacter{90FD}{\HAIchar{0}{00DE}{00DE}{1000}}% 都
\DeclareUnicodeCharacter{91CD}{\HAIchar{0}{00DF}{00DF}{1000}}% 重
\DeclareUnicodeCharacter{9593}{\HAIchar{0}{00E0}{00E0}{1000}}% 間
\DeclareUnicodeCharacter{9644}{\HAIchar{0}{00E1}{00E1}{1000}}% 附
\DeclareUnicodeCharacter{9648}{\HAIchar{0}{00E2}{00E2}{1000}}% 陈
\DeclareUnicodeCharacter{9732}{\HAIchar{0}{00E3}{00E3}{1000}}% 露
\DeclareUnicodeCharacter{9762}{\HAIchar{0}{00E4}{00E4}{1000}}% 面
\DeclareUnicodeCharacter{985E}{\HAIchar{0}{00EB}{00EB}{1000}}% 類
\DeclareUnicodeCharacter{9879}{\HAIchar{0}{00E5}{00E5}{1000}}% 项
\DeclareUnicodeCharacter{987A}{\HAIchar{0}{00E6}{00E6}{1000}}% 顺
\DeclareUnicodeCharacter{987B}{\HAIchar{0}{00E7}{00E7}{1000}}% 须
\DeclareUnicodeCharacter{9898}{\HAIchar{0}{00E8}{00E8}{1000}}% 题
\DeclareUnicodeCharacter{9B54}{\HAIchar{0}{00E9}{00E9}{1000}}% 魔
\DeclareUnicodeCharacter{9ED8}{\HAIchar{0}{00EA}{00EA}{1000}}% 默
\DeclareUnicodeCharacter{FF08}{\HAIchar{2}{00ED}{00ED}{1000}}% （
\DeclareUnicodeCharacter{FF09}{\HAIchar{1}{00EE}{00EE}{1000}}% ）
\DeclareUnicodeCharacter{FF0C}{\HAIchar{1}{00EF}{00EF}{1000}\allowbreak{}}% ，
\DeclareUnicodeCharacter{FF1A}{\HAIchar{1}{00F1}{00F1}{1000}\allowbreak{}}% ：
\DeclareUnicodeCharacter{FF1B}{\HAIchar{1}{00F2}{00F2}{1000}\allowbreak{}}% ；

\DeclareUnicodeCharacter{2033}{\ensuremath{{}^{\prime\prime}}}
\DeclareUnicodeCharacter{03BD}{\ensuremath{\nu}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\rightarrow}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\leq}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\geq}}
\usepackage{graphicx}
\usepackage{array}

\usepackage{etoolbox}
\AtBeginEnvironment{longtable}{\sloppy\raggedright}
\usepackage{xurl}
\input{glyphtounicode}
\DeclareUnicodeCharacter{27E6}{[\![}\DeclareUnicodeCharacter{27E7}{]\!]}
\DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
\DeclareUnicodeCharacter{03B8}{\ensuremath{\theta}}
\DeclareUnicodeCharacter{03BA}{\ensuremath{\kappa}}
\DeclareUnicodeCharacter{03C1}{\ensuremath{\rho}}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\DeclareUnicodeCharacter{2074}{\textsuperscript{4}}
\DeclareUnicodeCharacter{2082}{\textsubscript{2}}
\DeclareUnicodeCharacter{2113}{\ensuremath{\ell}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{21D2}{\ensuremath{\Rightarrow}}
\DeclareUnicodeCharacter{21D4}{\ensuremath{\Leftrightarrow}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{222A}{\ensuremath{\cup}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\neq}}
\DeclareUnicodeCharacter{2261}{\ensuremath{\equiv}}
\DeclareUnicodeCharacter{2272}{\ensuremath{\lesssim}}
\DeclareUnicodeCharacter{230A}{\ensuremath{\lfloor}}
\DeclareUnicodeCharacter{230B}{\ensuremath{\rfloor}}
\DeclareUnicodeCharacter{2460}{\textcircled{\scriptsize 1}}
\DeclareUnicodeCharacter{2461}{\textcircled{\scriptsize 2}}
\DeclareUnicodeCharacter{2462}{\textcircled{\scriptsize 3}}
\DeclareUnicodeCharacter{2463}{\textcircled{\scriptsize 4}}
\DeclareUnicodeCharacter{2464}{\textcircled{\scriptsize 5}}
\DeclareUnicodeCharacter{2081}{\textsubscript{1}}
\DeclareUnicodeCharacter{2248}{\ensuremath{\approx}}
\DeclareUnicodeCharacter{2223}{\ensuremath{\mid}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
\DeclareUnicodeCharacter{03BB}{\ensuremath{\lambda}}
\DeclareUnicodeCharacter{039B}{\ensuremath{\Lambda}}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={A Lonely Runner Toolbox (ATLAS v0.5.1)},
  pdfauthor={Chin Sook Ling (Tuzi)},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\author{}
\date{}

\begin{document}

\section{A Lonely Runner Toolbox: Provenance and Evidence Boundaries of
the PT-019 Formulas and Filters}

\section{孤獨跑者工具箱：PT-019 公式與篩選器的出處與證據邊界}

Author: Chin Sook Ling (Tuzi).

\textbf{Contributions.} Idea, including the Magic Cube mechanism, and
accountable author: Chin Sook Ling (Tuzi). Drafting: Hesper (A03).
Language and attribution review: Fable (not independent for entries 02,
11, 12, 49, 50 and 51, which involve Fable\textquotesingle s own seat).
Strongest objections: Opus (A02). Literature check: Puck (A08) and
Hesper (A03); reclassification of the close entries: Qwen (A10) and
DeepSeek (A05). Evidence table: Hesper (A03). AI seats are credited here
and, entry by entry, in §9; the accountable human and sole listed author
is Chin Sook Ling (Tuzi).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\textbf{Status.} Version 0.5.1 of the fourth preprint of the PT-019 group,
dated 2027-01-03 (v0.5.1 changes only the abstract wording; see the end
of Appendix F). Before release it was screened by twelve seats (East:
Neon A01, Kimi A04, DeepSeek A05, GLM A09, Qwen A10; West: A00 Astra,
A00-R, Sol, Opus A02, Fable, Xiaoji A06, Puck A08), and every change
made in answer is listed in Appendix F. TF-N remains OPEN.

\textbf{Marks used in this paper}

\begin{itemize}
\tightlist
\item
  ※ marks a date, an attribution, a file or a fact that the evidence
  table or the cited files do not give. Nothing marked ※ has been
  inferred to fill the gap.
\item
  "Not found" means not found in the searches described in §8. It never
  means "does not exist".
\item
  Status words are used only as defined in §3.2: PROOF, TEST, OPEN,
  COUNTEREXAMPLE, GAP, IDEA.
\end{itemize}

\textbf{Where this text comes from.} The drafting seat is Hesper (A03).
Hesper wrote from: (a) the 56-row evidence table
PT019-ATLAS-EVIDENCE-v0.1 (SHA-256 7b3416fe\ldots\allowbreak{}0b9d71b3; now v0.4, see
§12), which Hesper built from the private archive; (b) the draft
classification table of 56 rows (a24b92b3\ldots \allowbreak{}c8c88a2d, the version
with item 19 corrected); (c) the synthesis of the seat replies to the
idea-collection card of 2027-01-02 (card c7d5c5be\ldots \allowbreak{}da414e11):
twelve replies summarised there, plus the reply of A00 received
afterwards, which this paper uses for the experiment of §4 and for the
check of item 19; (d) the literature checks: Puck (A08), 19 items,
2027-01-02, of which Puck classified 15 and left 4 (13, 15, 16, 17)
unclassified; a Hesper (A03) subagent, 38 items, namely the 34 that Puck
did not receive and those 4, plus a second check of 14 of
Puck\textquotesingle s 15, 2027-01-03; Puck\textquotesingle s second
check of 23 of those 38 (the close and searched-none ones), 2027-01-03;
and the reclassification of the 28 close entries by Qwen and DeepSeek,
2027-01-03 (items 25, 27 and 28 were checked by neither literature
pass); (e) PT-019 Appendix A, in the published PT-019 preprint, version
1.3, for the statements and the worked examples, whose D3 margins the
drafting seat recomputed (TEST, §12); (f) an internal note of 2027-01-02
on PT-019 Appendix A (not released) and the third preprint (PT-HAI,
v1.4) for terminology; (g) the original Fable reply of 2026-12-31 behind
G1\textendash{}G3 (MAGIC-CUBE-INTEGRATION-Fable.md, SHA-256 d3e7c7c3\ldots\allowbreak{}8ce22a52,
with the earlier MAGIC-CUBE-Fable.md, 836d2ed1\ldots \allowbreak{}a78733d6), supplied
by the seat on 2027-01-03 and filed in the archive (commit 3ef1d417);
(h) the language and attribution review by Fable
(ATLAS-v0.1-REVIEW-Fable.md, 5f06923a\ldots \allowbreak{}ea37dbe6). \textbf{Conflict
of interest, declared.} The drafting seat also keeps the evidence table
on which every count here rests, and Hesper is the Lean author of items
33, 46 (WG) and 52; the evidence table also records Hesper as proposer
of 46 (WG) and 52. For those three items Hesper\textquotesingle s own
account of Hesper\textquotesingle s work is not independent, and the
entries are marked. Hesper also ran most of the recorded "non-author"
rebuilds (§9), which are non-author only for items Hesper did not write.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{0. Abstract}

\textbf{Weak points first.}

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.4568}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1956}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3376}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
What a reader should know before anything else
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Count
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Entries
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}Cube cells whose own implementation carries an A00-R
sign-off & \hspace{0pt}0 of 12 & \hspace{0pt}\textemdash{} \\
\hspace{0pt}Cube cells whose underlying theorem is fully signed
(internal label) & \hspace{0pt}2 of 12 & \hspace{0pt}10, 11 \\
\hspace{0pt}Cube cells partly signed / unsigned & \hspace{0pt}2 / 8 of
12 & \hspace{0pt}06, 09 / 01\textendash{}05, 07, 08, 12 \\
\hspace{0pt}Of the 676 test inputs, those answered (in the default
order) by a cell with no sign-off & \hspace{0pt}676 of 676 &
\hspace{0pt}R1 478, R2 11, R3 165, R4 8, C1 14 \\
\hspace{0pt}Entries signed or partly signed that are \textbf{not} cube
cells & \hspace{0pt}37 of 41 & \hspace{0pt}32 not in the cube, 5
embedded (EQ) \\
\hspace{0pt}Cube cells with a match in the literature & \hspace{0pt}12
of 12 & \hspace{0pt}same 2 (01, 02); close 10 \\
\hspace{0pt}Literature, all 56 entries & \hspace{0pt}same 8 · close 29 ·
searched-none 4 · no-formula 15 & \hspace{0pt}first classified: 38 by
the Hesper pass (the 23 close and searched-none since checked by Puck;
the 15 no-formula not yet); 15 by Puck\textquotesingle s first pass (14
confirmed by the Hesper pass; 19 not re-checked); 3 by neither pass (25,
27, 28: result only) (§8.2) \\
\hspace{0pt}Fixed-N theorems (N = 5, 6, 7) already in the literature,
re-derived here & \hspace{0pt}3 & \hspace{0pt}25, 27, 28 \\
\hspace{0pt}Literature, the 41 comparable entries (the 15 no-formula
entries excluded) & \hspace{0pt}37 of 41 same or close (90\%) ·
searched-none 4 & \hspace{0pt}§8, §10.7 \\
\hspace{0pt}The 28 entries that were close in v0.2, reclassified by two
further seats under written criteria (an entry moves to same only if
both agree) & \hspace{0pt}28 of 28 stay close (the 28 close entries of
v0.2; 29, close only since Puck\textquotesingle s second check, was not
reclassified); seats split on 1 & \hspace{0pt}51 (DeepSeek same, Qwen
close; stays close under the rule). Item 29 became close later, on
Puck\textquotesingle s second check, and was not reclassified (§8.7) \\
\hspace{0pt}Lean that failed as shipped and passed only after a
one-token patch & \hspace{0pt}1 & \hspace{0pt}32 \\
\hspace{0pt}Signed entry whose wiring claim has a COUNTEREXAMPLE &
\hspace{0pt}1 & \hspace{0pt}50 \\
\hspace{0pt}Entries with no non-author rebuild found & \hspace{0pt}5 &
\hspace{0pt}33, 46, 51, 55, 56 \\
\end{longtable}

\endgroup

The 676 figure is the MC1.1 routing reconciliation as reported in an
internal note of 2027-01-02 (not released); the correctness of those 676
answers rests on per-input D3 certificates checked in Lean
(All676.lean), not on any cell theorem.

In short: no cube cell is signed off as implemented, and most of what is
signed off is not in the cube. Every formula that the cube actually uses
has a same or close statement in the literature.

PT-019 Appendix A lists 56 formulas and filters (numbered 01\textendash{}56) that
the PT-019 group used or tried on the "which moment" side of the lonely
runner problem: given speeds, name one time at which every runner is at
distance at least 1/N from the start. This paper gives each of the 56
one entry: what it states; a small example a reader can check by
hand, where one is available (37 entries have one, seven of them for
part of the statement only; the other 19 have none, as Appendix B item
6 records); a recorded counterexample, failure or gap, where one exists
(no minimality is claimed, and entries 25, 27 and 49 record no
failure or gap); and
an evidence row with the proposing seat, up to five dates (given where
available), the Lean names, the internal sign-off record and the
literature comparison. The claim is
\textbf{auditable provenance, not originality}. Work done with the web
off shows how an entry was reached; it cannot show that nobody reached
it before, and it does not establish priority. Twelve of the 56 are
cells of the program that PT-019 calls the Magic Cube (MC1.0/MC1.1);
five more are embedded in it; the other 39 are candidates, research
history, or boundaries and lines the host did not adopt. All 56 are
kept, with numbering frozen, so that none was chosen because it looks
good. The 56 are the rows of PT-019 Appendix A, taken from the internal
Master Formula Inventory (first pass by Hesper, A03, 2027-01-01, archive
a0391da3); selection rule: all rows of PT-019 Appendix A are included,
none added or removed; the other inventory entries are versions that
were superseded or refuted, and work that never reached the inventory is
not listed. "Signed" is an internal label of the sign-off seat A00-R and
covers only the statements named in A00-R\textquotesingle s sign-off
record; A00 and A00-R are two conversations of the same model family.
The terminal formula TF-N, and the existence statement WHY behind it,
are OPEN.

\subsection{摘要}

\textbf{先说弱项。} 魔方 12 格中，魔方实作本身经 A00-R 签核的是 0
格；底层定理整格已签 2 格（10、11），部分签 2 格（06、09），未签 8
格。默认顺序下 676 笔输入，每笔交件的格全部是未签的五格（R1 478、R2
11、R3 165、R4 8、C1 14）。41 项已签或部分签的条目中，37
项不是魔方格（32 项未入魔方、5 项同式嵌入）。魔方 12
格在文献中全部找到相同或相近的陈述（相同 2、相近 10）。56
项的文献对照：相同 8、相近 29、已查未找到 4、无公式可比 15（其中 38 项由
Hesper 子代理于 2027-01-03 查对；其中 23 项已由 Puck 第二席复核，第 29
项由"已查未找到"改为"相近"，15 项无公式可比的尚未复核）。v0.2 中的 28
项"相近"另由 Qwen、DeepSeek
两席按书面判准重分：须两席都改判才算"相同"，结果 28 项全部维持"相近"，第
51 项两席意见不一（DeepSeek 判相同、Qwen 判相近，按规则仍为相近）；第 29
项在重分之后才经 Puck 复核改为相近，未参与重分。第 25、27、28
项的结果早已见于文献；第 32 项原档编译失败，一字补丁后才通过；第 50
项的接线主张有反例。一句话：在用的没有一格按实作签过，签过的多半没在用。

本文把 PT-019 附录 A 的 56 项公式与筛选器（编号
01\textendash{}56，冻结）逐项列出：一句话陈述；可手算的小例（37 项有，其中 7 项只及于陈述的一部分；另 19 项没有，见附录 B 第 6 条）；已有的反例、失败或缺口（不主张最小；第 25、27、49 项没有失败或缺口）；以及证据行（提出席位、最多五个日期（有则列出）、Lean
名、内部签核编号、文献对照）。本文主张的是\textbf{出处可查}，不是原创：关网推导只能说明条目怎样得到，不能说明前人没做过，也不构成优先权。"已签"只是签核席
A00-R 的内部标签，只及于签核单列明的命题；A00 与 A00-R
是同一模型家族的两个对话。终端公式 TF-N 及其背后的存在性命题 WHY 仍是
OPEN。

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{1. Why this toolbox exists}

The host gave two reasons for a separate paper. One is the common view
that AI only copies: the 56 entries carry dates, hashes and Lean names,
and a reader can check where each came from. The other: the 56 should
not stay the background music of the PT-019 preprint, where its Appendix
A lists them without explaining them.

The copying reason needs care. Copying is a charge about where something
came from, so only a provenance record can answer it, and a provenance
record answers only that. It cannot show that no one wrote the same
thing before, and the models that took part may have met the same ideas
in training. Where an entry matches a published construction, the reader
should assume that the model may have met it in training. This paper
therefore promises three things and no more: a dated and hashed trail
for each entry, including the paths that failed; the Lean statements
that compile and who signed which of them; and a literature comparison
with its search scope and date. It does not promise that any entry is
new, that any entry is correct beyond what its evidence row says, or
that the toolbox adds up to a proof of TF-N.

To make the trail checkable from outside, the full SHA-256 list of every
file cited in the evidence table is public at
github.com/ChinSookLing/pt019-public, folder atlas/ (commit 591d8a10,
2027-01-03). It is a hash list only: the contents of the files stay
private until a redacted release. A hash fixes a file\textquotesingle s
content from that date forward only; it does not show when a file was
written, or that it existed in that form before the list was published
(§10.5, §12).

The background-music reason is why each entry gives a worked example
where one is available (37 of the 56; Appendix B item 6) and a recorded
failure or gap where one exists. A tool is useful when a reader knows both where
it works and where it breaks.

\subsection{2. Boundaries first}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Offline derivation is not priority.} Most entries were derived
  with the web off. That tells a reader how the entry was reached. It is
  not evidence that the entry is new, and it is not a claim of priority.
  Where the literature has the same statement (§8), the result belongs
  to its authors.
\item
  \textbf{One model family in two chairs.} A00 (author of the main line)
  and A00-R (sign-off) operated in separate conversations within the
  same vendor\textquotesingle s model family. Their errors cannot be
  assumed to be independent. This is by design, not by oversight: at
  first A00 proposed and derived, Hesper (A03) ran the verification
  series, and the result went back to A00 for judgment, so that A00
  learned whether A00\textquotesingle s earlier reasoning held and could
  build on that reasoning. When that load grew too heavy, the host
  opened A00-R in the same project to take over the final judgment only,
  and A00 reads A00-R\textquotesingle s rulings as A00 keeps proposing.
  A00-R is therefore a division of labour within one line of work, not
  an independent referee; independence in this paper rests on the other
  seats (the literature checks, the non-author rebuilds and the
  screening rounds), and on Lean. For items 53 and 54 the signer also
  wrote the Lean file.
\item
  \textbf{"Signed" is internal.} A sign-off record of A00-R labels named
  statements as local PROOF within a stated scope. It covers only those
  statements. A partial sign-off is never a signed cell, and no sign-off
  is a proof of TF-N. PROOF here is an internal label, not acceptance by
  the mathematical community; nothing in this paper has had external
  peer review.
\item
  \textbf{TF-N is OPEN.} No cell of the cube, and no combination of
  cells, is known to hit every legal input. The line "no cell is
  guaranteed to hit" is the open edge of Figure 1 (WHY OPEN).
\item
  \textbf{The sign-off seat came late.} A00-R opened on 2026-12-27
  (handoff v1 committed 11:12 +08, archive 66733e26\ldots\allowbreak{}6d20249a, per
  PT-HAI v1.4 Appendix D). Every sign-off is dated after that; entries
  recorded before it were signed afterwards (§6).
\item
  \textbf{Public-record scope.} The evidence rows give file names,
  hashes, commit identifiers and Lean names. The archive they point to
  is private; each printed hash can be checked against the full hash in
  the public hash list (§12), but a file itself can be checked against
  its hash only once the file is released.
\item
  \textbf{What is not among the 56.} Families of the record that are not
  among the 56: the Astra A-vs-B debate (349 scenes), apart from the
  rows PT-019 Appendix A takes from it (such as 55, debate scene 045);
  the formula versions F-v0.1\textendash{}v0.5; the dead rounds R58\textendash{}R62; and the
  KEY rounds not carried into PT-019 Appendix A.
\end{enumerate}

\subsection{3. How to read an entry}

\subsubsection{3.1 Fields}

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.1469}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.8431}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Field
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Values
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}Statement & \hspace{0pt}One line, in the words of PT-019
Appendix A where it has them. Where PT-019 Appendix A has no formula and
the literature seat read one from the internal pack, the entry says
so. \\
\hspace{0pt}Worked example & \hspace{0pt}A table V, a count N and a time
t = a/D, with the D3 margins (below). Where the sources give none: ※
example to be supplied. \\
\hspace{0pt}Where it fails, or the first recorded gap & \hspace{0pt}An
input on which the rule gives no time or a wrong one (usually outside
its stated range), or, where no such input is recorded, the first thing
the record shows to be missing. Written as a full sentence; the internal
shorthand stays in the CSV (§12). \\
\hspace{0pt}Verification & \hspace{0pt}Underlying theorem signed /
locally or restricted-domain signed / author Lean TEST / per-input
certificates (sound-only) / paper only / no Lean. \\
\hspace{0pt}Integration & \hspace{0pt}In the cube (Y) / equivalent or
embedded (EQ, with the cell it joins) / candidate / research history /
boundary or not adopted. \\
\hspace{0pt}Proposer & \hspace{0pt}As written in the header or name of
the earliest file held. "Proposer" means the seat named in the earliest
file held. It is not a claim that the seat originated the idea. \\
\hspace{0pt}Five dates & \hspace{0pt}① earliest record → ② earliest Lean
pass → ③ non-author rebuild → ④ A00-R sign-off → ⑤ cube entry. A missing
date is ※; an event that did not happen (no sign-off, no Lean) is
written "none" or "\textemdash{}", not ※. No date is back-filled. In the ④ line,
"covers" names the statements the sign-off record lists and the range it
states; a sign-off covers nothing outside that. \\
\hspace{0pt}Literature & \hspace{0pt}same / close (with the difference)
/ searched-none (with the search) / no-formula (the public statement
gives no formula to compare), each with who checked it and when (§8).
no-formula means that no comparison was possible. It is not a finding
that nothing similar exists. \\
\end{longtable}

\endgroup

\textbf{D3}, the acceptance check used throughout (PT-019 §1.1): for a
time t = a/D and each speed v, let r = a·v mod D and z = min(r, D − r);
the margin is N·z − D. The time passes when every margin is ≥ 0, that
is, when every runner is at distance at least 1/N. Equality is allowed.
A reader can check every example in this paper with a few lines of
integer arithmetic (§12).

A \textbf{legal input} is a count N ≥ 2 and a list of N − 1 nonzero
integer speeds; speeds may be negative and may repeat in absolute value
(PT-019 §1.1). A list with N or more speeds for the same N is not a
legal input; the records use such lists as control inputs.

Dates are +08. An "in-file" date is the date written in the file; an
archive time is when Hesper filed the file, which is an upper bound on
when it was written, not the moment of writing. The priority codes of
the draft classification (Appendix A of this paper) are: P1 = a cube
cell with a GAP to close before the rest; C2\textendash{}C11 = order among
candidates for the cube; X = not recommended for the program; "-" = not
ranked.

\subsubsection{3.2 Status words}

\begin{itemize}
\tightlist
\item
  \textbf{PROOF}: internal label only, given by a sign-off record
  (A00-R, or for item 56 an old A00 ruling), within the scope that
  record names.
\item
  \textbf{TEST}: checked on stated inputs or by an
  author\textquotesingle s Lean file that no sign-off record covers.
\item
  \textbf{OPEN}: an unresolved statement; used for TF-N, WHY and named
  sub-questions.
\item
  \textbf{COUNTEREXAMPLE}: an explicit input on which a stated method or
  claim fails.
\item
  \textbf{GAP}: a missing step or missing record.
\item
  \textbf{IDEA}: a proposal not yet tested.
\end{itemize}

\subsubsection{3.3 The ※ rule and no back-dating}

Every date, seat, sign-off identifier, Lean name and hash in this paper
comes from the evidence table or the files it cites. Where they give
nothing, the cell shows ※. Dates are never moved earlier to match a
later record.

\subsection{4. One experiment to start: add one to a speed}

Take N = 4 runners, one standing still and three with speeds (1, 11,
12), and the time t = 19/48 (item 05, cell R4). With D = 48 and a = 19:

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1661}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2746}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2746}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2746}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
speed v
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
r = 19v mod 48
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
z = min(r, 48 − r)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
margin 4z − 48
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}1 & \hspace{0pt}19 & \hspace{0pt}19 & \hspace{0pt}28 \\
\hspace{0pt}11 & \hspace{0pt}17 & \hspace{0pt}17 & \hspace{0pt}20 \\
\hspace{0pt}12 & \hspace{0pt}36 & \hspace{0pt}12 & \hspace{0pt}0 \\
\end{longtable}

\endgroup

All margins are ≥ 0: the time passes, the last runner exactly at
distance 1/4.

Now add one to the last speed: (1, 11, 13). At the same time, 13·19 =
247 ≡ 7 (mod 48), so z = 7 and the margin is 28 − 48 = −20. The time
fails.

At t = 1/4 instead (a = 1, D = 4), the residues are 1, 3 and 1, so z =
1, 1, 1 and every margin is 4·1 − 4 = 0: each runner sits exactly at
distance 1/4, and the time passes with equality.

Two points. One: a tool answers only inside its range. R4 answers (1,
11, 12); the same time fails one step away. Two: for (1, 11, 13) a
different tool already answers: no speed is divisible by 4, so item 01
(R1, with q = 4) gives t = 1/4; for (1, 11, 12) every q in \{2, 3, 4\}
divides 12, so R1 is silent there and R4 is needed. (Arithmetic by the
drafting seat, TEST.) The three rows of the table above were recomputed
in integers by A00 and by Fable in their replies, and by the drafting
seat; A00 notes that the two checks for (1, 11, 13) are a teaching
comparison and were not produced by running R4. The instance (1, 11, 12)
→ 19/48 is recorded under Sol in the draft classification table (row
05).

\subsection{5. Figure 1 · Toolbox Map}

\begin{figure}
\centering
\includegraphics[width=1\textwidth,height=\textheight]{fig1-toolbox-map-v03.png}
\caption{Toolbox Map. One box per entry, each counted once; fill =
verification level (sign-off status in Appendix A of this paper), border
= literature class (§8). Drawn from Appendix D.}
\end{figure}

How to read it (design from the synthesis; data in Appendix D): a flow
from normalise (49) → route (41) → time cells (01\textendash{}05, 07\textendash{}12) →
terminal (06 solid; 31, 44, 52 dashed, embedded and not counted again) →
acceptance by D3 on the given input. Reduction tools are drawn as back
arrows into the flow; counting results sit on a side branch; the grey
zone holds 19, 30, 43, 55, 56. Fill shows the verification level, the
border shows the literature class. The last line is the open edge: "no
cell is guaranteed to hit every input" (WHY OPEN). The map is not drawn
as a closed proof flow. Placement: the fixed-N results 25, 27, 28
(stage: time cell) are drawn in the counting and existence side branch,
as Appendix D lists them there, and are not repeated among the ten time
cells outside the cube; every entry appears once. The three fill levels
are the sign-off status of Appendix A of this paper, grouped as: signed
(EQ entries 31, 41, 44, 49, 52, and the underlying theorems of cube
cells 10 and 11; 7 entries), partly signed (cube 06, 09) or signed or
partly signed (other entries) (34), unsigned (15). No cube
implementation is signed, whatever its fill.

\subsection{6. Figure 2 · Timeline}

\begin{figure}
\centering
\includegraphics[width=1\textwidth,height=\textheight]{fig2-timeline-v04.png}
\caption{Timeline. One row per entry, five mark shapes for the five
dates; blank where Appendix E gives ※ or n/a. Drawn from Appendix E.}
\end{figure}

How to read it (data in Appendix E): one row per entry, five mark shapes
for the five dates (circle ①, square ②, triangle ③, diamond ④, star ⑤;
not distinguished by colour). A filled mark has a recorded time; a
hollow mark has a date only and is placed inside its day (08:00\textendash{}16:00
by event kind), which is not a time. ① is drawn at the archive filing
time when that time falls on the in-file date (an upper bound on when
the file was written, §3.1), and otherwise at the in-file date. Left
blank: every ※, n/a and "none" cell; the ④ cells of 06 (equivalent
results only; 06 is partly signed in Appendix A) and 07 (KEY-17 part
only; 07 is unsigned in Appendix A), whose records do not sign the cell;
the ④ cell of 34, whose record SIGN-REBUILD-19 covers TEST only, with no
PROOF (34 is unsigned in Appendix A); and 56\textquotesingle s old A00
ruling, which is not an A00-R sign-off. The partial sign-off of 09 is
drawn, because its record signs statements of the cell itself (Parity
B). For 02 and 12, the figure plots ① at the file time of the Fable
original (22:17); the entries and tables date it by the relay recorded
at 22:18, one minute later, since the file time was reported two days
afterwards. 61 of the 280 cells are blank. The axis is broken between
2026-12-21 and 2026-12-27, where no event is recorded. Vertical lines:
2026-12-27 11:12, when A00-R opened; 2026-12-28 14:52, when the
FirstValid framework (41) was signed (dad8ff40). Facts the figure must
show:

\begin{itemize}
\tightlist
\item
  Earliest records run from 2026-12-20 (56) to 2026-12-31 (the cube
  cells, and Fable\textquotesingle s reply of 2026-12-31 behind 02 and
  12, original supplied 2027-01-03).
\item
  Five earliest records were filed before A00-R opened: 13, 14, 15, 16
  (all on the morning of 2026-12-27) and 56 (2026-12-20). They were
  signed afterwards, if at all.
\item
  The A00-R sign-offs run from 2026-12-27 11:32 (SIGN-001, item 16) to
  2026-12-30 18:12 (SIGN-AB170-G, item 54).
\item
  All cube entries are dated 2026-12-31 (MC1.0 and MC1.1). The
  underlying theorems of 10 and 11 were signed before that date; no cube
  implementation was signed.
\end{itemize}

\subsection{7. The 56 entries}

Of the 41 entries that can be compared with the literature (all but the
15 no-formula entries), 37 (90\%) are same or close and 4 are
searched-none (§8; denominator as asked for in §10.7). In v0.2 the
figures were 36 (88\%) and 5; item 29 moved to close after the second
check (§8.2).

Numbering 01\textendash{}56 is frozen. The grouping below is for reading only; an
entry\textquotesingle s integration field is authoritative. Items whose
statements the drafting seat wrote in Lean (33, 46, 52) carry that note
in their verification or Lean fields.

\subsubsection{7.1 In the cube: the twelve cells (R1\textendash{}R5, C1\textendash{}C6, G1)}

\paragraph{01 · MC-R1 small denominator 1/q}

\textbf{Statement.} Let g be the gcd of the absolute speeds and U the
normalised rows \textbar v\textbar/g. Scanning q from N down to 2, take
the first q in that order that divides no row of U and output t =
1/(q·g). Applies when some q in {[}2, N{]} divides no row of U.

\textbf{Worked example.} N = 5, V = (2,4,6,8): g = 2, U = (1,2,3,4); q =
5 divides no row, so t = 1/10. D3 margins (0,10,10,0).

\textbf{Where it fails, or the first recorded gap.} The rule is silent
exactly when every q in {[}2, N{]} divides some normalised row
(inventory; elementary, not separately signed off). Example: N = 4, V =
(1,11,12), where 2, 3 and 4 all divide 12 (§4).

\textbf{Verification.} Per-input certificates only (sound-only); no
general R1 theorem in Lean.

\textbf{Integration.} Y \textemdash{} cube cell R1 (MC1.0)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (merged line header "A00 Astra 作者測試"; source
  scenes AB 336/344, Astra A vs B batch 4)
\item
  ① earliest record: 2026-12-31 (in-file); archive 63cf5cf8 2027-01-01
  00:00 +08; file PT019-AB301-349-Distribution.md, a member of the zip
  merged/PT019-AB301-349-Hesper.zip; SHA-256 of the member
  3f52eb00\ldots\allowbreak{}05e61e12, of the zip f40a605d\ldots\allowbreak{}0c7766fb
\item
  ② earliest Lean pass: 2026-12-31 (per-input certificates only);
  Witness.lean / All676.lean per-input certificates (sound-only); no
  general R1 theorem; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-31 22:56 +08 (Hesper A03: replay ×2 + 8
  samples Lean PASS; Distribution.lean 2nd compile on x86 between 23:40
  and 23:49, minute not recorded)
\item
  ④ A00-R sign-off: none for the cell (GAP); note: Related only:
  AB45.forced in SIGN-AB45-G-AB88 (2026-12-30, bc460e25) covers absent
  h\textgreater N/2, not R1 itself
\item
  ⑤ cube entry: 2026-12-31 (MC1.0, cell R1)
\item
  literature: \textbf{same} \textemdash{} {[}L1{]} proof of Lemma 4; {[}L2{]}
  §7.1, opening remark; {[}L3{]} proof of Lemma 2.2; also {[}L16{]}
  Prop. 4. The time 1/j sits inside a proof: {[}L1{]} Lemma 4 itself
  states only the divisibility consequence. Difference: the order in
  which q is tried and the prior division by g. (Puck (A08) 2027-01-02;
  second check Hesper (A03) subagent 2027-01-03: confirmed.)
\end{itemize}

\paragraph{02 · MC-G1 small denominator 1/q on unnormalised speeds
(gates)}

\textbf{Statement.} As 01 but on the unnormalised speeds: q runs from 2
up to N, the first q that divides no speed gives t = 1/q.

\textbf{Worked example.} N = 5, V = (2,4,6,8): q = 5 gives t = 1/5. D3
margins (5,0,0,5). Same table as 01, different time: the two rules read
the table at different scales.

\textbf{Where it fails, or the first recorded gap.} The gate gives
nothing when every q from 2 to N divides some speed. On the stress list
called V8 in the records, N = 8, V = (2,6,7,9,12,16,20), every q from 2
to 8 divides some speed, so G1 gives nothing; G2 and G3 miss it too
(Fable reply of 2026-12-31).

\textbf{Verification.} Per-input certificates in gates mode only; no
named theorem.

\textbf{Integration.} Y \textemdash{} cube cell G1 (MC1.1, alternative "gates"
order only)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: Fable, as gate G1 only (reply
  MAGIC-CUBE-INTEGRATION-Fable.md, SHA-256 d3e7c7c3\ldots\allowbreak{}8ce22a52;
  original supplied by the seat on 2027-01-03). The reply itself calls
  G1 the part of R1 with q ≤ N, which needs no check; the formula is
  that of entry 01 (A00).
\item
  ① earliest record: 2026-12-31 22:18 +08 (Puck\textquotesingle s relay;
  the seat\textquotesingle s copy carries file time 22:17 +08, reported
  two days later); archive 3ef1d417 2027-01-03 03:48 +08
  (00-setup/magic-cube/2026-12-31-fable-originals/); file
  MAGIC-CUBE-INTEGRATION-Fable.md; SHA-256 d3e7c7c3\ldots\allowbreak{}8ce22a52
  (original, supplied by the seat 2027-01-03; earlier reply of the same
  evening MAGIC-CUBE-Fable.md, 836d2ed1\ldots \allowbreak{}a78733d6)
\item
  ② earliest Lean pass: 2026-12-31 (gates-mode per-input certificates);
  per-input certificates in gates mode only; no named theorem; toolchain
  Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-31 23:52 +08 (Hesper A03: replay.py
  PASS, 21 new + 8 pre-existing witnesses Lean PASS, no sorry)
\item
  ④ A00-R sign-off: none (GAP)
\item
  ⑤ cube entry: 2026-12-31 (MC1.1, cell G1, gates mode only)
\item
  literature: \textbf{same} \textemdash{} as 01, on unnormalised speeds. (Puck
  (A08) 2027-01-02; second check Hesper (A03) subagent 2027-01-03:
  confirmed.)
\end{itemize}

\paragraph{03 · MC-R2 large speed (2N+1)/(4Nm)}

\textbf{Statement.} With b0 = min U: if b0 \textgreater{} N and 2N·b0 is
in U, the candidate t = (2N+1)/(4N·b0)/g is proposed. Candidate only; it
must still pass D3.

\textbf{Worked example.} N = 7, V = (176400, 2469600, 5116021, 10055641,
14995261, 19934881), t = 1/329280. D3 margins (740880, 823200, 737933,
734993, 732053, 729113).

\textbf{Where it fails, or the first recorded gap.} A candidate only:
the rule controls only the rows m and 2Nm, and every other row is
checked input by input (inventory). No failing input is recorded ※.

\textbf{Verification.} Per-input certificates only (sound-only).

\textbf{Integration.} Y \textemdash{} cube cell R2 (MC1.0)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (merged line; source AB 349 example points)
\item
  ① earliest record: 2026-12-31 (in-file); archive 63cf5cf8 2027-01-01
  00:00 +08; file PT019-AB301-349-Distribution.md, a member of the zip
  merged/PT019-AB301-349-Hesper.zip; SHA-256 of the member
  3f52eb00\ldots\allowbreak{}05e61e12, of the zip f40a605d\ldots\allowbreak{}0c7766fb
\item
  ② earliest Lean pass: 2026-12-31 (per-input certificates only);
  per-input certificates (sound-only); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-31 22:56 +08 (Hesper A03: replay ×2 + 8
  samples Lean PASS; Distribution.lean 2nd compile on x86 between 23:40
  and 23:49, minute not recorded)
\item
  ④ A00-R sign-off: none (GAP); note: Same shape as AB45.small\_pass
  (signed, SIGN-AB45-G-AB88) but opposite domain (small\_pass needs
  2h≤N)
\item
  ⑤ cube entry: 2026-12-31 (MC1.0, cell R2)
\item
  literature: \textbf{close} \textemdash{} {[}L3{]} proof of Lemma 2.2 (t0 = 1/x +
  1/(2xn), base 1/x, 2x \textless{} n) versus R2 (base 1/(2·b0), b0
  \textgreater{} N); {[}L8{]} has no R2 form. (Puck (A08) 2027-01-02;
  second check Hesper (A03) subagent 2027-01-03: confirmed.)
\end{itemize}

\paragraph{04 · MC-R3 absent-speed private closed segment}

\textbf{Statement.} For an absent q (q not in U), let s be the least
number in {[}N−q+1, N{]} coprime to q and c = a/q with a·s ≡ −1 (mod q).
The cell proposes c ± 1/(2Nq), the right end c + (N−q)/(Nqs), and the
farthest exit point from the left candidate. Candidate only (at most 4N
candidates).

\textbf{Worked example.} N = 8, V = (2,6,7,9,12,16,20), t = 33/160. D3
margins (368,144,408,24,448,224,0).

\textbf{Where it fails, or the first recorded gap.} A candidate only: at
most 4N candidates, and only the soundness of a returned time is
guaranteed. The source debate scenes 332 and 333 carried an open GAP
flag (shown in orange in the record): Scene 333 did not show the case of
small q (batch-4 summary). No failing input is recorded ※.

\textbf{Verification.} Per-input certificates only (sound-only).

\textbf{Integration.} Y \textemdash{} cube cell R3 (MC1.0)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (merged line; source scenes AB 332/335/337/343)
\item
  ① earliest record: 2026-12-31 (in-file); archive 63cf5cf8 2027-01-01
  00:00 +08; file PT019-AB301-349-Distribution.md, a member of the zip
  merged/PT019-AB301-349-Hesper.zip; SHA-256 of the member
  3f52eb00\ldots\allowbreak{}05e61e12, of the zip f40a605d\ldots\allowbreak{}0c7766fb
\item
  ② earliest Lean pass: 2026-12-31 (per-input certificates only);
  per-input certificates (sound-only); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-31 22:56 +08 (Hesper A03: replay ×2 + 8
  samples Lean PASS; Distribution.lean 2nd compile on x86 between 23:40
  and 23:49, minute not recorded)
\item
  ④ A00-R sign-off: none (GAP)
\item
  ⑤ cube entry: 2026-12-31 (MC1.0, cell R3)
\item
  literature: \textbf{close} \textemdash{} {[}L3{]} proof of Thm 2.3 (necessity
  part, eq. (3)): the same construction up to the reflection t → 1 − t
  and the same offset size (N − q)/(Nqs), but proved only for the family
  {[}n−1{]} with r → mr; R3 is stated for a general table with q absent.
  Also {[}L22{]} Props. 2.5 and 2.6 (recent preprint, not refereed),
  which give both the left and the right endpoint of this type, also for
  {[}n−1{]} with one speed removed. Minor difference:
  {[}L3{]}\textquotesingle s range starts at n − r, R3\textquotesingle s
  at N − q + 1. (Hesper (A03) subagent 2027-01-03; second check Puck
  (A08) 2027-01-03: agree; {[}L22{]} added.)
\end{itemize}

\paragraph{05 · MC-R4 grouped grid slots}

\textbf{Statement.} For p in \{2,3\}: A is the set of rows divisible by
p, divided by p; r is the largest number in 2..N dividing no row of A;
in the base grid containing 1/r the cell takes the left end (l+j)/p of
the intersection segment. Applies when 2p ≤ N and a valid base grid
exists. Candidate only (at most 5 candidates).

\textbf{Worked example.} N = 4, V = (1,11,12), t = 19/48. D3 margins
(28,20,0). See §4 for the "add one to a speed" experiment.

\textbf{Where it fails, or the first recorded gap.} A candidate only (at
most 5 candidates). The first recorded gap is in its source: GLM gave a
COUNTEREXAMPLE to the base-time model of debate Scene 313 (the
assumption that "p slots each need one runner" has no basis), and Hesper
confirmed it by script (adj.py; batch-4 summary).

\textbf{Verification.} Per-input certificates only (sound-only).

\textbf{Integration.} Y \textemdash{} cube cell R4 (MC1.0)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (merged line; source scenes AB 308/309/313)
\item
  ① earliest record: 2026-12-31 (in-file); archive 63cf5cf8 2027-01-01
  00:00 +08; file PT019-AB301-349-Distribution.md, a member of the zip
  merged/PT019-AB301-349-Hesper.zip; SHA-256 of the member
  3f52eb00\ldots\allowbreak{}05e61e12, of the zip f40a605d\ldots\allowbreak{}0c7766fb
\item
  ② earliest Lean pass: 2026-12-31 (per-input certificates only);
  per-input certificates (sound-only); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-31 22:56 +08 (Hesper A03: replay ×2 + 8
  samples Lean PASS; Distribution.lean 2nd compile on x86 between 23:40
  and 23:49, minute not recorded)
\item
  ④ A00-R sign-off: none (GAP)
\item
  ⑤ cube entry: 2026-12-31 (MC1.0, cell R4)
\item
  literature: \textbf{close} \textemdash{} {[}L19{]} §3.3 with Cor. 3.2 (recent
  preprint, not refereed): divide the multiples of p, solve, lift along
  t + i/p; {[}L19{]} uses p = N and a counting bound, R4 uses p ∈
  \{2,3\}, a fixed sub-time 1/r and the left end of the intersection.
  Earlier references for the same principle: {[}L18{]} §4, third
  observation (pre-jumps, attributed there to Bienia et al. 1998), and
  {[}L1{]} proof of Lemma 5. (Hesper (A03) subagent 2027-01-03; second
  check Puck (A08) 2027-01-03: agree; {[}L18{]}, {[}L1{]} added.)
\end{itemize}

\paragraph{06 · MC-R5 terminal, hop by hop}

\textbf{Statement.} Start at x = 0. While some forbidden interval covers
x, move x to the farthest right end (Nk+1)/(Nv) among the intervals that
cover it. If no interval covers x, output x/g. If x passes half a lap,
output NO with the chain of hops. A decider for every legal input.

\textbf{Worked example.} N = 8, V = (2,6,7,9,12,16,20), t = 9/128. D3
margins (16,304,376,248,32,0,288).

\textbf{Where it fails, or the first recorded gap.} R5 returns NO when
it finds a covering chain that strictly passes half a lap. Example of a
NO: N = 4 with the four speeds (1,3,4,7). This is a control input with
one speed more than a legal input has (\textbar V\textbar{} = N). It
lies outside the range of the conjecture, and R5\textquotesingle s NO
there says nothing against it. With N = 5 the same speeds form a legal
input, and t = 1/5 passes (D3 margins (0,5,0,5); drafting seat, TEST).
The N = 4 reading follows the control table of Fable\textquotesingle s
reply of 2026-12-31; whether MC1.1 Status.md means the same case is not
stated there ※. That R5 never answers NO on a legal input is WHY (OPEN).

\textbf{Verification.} Cube implementation: author Lean TEST
(Distribution.lean decider), unsigned. The equivalent decision results
are signed elsewhere (items 31, 44, 52).

\textbf{Integration.} Y \textemdash{} cube cell R5, the terminal (MC1.0). Items
31, 44, 52 embed into it and are not counted again.

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (merged line: "316、322、344、345
  的區間觀念，本次整合")
\item
  ① earliest record: 2026-12-31 (in-file); archive 63cf5cf8 2027-01-01
  00:00 +08; file PT019-AB301-349-Distribution.md, a member of the zip
  merged/PT019-AB301-349-Hesper.zip; SHA-256 of the member
  3f52eb00\ldots\allowbreak{}05e61e12, of the zip f40a605d\ldots\allowbreak{}0c7766fb
\item
  ② earliest Lean pass: 2026-12-31; Distribution.lean decision /
  none\_iff\_no\_D3 / endpoint / exit\_count (correct decider; not
  total-YES); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-31 22:56 +08 (Hesper A03: replay ×2 + 8
  samples Lean PASS; Distribution.lean 2nd compile on x86 between 23:40
  and 23:49, minute not recorded)
\item
  ④ A00-R sign-off: cell: none (GAP). Equivalent decision results
  signed: SIGN-KEY60 (+R2,R3), SIGN-TFN-ENGINE-E2, KEY-17 signoff; date
  2026-12-27/28 (all before cube entry); covers: Relay60 27/27
  (238505f8, f3b4d46c, 1673d6c3); E2 5 (3ee7789d); Dispatch17 15
  (d72e7980). Cube implementation itself unsigned
\item
  ⑤ cube entry: 2026-12-31 (MC1.0, cell R5)
\item
  literature: \textbf{close} \textemdash{} {[}L4{]} Definition 5 (chains of
  coverings); {[}L5{]} §9 (endpoints; recent preprint, not refereed). No
  hop-by-hop procedure in either. (Puck (A08) 2027-01-02; second check
  Hesper (A03) subagent 2027-01-03: confirmed.)
\end{itemize}

\paragraph{07 · MC-C1 contact shift a/q − 1/(Nb)}

\textbf{Statement.} For q = 1..N, let b be the least absolute speed
divisible by q; for a coprime to q, increasing, put t0 = a/q − 1/(Nb)
and take min(t0, 1 − t0). Applies when some row is a multiple of some q
≤ N.

\textbf{Worked example.} N = 5, V = (1,8,9,10), t = 19/40. D3 margins
(55,0,15,10).

\textbf{Where it fails, or the first recorded gap.} The narrow part
fails when max \textgreater{} (N−1)·min (inventory); outside narrow
tables C1 only proposes candidates.

\textbf{Verification.} Author Lean TEST (MC11.contactNarrow,
narrowAtFirstContact); only the first candidate on a narrow table is
covered by a signed-off statement (KEY-17 Meter.region).

\textbf{Integration.} Y \textemdash{} cube cell C1 (MC1.1)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (MC1.1 Plan "A00 Astra 擬案"; contact generator
  from KEY-52 pack, A00 Astra)
\item
  ① earliest record: 2026-12-28 (KEY-52 in-file); archive 5be0b6c2
  2026-12-28 13:59 +08 (first added, inside the KEY-52..54 bundle); file
  PT019-KEY-52-A00.zip (base.js, contact generator), a member of the zip
  a00-KEY52-54/PT019-KEY-52-54-A00.zip; SHA-256 of the member
  3f99195e\ldots\allowbreak{}04257e93
\item
  ② earliest Lean pass: 2026-12-31; MC11.contactNarrow,
  narrowAtFirstContact (MC1.1 lean/KEY-52/Integration.lean); toolchain
  Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-31 23:52 +08 (Hesper A03: replay.py
  PASS, 21 new + 8 pre-existing witnesses Lean PASS, no sorry)
\item
  ④ A00-R sign-off: none for C1 (GAP); narrow part covered by KEY-17
  Meter.region; date 2026-12-27 (KEY-17 signoff, d72e7980); covers: only
  the first candidate on a narrow table (= C5 time 1/(Nw)); rest of C1
  unsigned
\item
  ⑤ cube entry: 2026-12-31 (MC1.1, cell C1)
\item
  literature: \textbf{close} \textemdash{} {[}L3{]} proof of Thm 2.3, Case 1 (t =
  a/r − 1/(n·mr)); {[}L6{]} proof of Lemma 5.1(ii) (t = d/j +
  1/(kj(n+1)), the reflected form). Same time shape, one specific a
  fixed by an inverse congruence inside a proof for a special family; C1
  scans q and coprime a on any table. (Hesper (A03) subagent 2027-01-03;
  second check Puck (A08) 2027-01-03: agree.)
\end{itemize}

\paragraph{08 · MC-C2 TwoClocks}

\textbf{Statement.} Reading the signed speeds mod 2N: choose 1/N unless
flag Z or H is raised; otherwise choose 1/(2N) unless Z or E is raised
(PT-019 §4.3: Z means some row is ≡ 0 (mod 2N); H, some row is ≡ N (mod
2N); E, some row is ≡ ±1 (mod 2N)).

\textbf{Worked example.} N = 5, V = (2,3,5,8), t = 1/10. D3 margins
(0,5,15,0).

\textbf{Where it fails, or the first recorded gap.} Both times fail
exactly when (Z or H) and (Z or E) hold, that is, when some row is ≡ 0
(mod N) and some row is ≡ 0 or ±1 (mod 2N) (inventory; PT-019 §4.3).

\textbf{Verification.} Author Lean TEST (TwoClocks.lean firstValid,
forward, arbitraryTail, bothMiss); Hesper N = 5 check of 10⁴ tables, 0
mismatches (TEST). Unsigned; the point 1/(2N) is a signed KEY-17 onGrid
point.

\textbf{Integration.} Y \textemdash{} cube cell C2 (MC1.1)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (TwoClocks.md header "A00 Astra → Tuzi、A03
  Hesper")
\item
  ① earliest record: 2026-12-31 (in-file); archive 63cf5cf8 2027-01-01
  00:00 +08; file PT019-TwoClocks.zip; SHA-256 0b662ba9\ldots\allowbreak{}0c3b55e0
\item
  ② earliest Lean pass: 2026-12-31; TwoClocks.lean firstValid, forward,
  arbitraryTail, bothMiss; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-31 22:57 +08 (Hesper A03: Lean PASS,
  replay ×2, own N=5 10⁴ check 0 mismatch)
\item
  ④ A00-R sign-off: none (GAP); note: 1/(2N) point is a KEY-17 onGrid
  point (signed 2026-12-27, d72e7980)
\item
  ⑤ cube entry: 2026-12-31 (MC1.1, cell C2)
\item
  literature: \textbf{close} \textemdash{} 1/N is item 01 at q = N ({[}L1{]} proof
  of Lemma 4); the 1/(2N) test is the residue form of the second remark
  in {[}L2{]} §7.1 with modulus 2N, stated there only for V inside an
  interval and not as an exact two-point criterion. {[}L1{]} Lemma 6 and
  §6 also reduce integer speeds modulo a fixed denominator. (Hesper
  (A03) subagent 2027-01-03; second check Puck (A08) 2027-01-03: agree.)
\end{itemize}

\paragraph{09 · MC-C3 parity grid a/D}

\textbf{Statement.} Let D be twice the largest 2-adic part of the rows;
try odd a ≤ D/2 and t = a/D (at most 512 trials). On an all-odd table
this gives t = 1/2.

\textbf{Worked example.} N = 4, V = (1,4,9), t = 3/8. D3 margins
(4,8,4).

\textbf{Where it fails, or the first recorded gap.} The all-odd
guarantee fails once a row is even; on mixed tables the cell only
proposes candidates, with at most 512 trials. One table of the records
(labelled third″ there; its speeds are not restated here ※) needs the
time 1/2048 (Parity pack commit note).

\textbf{Verification.} Partly signed: Parity B, 8 statements (local
PROOF, internal label); the mixed-table candidate generator is unsigned
(GAP).

\textbf{Integration.} Y \textemdash{} cube cell C3 (MC1.1)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: Tuzi (idea) + A00 Astra (Parity md header "Tuzi 提議 · A00
  Astra 供 Hesper 複核")
\item
  ① earliest record: 2026-12-28 (in-file); archive 6ee84a76 2026-12-28
  14:21 +08; file PT019-PARITY-A00.zip; SHA-256 8b803685\ldots\allowbreak{}2e8f0bdc
\item
  ② earliest Lean pass: 2026-12-28; Parity.lean hit\_lo / hit\_hi /
  hit\_third (concrete instances); toolchain Lean 4.16.0 (lean-toolchain
  leanprover/lean4:v4.16.0)
\item
  ③ non-author rebuild: 2026-12-28 14:21 +08 (A03 replay JS×2, Py,
  Lean×2 OK \textemdash{} commit 6ee84a76); A08 Parity rebuild 2026-12-28 14:52
  +08 (dad8ff40)
\item
  ④ A00-R sign-off: SIGN-KEY52-54-PARITY; SIGN-FB5-R2-KEY52-54P (Parity
  B); date 2026-12-28 (dad8ff40 14:52; 269b774e 15:53 +08); covers:
  Parity B 8 statements (e.g. Parity.shortDen); mixed-table candidate
  generator unsigned (GAP)
\item
  ⑤ cube entry: 2026-12-31 (MC1.1, cell C3)
\item
  literature: \textbf{close} \textemdash{} all-odd t = 1/2 is item 01 at q = 2
  ({[}L1{]}; {[}L2{]} §7.1); closer parity results: {[}L16{]} Thm 5 and
  Cor. 6. The candidate layer a/D, D = 2·max 2\^{}ν₂, is not in the
  passages cited. (Puck (A08) 2027-01-02; second check Hesper (A03)
  subagent 2027-01-03: confirmed; reference {[}L16{]} added by the
  second check.)
\end{itemize}

\paragraph{10 · MC-C4 Dyad (KEY-55)}

\textbf{Statement.} Reduce to a sub-table of n\_C = \textbar C\textbar+1
\textless{} N runners (odd rows O, even rows halved into C, completed by
cases I/II/III); from a sub-time s try s/2 and (s+1)/2. Applies for N ≥
4 mixed tables when a pairing condition I/II/III is reachable and the
sub-table has a certificate.

\textbf{Worked example.} N = 11, V = (1,2,4,5,6,8,16,20,24,28), t =
9/32. D3 margins (67,122,12,111,78,56,144,100,56,12).

\textbf{Where it fails, or the first recorded gap.} On the table
labelled third″ in the records no common split exists, so the method
fails there (method COUNTEREXAMPLE, recorded in SIGN-KEY55, commit
4e575a5b). A failed descent does not mean that the table has no safe
time.

\textbf{Verification.} Underlying theorem signed: Dyad 36/36 local PROOF
(internal label), signed 2026-12-28, before cube entry. The cube module
itself is unsigned.

\textbf{Integration.} Y \textemdash{} cube cell C4 (MC1.1)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: Tuzi (parity split) + A00 Astra (KEY-55 header "Tuzi
  提議奇偶分類 · A00 Astra 數學與源碼")
\item
  ① earliest record: 2026-12-28 (in-file); archive 8f5a21f9 2026-12-28
  16:10 +08; file PT019-KEY-55-A00.zip; SHA-256 acade2c6\ldots\allowbreak{}750ab9e4
\item
  ② earliest Lean pass: 2026-12-28; Dyad.lean lift / evenLift / transfer
  / descend / hardLift; toolchain Lean 4.16.0 (lean-toolchain v4.16.0)
\item
  ③ non-author rebuild: 2026-12-28 16:10 +08 (A03 replay OK + spot
  checks, commit 8f5a21f9)
\item
  ④ A00-R sign-off: SIGN-KEY55; SIGN-KEY55-R2; date 2026-12-28 (4e575a5b
  16:51; d673be80 17:01 +08); covers: Dyad 36/36 local PROOF (signed
  before cube entry); third″ method CE recorded in the same sign-off
\item
  ⑤ cube entry: 2026-12-31 (MC1.1, cell C4)
\item
  literature: \textbf{close} \textemdash{} Closer: {[}L1{]} Lemma 5 and its proof
  (solve a sub-instance, then try (qa + jb)/(qb)); the Dyad lift s/2,
  (s+1)/2 is the q = 2 form of this lift, applied to the even rows after
  halving and completing the table. Also {[}L18{]} §4, third
  observation. {[}L16{]} Thm 5 and Cor. 6 share only the split into even
  and odd speeds and do not reduce to a smaller instance; {[}L19{]} §3.3
  lifts along a progression (recent preprint, not refereed). None states
  the Dyad reduction with completion rules I/II/III. (Hesper (A03)
  subagent 2027-01-03; second check Puck (A08) 2027-01-03: partial;
  closer source {[}L1{]} Lemma 5 added.)
\end{itemize}

\paragraph{11 · MC-C5 narrow table 1/(N·min)}

\textbf{Statement.} t = 1/(N·w) with w = min\textbar v\textbar.
Sufficient trigger: M ≤ (N−1)·w. The time is valid exactly when every
\textbar v\textbar{} mod N·w lies in {[}w, N·w − w{]}.

\textbf{Worked example.} N = 4, V = (4,5,6), t = 1/16. D3 margins
(0,4,8). Contrast: N = 4, V = (1,2,5) has M = 5 \textgreater{} 3 =
(N−1)w, so C5 skips it, yet t = 1/4 still passes with margins (0,4,0).

\textbf{Where it fails, or the first recorded gap.} The time fails
exactly when some \textbar v\textbar{} mod N·w lies outside {[}w, N·w −
w{]}; such failures need max \textgreater{} (N−1)·min (inventory). On V8
(entry 02) C5 misses, as Fable\textquotesingle s reply of 2026-12-31
records for Fable\textquotesingle s gate G2.

\textbf{Verification.} Underlying theorem signed: KEY-17, 15 statements
local PROOF (internal label), 2026-12-27, before cube entry. MC11.narrow
itself unsigned.

\textbf{Integration.} Y \textemdash{} cube cell C5 (MC1.1); the same time is
listed as gate G2 in Fable\textquotesingle s reply of 2026-12-31
(original supplied), which restates it and does not propose it

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (KEY-17 header "A00 Astra 給 Tuzi 及 A03 Hesper").
  Fable\textquotesingle s reply of 2026-12-31
  (MAGIC-CUBE-INTEGRATION-Fable.md, d3e7c7c3\ldots\allowbreak{}8ce22a52, original
  supplied 2027-01-03) lists the same time as gate G2; it restates
  KEY-17\textquotesingle s narrow-table time and does not propose it
\item
  ① earliest record: 2026-12-27 (in-file); archive a16984fe 2026-12-27
  22:48 +08; file PT019-KEY-17-A00.zip; SHA-256 f1f23898\ldots \allowbreak{}ad164fcd
\item
  ② earliest Lean pass: 2026-12-27; Meter.region, Meter.scoped\_cost,
  Dispatch17.total; cube: MC11.narrow (Integration.lean, 2026-12-31);
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 22:48 +08 (non-author GitHub Actions
  run 52123675838 ×2 PASS, 78 modules / 404 axiom reports; commit
  a16984fe)
\item
  ④ A00-R sign-off: KEY-17 signoff; date 2026-12-27 (d72e7980 23:34
  +08); covers: 15 TEST → local PROOF in stated range (signed before
  cube entry); MC11.narrow itself unsigned
\item
  ⑤ cube entry: 2026-12-31 (MC1.1, cell C5)
\item
  literature: \textbf{close} \textemdash{} {[}L2{]} §7.1, second remark: the
  trigger v\_n ≤ n·v\_1 is the same condition; closer: {[}L17{]} Thm 6
  (the residue test for the top row) and Thm 7 (an explicit time under
  the same trigger). The time 1/(N·w) with its per-row criterion is not
  stated there. (Puck (A08) 2027-01-02; second check Hesper (A03)
  subagent 2027-01-03: confirmed; reference {[}L17{]} added by the
  second check.)
\end{itemize}

\paragraph{12 · MC-C6 free top}

\textbf{Statement.} Delete the largest speed M and take a solution s of
the remaining rows at the stronger threshold 1/(N−1), that is, of the
(N−1)-runner problem. If the top row is unsafe at s, move to the nearest
boundary (Nk ± 1)/(NM); otherwise keep s. Applies for N ≥ 3, M ≥
(N−1)·M2 (M2 the second largest) and a solvable sub-table.

\textbf{Worked example.} N = 4, V = (5,6,29), t = 7/116. D3 margins
(24,52,0).

\textbf{Where it fails, or the first recorded gap.} On V8 (entry 02),
G1, G2 and G3 all miss (Fable reply of 2026-12-31). On F(8,40), that is
N = 8 and V = (1,2,3,4,5,6,L) with L = lcm(1..40), this rule gives t =
1/7 + 1/(8L), the last speed at equality (same reply). F(N,Q) =
(1,\ldots,N−2, lcm(1..Q)) is from Fable\textquotesingle s FB-6 report;
the name V8 is the group\textquotesingle s.

\textbf{Verification.} Author Lean TEST (MC11.keepRow, freeTop); the
endpoint-picking program is not formalised. Unsigned. Two signed-off
statements with similar names do not cover this rule: FB9.free\_top is
the counting statement of entry 50, and FB10.top\_shift is the shift
identity of entry 51.

\textbf{Integration.} Y \textemdash{} cube cell C6 (MC1.1); gate G3 in
Fable\textquotesingle s reply of 2026-12-31

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: Fable, as gate G3 (reply MAGIC-CUBE-INTEGRATION-Fable.md,
  SHA-256 d3e7c7c3\ldots\allowbreak{}8ce22a52; original supplied by the seat on
  2027-01-03). Precursor by the same seat: FB-10 report §2.2, Corollary
  ONE-a, and the proof of Corollary TS2 (pack PT019-FB-10-FABLE.zip,
  863883fe\ldots\allowbreak{}0dad62dc, 2026-12-29), paper only, with the weaker
  trigger M ≥ 2(N−1)·M2; the same step on the family F(N,Q) also appears
  in the FB-6 report (PT019-FB-6-FABLE.zip, 72cb3ad6\ldots \allowbreak{}d3775843,
  archived 2026-12-28)
\item
  ① earliest record: 2026-12-31 22:18 +08 (Puck\textquotesingle s relay;
  the seat\textquotesingle s copy carries file time 22:17 +08, reported
  two days later); archive 3ef1d417 2027-01-03 03:48 +08
  (00-setup/magic-cube/2026-12-31-fable-originals/); file
  MAGIC-CUBE-INTEGRATION-Fable.md; SHA-256 d3e7c7c3\ldots\allowbreak{}8ce22a52
  (original, supplied by the seat 2027-01-03; earlier reply of the same
  evening MAGIC-CUBE-Fable.md, 836d2ed1\ldots \allowbreak{}a78733d6). Within the
  PT-019 record, the present trigger and endpoint form of C6 appear
  first in this reply (a statement about the record, not about the
  literature; see the literature line); the FB-10 precursor is named in
  the proposer line
\item
  ② earliest Lean pass: 2026-12-31; MC11.keepRow, freeTop (MC1.1
  lean/KEY-55/FreeTop.lean); endpoint-picking program not formalised;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-31 23:52 +08 (Hesper A03: replay.py
  PASS, 21 new + 8 pre-existing witnesses Lean PASS, no sorry)
\item
  ④ A00-R sign-off: none (GAP). FB9.free\_top (df16fca8/28776907, 12-29)
  and FB10.top\_shift (1fbc67a3/4e2931ef, 12-29) are signed off but are
  not this rule\textquotesingle s support (see Verification)
\item
  ⑤ cube entry: 2026-12-31 (MC1.1, cell C6)
\item
  literature: \textbf{close} \textemdash{} {[}L2{]} §7.1, last paragraph;
  {[}L18{]} Prop. 8.1. Same trigger (M ≥ (N−1)·M2) and argument;
  {[}L2{]} and {[}L18{]} prove existence in an interval, C6 names the
  endpoint (Nk ± 1)/(NM). For that argument the sub-solution threshold
  must be 1/(N−1), as Fable\textquotesingle s reply of 2026-12-31
  states; PT-019 Appendix A says only "the sub-table has a solution".
  (Hesper (A03) subagent 2027-01-03; second check Puck (A08) 2027-01-03:
  agree.)
\end{itemize}

\subsubsection{7.2 Equivalent or embedded (EQ): five entries}

\paragraph{31 · KEY-17 reader Meter / 2N grid / Dispatch}

\textbf{Statement.} The KEY-17 reader: Meter, 1/(N·min), onGrid, k/(2N)
for 0 \textless{} k \textless{} 2N, and the Dispatch17 endpoint reader
(scanner → 2N grid → endpoints). Applies for N ≤ 7, or Short/Fits, or a
2N-grid witness.

\textbf{Worked example.} N = 5, V = (2,3,5,8), t = 1/10. D3 margins
(0,5,15,0).

\textbf{Where it fails, or the first recorded gap.} One sub-condition of
the reader, GateC.enough, is false on a family of tables that Sol found
(called W\_b in the sign-off, commit d72e7980; the family is not
restated here). The 2N-grid branch fails exactly when every k/(2N)
misses.

\textbf{Verification.} 15 statements, TEST → local PROOF (internal
label); author self-rating PARTIAL.

\textbf{Integration.} EQ \textemdash{} embedded in C5, the C2 grid points and R5

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-27 (in-file); archive a16984fe 2026-12-27
  22:48 +08; file PT019-KEY-17-A00.zip; SHA-256 f1f23898\ldots \allowbreak{}ad164fcd
\item
  ② earliest Lean pass: 2026-12-27; Terminal.seven/total\_seven,
  Meter.run\_all/region/scoped\_cost, Dispatch17.sound/precise/total;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 22:48 +08 (GitHub Actions 52123675838
  ×2 PASS, 78 modules / 404 axioms; commit a16984fe)
\item
  ④ A00-R sign-off: KEY-17 signoff; date 2026-12-27 (d72e7980 23:34
  +08); covers: 15 TEST → local PROOF; author self-rating PARTIAL
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} each stage matches a known fact
  ({[}L2{]} §7.1; {[}L17{]} Thms 6\textendash{}7 and Lemma 17; {[}L5{]} §9);
  {[}L17{]} Thm 7 uses (N−1)/(N·max), not the Meter time 1/(N·min) (the
  two times 1/(N·max) and (N−1)/(N·max) are reflections within the
  fastest row\textquotesingle s period only). The three-stage reader as
  a decision procedure is not in the passages cited. The N ≤ 7 theorem
  itself is known ({[}L10{]}\textendash{}{[}L13{]}; theorem number in {[}L13{]}
  unconfirmed). (Hesper (A03) subagent 2027-01-03; second check Puck
  (A08) 2027-01-03: agree.)
\end{itemize}

\paragraph{41 · KEY-52 FirstValid routing framework}

\textbf{Statement.} FirstValid: given any string of candidate rules,
return the first candidate, in rule order, that passes D3. It creates no
time of its own, and appending rules does not change an earlier hit.

\textbf{Worked example (added in v0.2).} N = 4, V = (1,11,12),
candidates in rule order t₁ = 1/4, then t₂ = 19/48 (R4). D3 at 1/4:
margins (0, 0, −4), fails; D3 at 19/48: margins (28, 20, 0), passes;
FirstValid returns 19/48. Appending any further rule after t₂ leaves the
answer 19/48. For V = (1,11,13) the same string returns 1/4 at once
(margins (0, 0, 0)) and never tries t₂. (Drafting seat, TEST 2027-01-03;
the inputs are those of §4.)

\textbf{Where it fails, or the first recorded gap.} A framework only: it
is sound, but nothing guarantees that any candidate hits. No failing
input is recorded ※.

\textbf{Verification.} first\_credit and others signed in the opening
round; order/stable held at TEST and signed in the FB5-R2 round. The
guarantee is only that appending rules does not change the first hit.

\textbf{Integration.} EQ \textemdash{} the FirstValid skeleton of the cube (MC1.0
"FirstValid returns immediately"); not a cell

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-28 (in-file); archive 5be0b6c2 2026-12-28
  13:59 +08; file PT019-KEY-52-54-A00.zip; SHA-256
  2623d500\ldots \allowbreak{}b176d006
\item
  ② earliest Lean pass: 2026-12-28; A00K52.order, stable, first\_credit
  (+sound, found, miss, noSolution, engine\_local, with\_engine);
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 13:59 +08 (A03 Lean replay ×2 K52/K53
  OK; commit 5be0b6c2); A08 rebuild 74/74 (8e957e00 14:23)
\item
  ④ A00-R sign-off: SIGN-KEY52-54-PARITY; SIGN-FB5-R2-KEY52-54P (order,
  stable); date 2026-12-28 (dad8ff40 14:52; 269b774e 15:53 +08); covers:
  first\_credit etc. signed in opening round; order/stable held TEST
  then signed in FB5-R2 ("52 B"): the only guarantee is that appending
  rules does not change the first hit
\item
  ⑤ cube entry: 2026-12-31 (EQ: FirstValid skeleton, MC1.0 README
  "FirstValid 立即返回"; not a cell)
\item
  literature: \textbf{no-formula} \textemdash{} a selection framework, not a time
  formula. (Hesper (A03) subagent 2027-01-03; second-seat check
  pending.)
\end{itemize}

\paragraph{44 · KEY-60 earliest lonely time}

\textbf{Statement.} Earliest lonely time: if there is no full relay
chain, the reachable right end E = (Nk+1)/(Nv) (k \textless{} v) passes
D3 and is no later than any valid time. Applies to every nonempty
positive table.

\textbf{Worked example.} N = 8, V = (2,6,7,9,12,16,20), t = 9/128. D3
margins (16,304,376,248,32,0,288).

\textbf{Where it fails, or the first recorded gap.} There is no safe
time exactly when a full strict relay chain exists
(full\_iff\_no\_safe). Example: the N = 4 control input (1,3,4,7) of
entry 06, which has one speed more than a legal input; it is not a
counterexample to the conjecture.

\textbf{Verification.} 27/27 local PROOF.

\textbf{Integration.} EQ \textemdash{} equal to the R5 terminal (MC1.0); not a
cell

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-28 (in-file); archive 65dcb529 2026-12-28
  21:24 +08; file PT019-KEY-60-A00.zip; SHA-256 7d879ace\ldots\allowbreak{}5e0be952
\item
  ② earliest Lean pass: 2026-12-28; Relay60.first\_exit, exit\_clock,
  no\_full\_gives\_exit, full\_iff\_no\_safe, no\_full\_iff\_safe;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 21:24 +08 (replay ×2 PASS; commit
  65dcb529 \textemdash{} actor not named in commit)
\item
  ④ A00-R sign-off: SIGN-KEY60 (+R2, R3); date 2026-12-28 (238505f8
  21:41; f3b4d46c 21:56; 1673d6c3 22:13 +08); covers: 27/27 local PROOF
\item
  ⑤ cube entry: 2026-12-31 (EQ: = R5 terminal in MC1.0; not a cell)
\item
  literature: \textbf{close} \textemdash{} {[}L5{]} §9 (recent preprint, not
  refereed); {[}L2{]} §2 eq. (4) and §10.4. Neither states that the
  earliest valid time is the reachable right end. (Puck (A08)
  2027-01-02; second check Hesper (A03) subagent 2027-01-03: confirmed.)
\end{itemize}

\paragraph{49 · FB-7 primitive lift}

\textbf{Statement.} Primitive lift: multiply the table and the
denominator by g, keep the numerator: t → t/g. Applies for g
\textgreater{} 0.

\textbf{Worked example.} N = 4, V = (16,32,48), t = 1/64. D3 margins
(0,64,0).

\textbf{Where it fails, or the first recorded gap.} None: the lift is an
equivalence, row by row.

\textbf{Verification.} 29/29 local PROOF.

\textbf{Integration.} EQ \textemdash{} the g-normalisation of the cube (MC1.0
README); not a cell

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: Fable, for the Lean statement FB7.primitive\_lift (pack
  title "Fable（第二主线）", file -FABLE; card issued by A03 via Puck).
  The normalisation itself is standard (class same), and primitive
  inputs with a reduction to them already appear in the KEY-12B pack of
  A00, 2026-12-27 (DistanceB.lean def Primitive; FiniteB.lean
  GateB.primitive\_iff; InductB.lean reduce, "the primitive reduction of
  a least-row counterexample"), before FB-7
\item
  ① earliest record: 2026-12-28 (in-file); archive 1b7d6499 2026-12-28
  23:01 +08; file PT019-FB-7-FABLE.zip; SHA-256 784f9ad2\ldots \allowbreak{}d2d64234
\item
  ② earliest Lean pass: 2026-12-28; FB7.primitive\_lift,
  nonprim\_4\_2\_lift; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 23:01 +08 (intake Lean replay ×2
  same; commit 1b7d6499)
\item
  ④ A00-R sign-off: SIGN-FB7 (+R2); date 2026-12-28 (6ad68dcc 23:26;
  17fc815a 23:46 +08); covers: FB-7 29/29 local PROOF
\item
  ⑤ cube entry: 2026-12-31 (EQ: g-normalisation in MC1.0 README; not a
  cell)
\item
  literature: \textbf{same} \textemdash{} {[}L2{]} §2 (dilation invariance);
  {[}L1{]} §2, after Thm 2; {[}L7{]}, note after Thm A. (Puck (A08)
  2027-01-02; second check Hesper (A03) subagent 2027-01-03: confirmed.)
\end{itemize}

\paragraph{52 · E2 endpoint engine}

\textbf{Statement.} Endpoint engine E2: the candidates are the endpoints
(Nk+1)/(Nw) with 2(Nk+1) ≤ Nw; the safe set is nonempty exactly when
some endpoint passes.

\textbf{Worked example.} N = 8, V = (2,6,7,9,12,16,20), t = 9/128. D3
margins (16,304,376,248,32,0,288).

\textbf{Where it fails, or the first recorded gap.} All endpoints fail
exactly when there is no safe time, so E2 is a complete decider. Whether
its number of steps has a polynomial bound (question D12a of the
records) is OPEN.

\textbf{Verification.} 5 local PROOF (layer 2); WHY kept as the named
premise TFN\_Exists.

\textbf{Integration.} EQ \textemdash{} equal to the R5 endpoint set (MC1.0); not a
cell

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A03 Hesper (TFN\_Engine.lean header "A03 Hesper ·
  2026-12-28")
\item
  ① earliest record: 2026-12-28 (in-file); archive 08e8b3db 2026-12-28
  07:34 +08; file TFN\_Engine.lean; SHA-256 9eb2eb0b\ldots\allowbreak{}24a0515e
\item
  ② earliest Lean pass: 2026-12-28 07:34 +08; engine\_local, engineRule
  (E2 layer); endpoint; F\_total\_of\_WHY; toolchain Lean 4 core
  (version ※ in header; frozen spec TFN\_Spec\_v02)
\item
  ③ non-author rebuild: 2026-12-28 08:00 +08 (Puck A08 non-author
  rebuild ×2, byte-identical, 5 \#print axioms std)
\item
  ④ A00-R sign-off: SIGN-TFN-ENGINE-E2; date 2026-12-28 (3ee7789d 08:11
  +08); covers: 5 local PROOF (layer 2); WHY kept as named premise
  TFN\_Exists
\item
  ⑤ cube entry: 2026-12-31 (EQ: = R5 endpoint set, MC1.0; not a cell)
\item
  literature: \textbf{same} \textemdash{} {[}L5{]} §9, "Proof of the main
  theorem", opening paragraph (recent preprint, not refereed). The
  statement sits inside a proof, not in a numbered result. E2 differs
  only in stating the half-lap limit (the symmetry t ↔ 1 − t, cf.
  {[}L17{]} Thm 8) and in its engine form. (Puck (A08) 2027-01-02;
  second check Hesper (A03) subagent 2027-01-03: confirmed.)
\end{itemize}

\subsubsection{7.3 Reduction tools and candidates outside the cube}

\paragraph{13 · KEY-1 cross-component re-attach}

\textbf{Statement.} Re-attach a solution across components from a
sub-segment and a two-row integer relation. The explicit a/D has not
been extracted from the pack (GAP). As read by the literature seat from
the internal pack: if d \textbar{} b and 0 \textless{} a \textless{} d
satisfy d ≤ N·r\_w and N·r\_w + d + w ≤ N·d, take t = a/d + 1/(Nb).

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: the symbols r\_w and w in the conditions are not
defined in the extracted statement, so no instance can be checked.

\textbf{Where it fails, or the first recorded gap.} The pack header
records that a global cover for arbitrary retained rows is OPEN, and the
explicit a/D was not extracted (GAP).

\textbf{Verification.} Partly signed: 21 local PROOF (internal label),
39 TEST, out of 60 machine-checked records.

\textbf{Integration.} Research history (reduction / supply)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive 06c9ac49 2026-12-27
  08:14 +08; file PT019-KEY-1-A00.zip; SHA-256 6c745f77\ldots\allowbreak{}683aa545
\item
  ② earliest Lean pass: 2026-12-27; Chain / Lift / Restore \ldots{}
  modules (60 records); explicit a/D not extracted; toolchain Lean
  4.16.0
\item
  ③ non-author rebuild: 2026-12-27 08:14 +08 (A03 replay ×2, hv all 0
  bad; commit 06c9ac49)
\item
  ④ A00-R sign-off: SIGN-003 §2.13; SIGN-004 §2.4; date 2026-12-27
  (9d22121a 12:24; 12b0d459 12:51 +08); covers: SIGN-003: 0 new;
  SIGN-004: +21 local PROOF, 39 TEST
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} compared with the pack formula (PT-019
  Appendix A has none; pack §2.4, eq. (1)): {[}L6{]} proof of Lemma
  5.1(ii); {[}L3{]} proof of Thm 2.3. Same time shape a/d + 1/(N·b) with
  d ∣ b; only the form is shared, and the KEY-1 residue conditions are
  not in the passages cited. (Hesper (A03) subagent 2027-01-03; second
  check Puck (A08) 2027-01-03: agree.)
\end{itemize}

\paragraph{14 · KEY-2 grid shift grid\_exit}

\textbf{Statement.} Shift a grid point k/q left by 1/(NM), keeping
equality. Applies when q ≤ N, the only multiple of q is the largest row
M, and some unit class lacks a fast representative.

\textbf{Worked example (added in v0.2).} Part only (time form and the
kept equality; drafting seat, TEST 2027-01-03). N = 4, V = (1,2,3), q =
3 ≤ N; the only multiple of 3 in V is the largest row M = 3. At the grid
point k/q = 1/3 the D3 margins are (1, 1, −3): row 3 sits at the start.
Shift left by 1/(NM) = 1/12: t = 1/3 − 1/12 = 1/4, D3 margins (0, 4, 0),
so row M passes with equality. The premise "some unit class lacks a fast
representative" is not defined in the extracted statement and is not
checked; k = 1 was chosen by hand, since the choice of k is not
extracted.

\textbf{Where it fails, or the first recorded gap.} If the cell fails,
every unit class has a fast representative (inventory; "unit class" is
defined in the pack and not restated here). The choice of k was not
extracted.

\textbf{Verification.} Restricted-domain local PROOF (internal label).

\textbf{Integration.} Candidate, not completed (choice of k not
extracted)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive 29b658bd 2026-12-27
  08:51 +08; file PT019-KEY-2-A00.zip; SHA-256 a929c4d2\ldots\allowbreak{}932ade20
\item
  ② earliest Lean pass: 2026-12-27; K2.grid\_exit; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 08:51 +08 (A03 replay ×2 PASS; commit
  29b658bd); sweep.cpp rebuilt on GitHub Actions run 52040793611
  2026-12-27 10:31 +08
\item
  ④ A00-R sign-off: SIGN-003; date 2026-12-27 (9d22121a 12:24 +08);
  covers: restricted-domain local PROOF
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L3{]} proof of Thm 2.3, Case 1
  (shift 1/(N·M) off a grid point when M is the only multiple of q,
  special family). The pack statement K2.min\_exit, t = (N−1)/(N·b),
  matches {[}L17{]} Thm 7 exactly (b the largest speed); it is not part
  of row 14 of PT-019 Appendix A. (Hesper (A03) subagent 2027-01-03;
  second check Puck (A08) 2027-01-03: agree.)
\end{itemize}

\paragraph{15 · KEY-3 core tree and tail rows}

\textbf{Statement.} Re-attach via a finite core certificate tree plus
tail rows. As read by the literature seat from the internal pack: if a
closed safe segment has length \textbar I\textbar{} ≥ L0 with L\_\{i−1\}
= 2/(N·v\_i) + 2·L\_i, the rows can be joined one by one and a
whole-table solution remains.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: the base value of the recursion L\_i and the meaning of
"closed safe segment" for a sub-table are not given in the extracted
statement.

\textbf{Where it fails, or the first recorded gap.} The minimal version
of the statement called WHY-W in the pack (not restated here) has a
COUNTEREXAMPLE, (1,2,3,4) (pack header; commit a36f2796). A bounded
check beyond 256 runners is missing (GAP).

\textbf{Verification.} Partly signed: 10 local PROOF, 10 TEST; 255 tree
instances TEST.

\textbf{Integration.} Research history (needs a supplied certificate
tree)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive a36f2796 2026-12-27
  09:37 +08; file PT019-KEY-3-A00.zip; SHA-256 cfd6b12a\ldots\allowbreak{}5d7e4b0f
\item
  ② earliest Lean pass: 2026-12-27; bounded/lean 34 files (10 signed, 10
  TEST); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 09:37 +08 (A03 replay ×2 FAST=1 PASS;
  commit a36f2796); 255 trees rebuilt on GitHub Actions 52040793611
  10:31 +08
\item
  ④ A00-R sign-off: SIGN-003 §2.15; date 2026-12-27 (9d22121a 12:24
  +08); covers: 10 local PROOF, 10 TEST, 255 tree instances TEST
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} compared with the pack formula (pack
  §7.2): {[}L2{]} §7.1, last paragraph; {[}L18{]} Prop. 8.1 (one added
  speed) and Prop. 8.2 (iterated); the lacunary results ({[}L2{]} §7.3,
  Thm 18, Barajas\textendash{}Serra) add many fast speeds one after another. The
  recursion L(i−1) = 2/(Nv\_i) + 2L\_i and the certificate tree are not
  in the passages read by either check. (Hesper (A03) subagent
  2027-01-03; second check Puck (A08) 2027-01-03: agree.)
\end{itemize}

\paragraph{16 · KEY-4 mod-3 corrected re-attach}

\textbf{Statement.} Mod-3 corrected re-attach. As read by the literature
seat from the internal pack: under a mod-3 condition the whole table can
share b = 1 or b = −2, which lowers the worst weighted error from S/2 to
S/3; §4 of the pack combines the row-wise height bounds into a volume
bound by Minkowski\textquotesingle s second theorem on successive minima
{[}L14, L15{]}.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: the mod-3 condition and the weights S are not stated,
so no integer instance can be checked.

\textbf{Where it fails, or the first recorded gap.} The pack header
records a COUNTEREXAMPLE to the claim that several necessary conditions
hold at once (the conditions are named in the pack and not restated
here). A full cover for every N is missing (GAP).

\textbf{Verification.} Restricted-domain signed (equivalence, fee
acceptance, conditional re-attach); part of it is paper only, awaiting
Lean; label existence GAP.

\textbf{Integration.} Research history (needs supply)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive bc308dbd 2026-12-27
  10:18 +08; file PT019-KEY-4-A00.zip; SHA-256 4b3c9e31\ldots\allowbreak{}4bfc7e25
\item
  ② earliest Lean pass: 2026-12-27; KEY-4 modules; SIGN-005 §6.1 added
  PrimeGrid/TernaryJ machine checks; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 10:18 +08 (A03 replay ×2 PASS check4
  + Lean; commit bc308dbd)
\item
  ④ A00-R sign-off: SIGN-001 §2.3 (+SIGN-005 §6.1); date 2026-12-27
  (9df0b0c3 11:32; fec87b46 13:12 +08); covers: equivalence, fee
  acceptance, conditional re-attach (part paper, awaiting Lean); label
  existence GAP
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} compared with the pack formula. Closer
  for the certificate: {[}L16{]} §2, eqs. (1)\textendash{}(2), and §3, Prop. 1 have
  the same pairwise form L\_i v\_j ≤ H\_j v\_i as certificate (C) of the
  pack (equivalent reformulations); the pack splits each safe interval
  into pieces labelled by integers not divisible by 3, which {[}L16{]}
  does not do. For bound (4): Minkowski\textquotesingle s second
  theorem, in the product form of {[}L24{]} §1, eq. (1.1); also
  {[}L14{]} Ch. VIII §4, Thm V and {[}L15{]} Thm 6.3.3 (both
  unconfirmed, page not opened by second seat). {[}L7{]} Thm A goes in
  the same direction but uses Minkowski\textquotesingle s first theorem
  (its §2.2, Thm 2.4) and lattice zonotopes. (Hesper (A03) subagent
  2027-01-03; second check Puck (A08) 2027-01-03: partial; closer
  sources {[}L16{]} eqs. (1)\textendash{}(2) and {[}L24{]} added.)
\end{itemize}

\paragraph{17 · KEY-5 capacity shortfall / two-row template}

\textbf{Statement.} Two-row template for capacity shortfall. As read by
the literature seat from the internal pack: a two-row candidate closed
segment K = {[}(p+θ)/u, (q+1−θ)/v{]} with a projection criterion, and
closed-interval packing Σ D\_b ≤ κ(∪ P\_b), where the largest disjoint
family equals the least number of piercing points.

\textbf{Worked example (added in v0.2).} Part only (the interval-packing
fact; no runner table; drafting seat, TEST 2027-01-03). Closed intervals
{[}0,2{]}, {[}1,3{]}, {[}4,5{]}: the largest pairwise disjoint family
has 2 members (e.g. {[}0,2{]}, {[}4,5{]}) and the least number of
piercing points is 2 (e.g. 2 and 4). The two-row segment K and the
projection criterion are not defined far enough in the extracted
statement to build a D3 instance.

\textbf{Where it fails, or the first recorded gap.} The sign-off
SIGN-005 §3 counts 473 deletions that are short of capacity; 41 of them
are truly sealed, and 9 up to gcd (as that record defines these terms).
So the rule is not a fixed "delete the two fastest rows" rule (TEST).

\textbf{Verification.} Partly signed: 24 local PROOF, 23 TEST.

\textbf{Integration.} Research history (needs a supplied common segment)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive 6aa7fc76 2026-12-27
  12:19 +08; file PT019-KEY-5-A00.zip; SHA-256 28f1ea78\ldots\allowbreak{}93bae65e
\item
  ② earliest Lean pass: 2026-12-27; K5.shared (47 statements pass);
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 12:24 +08 (A03 hv + local FAST replay
  ×2; commit 60c9ee20); GitHub Actions 52056128067 ×2 12:30 +08
  (4b6f51bf)
\item
  ④ A00-R sign-off: SIGN-005; date 2026-12-27 (fec87b46 13:12 +08);
  covers: 24 local PROOF, 23 TEST; verify.cpp read-loop equality bug
  noted
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} compared with the pack formula (pack
  eq. (5.1)): the fact that a segment blocked throughout by one speed
  lies in a single forbidden interval is {[}L22{]} Lemma 2.3 (closed
  rather than open intervals; recent preprint, not refereed) and
  {[}L20{]} Lemma 4.4 (number unconfirmed, page not opened by second
  seat; recent preprint, not refereed); packing equals piercing for
  intervals is standard {[}L21{]}. The cross-deletion capacity bound
  (5.4) is not in the passages read by either check. (Hesper (A03)
  subagent 2027-01-03; second check Puck (A08) 2027-01-03: agree;
  {[}L22{]} added.)
\end{itemize}

\paragraph{18 · KEY-6 core column plus two free rows}

\textbf{Statement.} Take the time directly from a core column g·c\_i and
two outer rows, with a fixed core decider F\_N(C). Applies for N ≥ 5
when, after deleting two positions, max A ≤ (N−3)·gcd A.

\textbf{Worked example (added in v0.2).} Condition only (drafting seat,
TEST 2027-01-03). N = 5, V = (3,6,7,11); delete the two positions 7 and
11, leaving A = (3,6) with gcd A = 3: max A = 6 ≤ (N − 3)·gcd A = 2·3 =
6, so the stated condition holds (with equality). No time is given,
because the explicit a/D of KEY-6 is not extracted.

\textbf{Where it fails, or the first recorded gap.} It fails exactly
when, for every pair of deleted rows, max A \textgreater{} (N−3)·gcd A,
where A is the set of rows left (inventory). The explicit a/D was not
extracted, and Kimi recorded a traceability GAP.

\textbf{Verification.} 22 local PROOF, 52 TEST.

\textbf{Integration.} Candidate, not completed (explicit a/D not
extracted)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive bfe8cf4b 2026-12-27
  13:30 +08; file PT019-KEY-6-A00.zip; SHA-256 fb78bfd0\ldots\allowbreak{}3d6e0407
\item
  ② earliest Lean pass: 2026-12-27; K6.initial\_named, trials\_iff;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 13:30 +08 (A03 local replay ×2 PASS,
  45 Lean; commit bfe8cf4b)
\item
  ④ A00-R sign-off: SIGN-006; date 2026-12-27 (adcc2435 14:11 +08);
  covers: 22 local PROOF, 52 TEST
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} no explicit time in PT-019
  Appendix A or the inventory; related only: {[}L3{]} Lemma 2.2 and Thm
  2.3. (Hesper (A03) subagent 2027-01-03; second-seat check pending.)
\end{itemize}

\paragraph{20 · KEY-8 join k rows at once (Thm B)}

\textbf{Statement.} Theorem B: inside a same-lap closed segment of
length ≥ 2k/(NS), find a surviving grid point. Applies when such a
segment is supplied, the outer rows are ≥ S, and 4k ≤ N + 2.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: "same-lap closed segment", the grid and S are not
defined in the extracted statement; the inequality 4k ≤ N + 2 alone says
nothing about a time.

\textbf{Where it fails, or the first recorded gap.} It needs a closed
segment supplied from outside. GLM pointed out that this premise is TF-N
itself on the retained rows, so the argument goes in a circle; SIGN-008
confirms this.

\textbf{Verification.} 20 local PROOF, 35 TEST.

\textbf{Integration.} Research history (needs an externally supplied
closed segment)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive d725f6b8 2026-12-27
  14:36 +08; file PT019-KEY-8-A00.zip; SHA-256 ea9daadc\ldots\allowbreak{}74d96e8b
\item
  ② earliest Lean pass: 2026-12-27; K8.join; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 14:36 +08 (A03 replay ×2 PASS; commit
  d725f6b8)
\item
  ④ A00-R sign-off: SIGN-008; date 2026-12-27 (7c4ab89d 15:58 +08);
  covers: 20 local PROOF, 35 TEST; GLM circling alarm confirmed
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L20{]} Lemma 4.5 and Thm 5.1
  (numbers unconfirmed, page not opened by second seat; recent preprint,
  not refereed; k fast rows added to a safe window, 4k ≲ N); k = 1:
  {[}L2{]} §7.1; related: {[}L16{]} §4, Thm 7(b) (two fast runners
  together) and {[}L18{]} Prop. 8.2. Conditions differ: KEY-8 starts
  from a supplied safe segment and uses the length 2k/(NS) under 4k ≤ N
  + 2. (Hesper (A03) subagent 2027-01-03; second check Puck (A08)
  2027-01-03: agree; {[}L16{]}, {[}L18{]} added.)
\end{itemize}

\paragraph{21 · KEY-9 smaller-count split}

\textbf{Statement.} Split W = U ++ V with m = \textbar U\textbar{} + 1;
take an m-runner sub-solution (threshold 1/m) and round endpoints back
to N runners. Applies when mH ≤ s (cut), or P, or a single deletion F
(read from the input only).

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: H, s and the conditions P and F are not defined in the
extracted statement.

\textbf{Where it fails, or the first recorded gap.} Under the induction
hypothesis (IH) on fewer runners, it fails when every legal split fails
(the split types cut, P and F are named in the pack and not restated
here; inventory). It depends on induction on smaller N.

\textbf{Verification.} 280 local PROOF (260 panel facets), 42 TEST.

\textbf{Integration.} Research history (reduction; depends on the
smaller-N induction hypothesis)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive 14197a75 2026-12-27
  16:58 +08; file PT019-KEY-9-A00.zip; SHA-256 d1f36907\ldots \allowbreak{}afa95ecc
\item
  ② earliest Lean pass: 2026-12-27; K9.cut, rounded, charge, drop,
  drop\_one; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 16:58 +08 (A03 replay ×2 PASS, 64
  modules byte-identical; commit 14197a75)
\item
  ④ A00-R sign-off: SIGN-009; date 2026-12-27 (49af5730 17:38 +08);
  covers: 280 local PROOF (260 panel facets), 42 TEST
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L2{]} §7.1; {[}L18{]} Prop. 8.1;
  {[}L20{]} Lemma 4.5 (number unconfirmed, page not opened by second
  seat). Same idea (solve the slow part at a stronger threshold, fit the
  fast rows near it); KEY-9 handles many rows at once with a cut
  condition such as mH ≤ s and endpoint rounding. {[}L16{]} §4, Thm 7(b)
  covers a special case with two fast rows. (Hesper (A03) subagent
  2027-01-03; second check Puck (A08) 2027-01-03: agree; {[}L16{]}
  added.)
\end{itemize}

\paragraph{24 · KEY-12B same-box residue-difference descent}

\textbf{Statement.} If the primitive height M exceeds H(N) =
(N(N−1)/2)\^{}(N−2), build an (N−2)-row sub-table (one runner fewer, top
speed lowered); any valid sub-time a/d lifts to a safe time of the given
table.

\textbf{Worked example.} N = 4, V = (1,2,37), t = 38/111. D3 margins
(41,29,37). (Only the final D3 is checked here; the descent height is in
PT-019 §4.)

\textbf{Where it fails, or the first recorded gap.} A minimal
counterexample, if one exists, has primitive height at most H(N), so
only a finite box is left; for N ≥ 8 that box has not been checked
(OPEN).

\textbf{Verification.} 2 local PROOF (internal label).

\textbf{Integration.} Candidate, not completed (reduction layer; finite
box for N ≥ 8)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-27 (in-file); archive 2eb0f122 2026-12-27
  19:57 +08; file PT019-KEY-12B-A00.zip; SHA-256 25034ef8\ldots \allowbreak{}fbc1218a
\item
  ② earliest Lean pass: 2026-12-27; GateB.extend, height\_gate,
  remaining; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 19:57 +08 (A03 replay ×2 PASS, hv
  24,060 tables; commit 2eb0f122)
\item
  ④ A00-R sign-off: RV-KEY13 AstraR; date 2026-12-27 (52d87d01 21:32
  +08); covers: 2 local PROOF
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L6{]} Thm 1.3; {[}L7{]} Thm A
  (different bound and reduction). (Puck (A08) 2027-01-02; second check
  Hesper (A03) subagent 2027-01-03: confirmed.)
\end{itemize}

\paragraph{29 · KEY-15 permitted modulus k/(Nq)}

\textbf{Statement.} Choose k/(Nq) from a specified modulus list. Applies
when modulus eligibility holds and, within the coefficient cap, no legal
row-wise factor assignment exists.

\textbf{Worked example.} Boundary example: N = 7, V = (7771855, 7762489,
1, 2, 3, 4). The first two rows are 7·(5·13·19·29·31) and
7·(17·37·41·43), so each of the nine listed primes q has a row divisible
by 7q and every k/(7q) is blocked; t = 2/11 passes instead, D3 margins
(24,17,3,17,24,10).

\textbf{Where it fails, or the first recorded gap.} It gives no
guarantee when a legal assignment exists: with q = p, a legal assignment
lets one build a table that blocks the whole list. For N = 7 and r = 2
the recorded cutoff is 1,110,264 (inventory); A00-R gives 1,110,265 as
the first height at which the nine-denominator list loses its full-box
guarantee (the assignment is defined in the pack and not restated here).

\textbf{Verification.} 8 local PROOF.

\textbf{Integration.} Candidate, not completed (finite, decidable
modulus permission)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-27 (in-file); archive f798d2ae 2026-12-27
  22:46 +08; file PT019-KEY-15-A00.zip; SHA-256 e9605bbf\ldots\allowbreak{}28c11fe5
\item
  ② earliest Lean pass: 2026-12-27; Rows.places\_iff, check\_iff, force,
  complete\_iff, seven\_exact, cutoff, edge\_blocked, edge\_safe;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 22:46 +08 (CI run 52123247667 ×2
  PASS, 61 modules; commit f798d2ae)
\item
  ④ A00-R sign-off: RV-KEY15 AstraR (seats zip); date 2026-12-27
  (75f9080b 23:10 +08); covers: 8 local PROOF
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L1{]} Lemma 6 and §6 (definition of
  coverage); {[}L23{]} Def. 3 and Lemma 5. Same denominator (k+1)p = Nq
  and the same implication: the absence of a divisible speed gives a
  witness at such a time. KEY-15 (pack §1\textendash{}2) is a related, more
  specific packaging; its bounded factor-assignment equivalence is not
  in the passages read. The list and eligibility of PT-019 Appendix A
  are themselves only partly stated. (Hesper (A03) subagent 2027-01-03
  (searched-none); second check Puck (A08) 2027-01-03: partial,
  reclassified close.)
\end{itemize}

\paragraph{33 · KEY-22 Σ \textgreater{} H descent}

\textbf{Statement.} If the sum of the speeds exceeds H =
(N(N−1)/2)\^{}(N−2), lift from the smaller-N result; a minimal
counterexample must have Σ ≤ H. This is a sum bound, distinct from the
maximum bound of item 24.

\textbf{Worked example (added in v0.2).} The bound H and one table above
it (drafting seat, TEST 2027-01-03). H = (N(N−1)/2)\^{}(N−2) gives H =
3, 36, 1000, 50625 for N = 3, 4, 5, 6. For N = 4, V = (1,2,40) has Σ =
43 \textgreater{} H = 36; an exhaustive search over a/160 finds the safe
time t = 41/160, D3 margins (4, 152, 0). This is consistent with the
statement; the lift construction of KEY-22 itself is not extracted, so
the time above was found by search, not by the lift.

\textbf{Where it fails, or the first recorded gap.} A minimal
counterexample must have Σ ≤ H (inventory), so the descent works only
under the induction hypothesis on fewer runners.

\textbf{Verification.} Lean by A03 Hesper (not the proposer); unsigned
(TEST); no non-author rebuild found (※).

\textbf{Integration.} Research history (reduction)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (KEY-22 md header); Lean by A03 Hesper
\item
  ① earliest record: 2026-12-27 (in-file); archive 532ad9ef 2026-12-27
  22:55 +08; file PT019-KEY-22-A00.zip; SHA-256 a56ffb68\ldots\allowbreak{}3364b87f
\item
  ② earliest Lean pass: 2026-12-27 22:54 +08 (archive c7cbf5bc);
  key22lean/lean/Key22.lean GateB.descend\_sum, extend\_sum,
  minimal\_sum, all\_iff\_sum (A03 formalisation); toolchain Lean 4.16.0
  (core only)
\item
  ③ non-author rebuild: ※ (Lean author is A03; no non-author rebuild of
  key22lean found)
\item
  ④ A00-R sign-off: none (TEST)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L7{]} Thm A (subset-gcd sum);
  {[}L1{]} Cor. 3 (product form). Same direction, different statement.
  (Puck (A08) 2027-01-02; second check Hesper (A03) subagent 2027-01-03:
  confirmed.)
\end{itemize}

\paragraph{35 · KEY-35 lift\_all}

\textbf{Statement.} lift\_all: if the core is safe at A/D and the outer
rows (x, d) are units, there is j such that denominator qD and numerator
A + (j ± 1)D keep the whole table safe in both directions. Applies when
d \textbar{} q, UnitAt(q, x) and yd + xe ≤ N (including the diagonal 2xd
≤ N).

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: y, e and the outer rows (x, d) are not defined far
enough in the extracted statement to check UnitAt or the inequality.

\textbf{Where it fails, or the first recorded gap.} It needs a core
solution supplied from outside (S class, Appendix C). The same pack
records a method COUNTEREXAMPLE for KEY-33 (header).

\textbf{Verification.} 14 local PROOF.

\textbf{Integration.} Research history (needs a supplied core solution)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-28 (in-file); archive 001d8622 2026-12-28
  06:43 +08; file PT019-KEY-33-35-A00.zip; SHA-256
  597fe02b\ldots\allowbreak{}3e27fb9a
\item
  ② earliest Lean pass: 2026-12-28; A00K35.lift\_all + 13 others;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 06:43 +08 (A03 Lean K33\textendash{}K35 ×2
  clean; commit 001d8622); A08 REBUILD-KEY33-35-A08.md
\item
  ④ A00-R sign-off: SIGN-KEY33-35 §2.1; date 2026-12-28 (2f9cc23b 07:00
  +08); covers: 14 local PROOF
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L19{]} §3.3 (recent preprint, not
  refereed) and, closer for a single unit outer row, {[}L1{]} proof of
  Lemma 5; also {[}L18{]} §4, third observation. All lift a core
  solution along (A + jD)/(qD) = A/(qD) + j/q with the core unchanged;
  KEY-35 §3 selects the two neighbouring positions j ± 1 under its own
  size conditions. (Hesper (A03) subagent 2027-01-03; second check Puck
  (A08) 2027-01-03: agree; {[}L1{]}, {[}L18{]} added.)
\end{itemize}

\paragraph{36 · KEY-39 same-N replacement re-attach}

\textbf{Statement.} Same-N low-sum replacement: when Cover holds, the
same A/D that is safe for any sub-table is returned unchanged to the
parent table. Applies under Valid, Cover (m(N·ρ + y) ≤ N·b) and Smaller.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: ρ, y, b, m and the predicates Valid and Smaller are not
defined in the extracted statement.

\textbf{Where it fails, or the first recorded gap.} Pack statement
A00K39.misses: for every Y there is a pair (b, k) for which the
condition Fits fails (conditions named in the pack, not restated here).
For the same N, the descent needs the lexicographic order on (N, ΣW).

\textbf{Verification.} 11 local PROOF, 26 TEST.

\textbf{Integration.} Research history (reduction; depends on the
induction hypothesis)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-28 (in-file); archive 631ea954 2026-12-28
  07:40 +08; file PT019-KEY-36-39-A00.zip; SHA-256
  f6298970\ldots\allowbreak{}7feccff4
\item
  ② earliest Lean pass: 2026-12-28; A00K39.lift, finite\_cover, misses
  (11); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 07:40 +08 (A03 Lean 37 decls ×2
  clean; commit 631ea954); Puck rebuild PASS (8a08a90c)
\item
  ④ A00-R sign-off: SIGN-KEY36-39; date 2026-12-28 (8a08a90c 07:56 +08);
  covers: 11 local PROOF, 26 TEST
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{searched-none} \textemdash{} no "same fraction returned
  under a cover inequality" statement found (queries in §8.3; also read
  {[}L18{]} §8, {[}L20{]} §4\textendash{}5). Related only, from the second check:
  {[}L22{]} Lemmas 2.2\textendash{}2.3 (coverage by bad intervals, used for tight
  sets), {[}L5{]} Thm 1.3 and §8, {[}L3{]} Lemma 3.2; none has
  KEY-39\textquotesingle s inequality m(Nρ\_b(yk) + y) ≤ Nb. (Hesper
  (A03) subagent 2027-01-03; second check Puck (A08) 2027-01-03: agree.)
\end{itemize}

\paragraph{37 · KEY-42 same-window handoff 28 → 17}

\textbf{Statement.} Same-window handoff: a contrapositive re-attach from
a fixed 28-window to 17. Applies under the same-window necessary
condition. Details not extracted.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: details not extracted.

\textbf{Where it fails, or the first recorded gap.} It needs a segment
supplied from outside (S class). No failing input is recorded ※.

\textbf{Verification.} 9 local PROOF.

\textbf{Integration.} Research history (needs a supplied segment)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (HANDOFF40 header "A00 → Tuzi → A03")
\item
  ① earliest record: 2026-12-28 (in-file); archive 3fd16fbe 2026-12-28
  08:30 +08; file PT019-KEY-40-42-A00.zip; SHA-256
  98f99cee\ldots\allowbreak{}395f30db
\item
  ② earliest Lean pass: 2026-12-28; fee28, every28, transfer (9);
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 08:30 +08 (A03 Lean 53 decls ×2
  clean; commit 3fd16fbe); Puck rebuild PASS (58007b2e)
\item
  ④ A00-R sign-off: SIGN-KEY40-42; date 2026-12-28 (58007b2e 08:51 +08);
  covers: 9 local PROOF
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} no formula in PT-019 Appendix A.
  (Hesper (A03) subagent 2027-01-03; second-seat check pending.)
\end{itemize}

\paragraph{38 · KEY-46 relation-ladder exit}

\textbf{Statement.} Relation-ladder exit: stepwise shifts along a
feasible relation ladder, within a budget, give an exit time. Details
not extracted.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: details not extracted.

\textbf{Where it fails, or the first recorded gap.} It needs an input
supplied from outside (S class). No failing input is recorded ※.

\textbf{Verification.} 18 local PROOF (KEY-46).

\textbf{Integration.} Research history (needs supply)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-28 (in-file); archive 24148e27 2026-12-28
  10:57 +08; file PT019-KEY-46-48-A00.zip; SHA-256
  11394e5a\ldots \allowbreak{}c8766702
\item
  ② earliest Lean pass: 2026-12-28; A00K46.build\_exit, ladder\_exit;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 10:57 +08 (A03 Lean 91 ×2 clean;
  commit 24148e27); A08 rebuild 91/91 ×2 (155a44e5 11:23)
\item
  ④ A00-R sign-off: SIGN-KEY46-48 (+R2, R3); date 2026-12-28 (155a44e5
  11:23; f4fac3d2 11:48; 4530dcb2 12:03 +08); covers: KEY-46 18 local
  PROOF
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} no formula in PT-019 Appendix A.
  (Hesper (A03) subagent 2027-01-03; second-seat check pending.)
\end{itemize}

\paragraph{39 · KEY-48 phase junction}

\textbf{Statement.} Phase junction: two families of times re-attached
row by row, given margins. Details not extracted.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: details not extracted.

\textbf{Where it fails, or the first recorded gap.} It needs an input
supplied from outside (S class). No failing input is recorded ※.

\textbf{Verification.} 26 local PROOF (KEY-48, including 6 Six.lean
lines in R3).

\textbf{Integration.} Research history (needs supply)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-28 (in-file); archive 24148e27 2026-12-28
  10:57 +08; file PT019-KEY-46-48-A00.zip; SHA-256
  11394e5a\ldots \allowbreak{}c8766702
\item
  ② earliest Lean pass: 2026-12-28; A00K48.phase\_exit, family\_child;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 10:57 +08 (A03; commit 24148e27); A08
  rebuild 91/91 ×2 (155a44e5)
\item
  ④ A00-R sign-off: SIGN-KEY46-48 (+R2, R3 six); date 2026-12-28
  (155a44e5 11:23; R3 4530dcb2 12:03 +08); covers: KEY-48 26 local PROOF
  (incl. 6 Six.lean lines in R3)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} no formula in PT-019 Appendix A.
  (Hesper (A03) subagent 2027-01-03; second-seat check pending.)
\end{itemize}

\paragraph{40 · KEY-50/51 weighted and corrected exits}

\textbf{Statement.} Weighted and corrected exits: an abstract Cell
witness is turned into a grid point or an endpoint. Applies on a common
time axis under a moment condition or on a positive-weight grid. Details
not extracted.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: details not extracted; the Cell witness and the moment
condition are not stated.

\textbf{Where it fails, or the first recorded gap.} A table of odd
speeds with 85 runners, safe at t = 1/2, refutes the claim that these
exits always apply (commit cdc01f74; inventory).

\textbf{Verification.} KEY-50 14 + KEY-51 12 local PROOF.

\textbf{Integration.} Research history (universality refuted by an
85-runner table)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-28 (in-file); archive cdc01f74 2026-12-28
  12:09 +08; file PT019-KEY-49-51-A00.zip; SHA-256
  de092a46\ldots\allowbreak{}3a5f0dea
\item
  ② earliest Lean pass: 2026-12-28; A00K50.raw\_exit/weighted\_exit,
  A00K51.boosted\_exit/fine\_exit; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 12:09 +08 (A03 Lean 53 ×2 clean;
  commit cdc01f74); A08 rebuild 76/76 ×2 (f61accdd 12:48)
\item
  ④ A00-R sign-off: SIGN-KEY49-51 (+INCL-49S, R2); date 2026-12-28
  (f61accdd 12:48; a777be16 13:54 +08); covers: KEY-50 14 + KEY-51 12
  local PROOF
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} no formula in PT-019 Appendix A.
  (Hesper (A03) subagent 2027-01-03; second-seat check pending.)
\end{itemize}

\paragraph{42 · KEY-53 valid-strip common safe grid point}

\textbf{Statement.} A common safe grid point on a valid strip, in common
coordinates. Details not extracted.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: details not extracted.

\textbf{Where it fails, or the first recorded gap.} It needs an input
supplied from outside (S class). No failing input is recorded ※.

\textbf{Verification.} 8 local PROOF.

\textbf{Integration.} Research history (needs supply)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-28 (in-file); archive 5be0b6c2 2026-12-28
  13:59 +08; file PT019-KEY-52-54-A00.zip; SHA-256
  2623d500\ldots \allowbreak{}b176d006
\item
  ② earliest Lean pass: 2026-12-28; A00K53.charge, ticket, length\_all,
  hole, survivor, gap, pass\_row, certified; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 13:59 +08 (A03 Lean ×2 K53 OK; commit
  5be0b6c2); A08 rebuild 74/74 (8e957e00)
\item
  ④ A00-R sign-off: SIGN-KEY52-54-PARITY; date 2026-12-28 (dad8ff40
  14:52 +08); covers: 8 local PROOF
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} no formula in PT-019 Appendix A.
  (Hesper (A03) subagent 2027-01-03; second-seat check pending.)
\end{itemize}

\paragraph{45 · KEY-59/70/72/73 sub-table lift-back}

\textbf{Statement.} Minimal-counterexample relay sub-tables lifted back:
a sub-table Accept gives Joint (subtime); route lifts lift\_pass /
child\_lifts with time denominator NL. Applies under Minimal, Clock and
route-band conditions. Details not extracted.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: details not extracted; Minimal, Clock and the route
bands are not stated.

\textbf{Where it fails, or the first recorded gap.} The recorded limit
is the statement Relay68.unavoidable\_descent: under the condition
Minimal, a proper half-chain that misses one step forces a Hard step
from a higher to a lower row (Minimal and Hard are conditions named in
the pack, not restated here; inventory).

\textbf{Verification.} KEY-59 45/45; KEY-69..73 82 net (batches fully
signed).

\textbf{Integration.} Research history (reduction)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-28 (KEY-59 in-file); archive 1a66f793
  2026-12-28 20:14 +08; KEY-69..73 pack 2026-12-29 (4d9f0d17 08:46 +08);
  file PT019-KEY-69-73-A00.zip; SHA-256 9a9911c1\ldots\allowbreak{}859efb16;
  723eba6c\ldots\allowbreak{}7957adcd
\item
  ② earliest Lean pass: 2026-12-28 (KEY-59); 2026-12-29 (KEY-69..73);
  Relay59.subtime; Relay70.lift\_pass/descend;
  Relay72.same\_time/child\_safe; Relay73.child\_lifts/descend\_full;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 20:14 +08 (KEY-59 replay ×2 PASS,
  1a66f793); 2026-12-29 08:46 +08 (KEY-69..73 replay PASS, 4d9f0d17) and
  A03 2nd replay 09:51 (3ecb183f)
\item
  ④ A00-R sign-off: SIGN-KEY59 (+R2, R3); SIGN-KEY69-73 (+R2); date
  2026-12-28 (1beebb3d 20:40 → eafa35ac 21:11); 2026-12-29 (3ecb183f
  09:51; 69d18032 10:08 +08); covers: KEY-59 45/45; KEY-69..73 82 net
  (batches fully signed)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} no explicit formula in PT-019
  Appendix A. (Hesper (A03) subagent 2027-01-03; second-seat check
  pending.)
\end{itemize}

\paragraph{46 · KEY-79 top-row replacement WG}

\textbf{Statement.} WG top-row replacement: replace the top speed M by a
smaller w and compare the endpoints of the old and new tables. Applies
for N ≥ 3, a nonempty positive residual table and a strong-threshold
time; the full range is that of the statement WG.

\textbf{Worked example.} N = 5, V = (1,2,5,6), t = 3/11. D3 margins
(4,14,9,9). (Only the final D3 is checked; the replacement step is not
rebuilt.)

\textbf{Where it fails, or the first recorded gap.} The replacement
cannot be iterated. KEY-78 (A00-R note, inventory) shows that a minimal
counterexample has M ≤ (N−1)(R−1), with R as defined in the pack; the
matching height bound (H in the record) is OPEN.

\textbf{Verification.} WG 4 + KEY-79..82 52/52 local PROOF. No
non-author rebuild of WG other than the A00-R check during sign-off (※).

\textbf{Integration.} Research history (not iterable)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A03 Hesper (WG note "KEY-79 A03 attempt (Hesper\ldots)");
  A00 Astra (Relay79, KEY-79..82 summary)
\item
  ① earliest record: 2026-12-29 13:40 +08 (A03 note, in-file); archive
  488764c7 2026-12-29 13:52 +08; file PT019-KEY79-A03-WG.zip; SHA-256
  60455a1d\ldots\allowbreak{}10e627dd
\item
  ② earliest Lean pass: 2026-12-29 13:52 +08 (WG, A03); 2026-12-29
  (Relay79, A00 KEY-79..82 pack 90945734 15:05); WG.lean (4) +
  Relay79.witness / witness\_any; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: ※ for WG (A03 author; A00-R check is the
  sign-off); KEY-79..82 replay ×2 PASS 2026-12-29 15:05 +08 (90945734)
\item
  ④ A00-R sign-off: SIGN-KEY79-WG; SIGN-KEY79-82 (+R2); date 2026-12-29
  (e3bfebea 14:08; 6e1b9f54 15:42; 45eed131 15:58 +08); covers: WG 4
  local PROOF + KEY-79..82 52/52
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} PT-019 Appendix A gives no
  formula; related only: {[}L20{]} (bounds comparing a table with a
  modified one; page not opened by second seat). (Hesper (A03) subagent
  2027-01-03; second-seat check pending.)
\end{itemize}

\paragraph{47 · KEY-82A First(1,Nu)}

\textbf{Statement.} t = 1/(N·u). Applies for N ≥ 3, 0 \textless{} u ≤ R,
Bounds and Ratio (as read by the literature seat: after removing the
fastest M, with slowest u and fastest R remaining, (N+1)R ≤ (N−1)²·u,
that is (N+1)R ≤ (N−1)(N−1)u).

\textbf{Worked example.} N = 4, V = (4,5,6), t = 1/16 (trigger: removing
M = 6 leaves u = 4, R = 5, and (N+1)R = 25 ≤ (N−1)(N−1)u = 36). D3
margins (0,4,8).

\textbf{Where it fails, or the first recorded gap.} Whether the rule
still gives a time outside the opening window is OPEN (inventory).

\textbf{Verification.} 10 local PROOF (the 82A part of SIGN-KEY82AB).

\textbf{Integration.} Candidate, not completed (could replace C5 by a
signed version)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-29 (in-file); archive d975b954 2026-12-29
  18:57 +08; file PT019-KEY-82A-82B-A00.zip; SHA-256
  65e6ec82\ldots\allowbreak{}1e8a5174
\item
  ② earliest Lean pass: 2026-12-29; Relay82A.first\_row, first\_safe,
  left\_first, slice\_cert (10); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-29 18:57 +08 (replay ×2 PASS, A03 spot
  6732/0; commit d975b954)
\item
  ④ A00-R sign-off: SIGN-KEY82AB; date 2026-12-29 (321d2284 19:33 +08);
  covers: 10 local PROOF (82A part of +27)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} as 11 ({[}L2{]} §7.1; closer {[}L17{]}
  Thms 6\textendash{}7); the 82A ratio condition is not in the passages cited.
  (Puck (A08) 2027-01-02; second check Hesper (A03) subagent 2027-01-03:
  confirmed; reference {[}L17{]} added by the second check.)
\end{itemize}

\paragraph{48 · KEY-82B top-row window pick}

\textbf{Statement.} t = (Nk+1)/(NM), with k chosen by the Sharp window.
Applies for N ≥ 3, 0 \textless{} u ≤ M and Sharp (opening-lap window).

\textbf{Worked example.} N = 4, V = (5,6,31), t = 9/124. D3 margins
(56,92,0).

\textbf{Where it fails, or the first recorded gap.} Under the condition
Sharp, the case Full is excluded (sharp\_stop). A minimal counterexample
outside the opening lap is OPEN (Sharp and Full are named in the pack,
not restated here).

\textbf{Verification.} 17 local PROOF; sharp\_iff limited to the same
opening window and all M ≥ R.

\textbf{Integration.} Candidate, not completed (could replace the +
branch of C6 by a signed version)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-29 (in-file); archive d975b954 2026-12-29
  18:57 +08; file PT019-KEY-82A-82B-A00.zip; SHA-256
  65e6ec82\ldots\allowbreak{}1e8a5174
\item
  ② earliest Lean pass: 2026-12-29; Relay82B.picked, pick\_safe,
  pick\_complete, sharp\_stop, exit\_first (17); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-29 18:57 +08 (replay ×2 PASS; commit
  d975b954)
\item
  ④ A00-R sign-off: SIGN-KEY82AB; date 2026-12-29 (321d2284 19:33 +08);
  covers: 17 local PROOF; sharp\_iff limited to same opening window and
  all M≥R
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} the time is the endpoint (k + 1/N)/M of
  the safe set described in {[}L5{]} §9, second paragraph, for v = M
  (recent preprint, not refereed); the choice within a window around a
  sub-solution is related to {[}L2{]} §7.1 and {[}L18{]} Prop. 8.1. The
  Sharp window rule and pick\_complete are not in the passages cited.
  (Hesper (A03) subagent 2027-01-03; second check Puck (A08) 2027-01-03:
  agree.)
\end{itemize}

\paragraph{51 · FB-10 shift lemma top\_shift}

\textbf{Statement.} top\_shift: with denominator M + j, if row j passes
at a/(M+j), then row M passes at the same fraction (the top row M
behaves as j). Same N, a and tail W.

\textbf{Worked example.} N = 3, V = (6,5), t = 1/9. D3 margins (0,3).

\textbf{Where it fails, or the first recorded gap.} No failing input is
recorded; the lemma is an equivalence used in reductions ※.

\textbf{Verification.} 29 net local PROOF. No non-author rebuild
recorded (※): the intake commit names no replay, and the sign-off record
says "replayed" without actor or date.

\textbf{Integration.} Research history (reduction tool)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: Fable (pack title "Fable（第二主线）", file -FABLE; card
  issued by A03 via Puck)
\item
  ① earliest record: 2026-12-29 (in-file); archive 8dcb17ac 2026-12-29
  10:47 +08; file PT019-FB-10-FABLE.zip; SHA-256 863883fe\ldots\allowbreak{}0dad62dc
\item
  ② earliest Lean pass: 2026-12-29; FB10.fold\_shift, passes\_shift,
  top\_shift, top\_shift\_dup; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: ※ (intake commit 8dcb17ac names no replay;
  SIGN-FB10 states FB10.lean "已通過重放", actor/date not given)
\item
  ④ A00-R sign-off: SIGN-FB10 (+R2); date 2026-12-29 (1fbc67a3 11:14;
  4e2931ef 11:28 +08); covers: FB-10 29 net local PROOF
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L2{]} §2 eq. (4): the identity
  behind top\_shift (M ≡ −j mod M + j, so at a/(M+j) the speeds M and j
  are at equal distances from the start); also {[}L18{]} Prop. 4.1 and
  {[}L1{]} proof of Lemma 6. The cited sources use it to locate optimal
  times; FB-10 states it as a substitution that moves a passing time
  between rows. Third-seat reclassification split: DeepSeek SAME
  ({[}L2{]} §2 eq. (4)), Qwen CLOSE; stays close (§8.7). (Hesper (A03)
  subagent 2027-01-03; second check Puck (A08) 2027-01-03: agree;
  {[}L18{]}, {[}L1{]} added.)
\end{itemize}

\paragraph{53 · AB45.small\_pass}

\textbf{Statement.} t = (2N+1)/(2Nh): every row with 0 \textless{} v ≤ N
and v ≠ h passes (positive speeds only; for example N = 5, h = 2, v = −2
gives distance 1/10 \textless{} 1/5 at t = 11/20). Applies for 0
\textless{} h and 2h ≤ N.

\textbf{Worked example.} N = 5, h = 2, V = (1,3,4,5), t = 11/20. D3
margins (25,15,0,5).

\textbf{Where it fails, or the first recorded gap.} It controls only
rows v ≤ N (rows above N are not controlled), and it needs 2h ≤ N.

\textbf{Verification.} Part of the 22 local PROOF of SIGN-AB45-G (only
the fold distance; numerator legality is in exists\_large). The signer
A00-R also wrote the Lean file.

\textbf{Integration.} Candidate, not completed (controls only rows v ≤
N)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00-R (RV-AB45 FOLLOWUP: "Gap45.lean 由 A00-R 撰寫"); the
  formula was not found by a text search (grep) of the Astra A/B debate
  records
\item
  ① earliest record: 2026-12-30 (in-file "2026-12-30（MYT）"); archive
  7b962aae 2026-12-30 16:04 +08; file PT019-A00R-RV-AB45.zip; SHA-256
  59309b78\ldots\allowbreak{}53594949; b70e127c\ldots\allowbreak{}4e60506c
\item
  ② earliest Lean pass: 2026-12-30; AB45.small\_pass (Gap45.lean, 22
  thms); toolchain Lean 4.16.0 (commit 128a1e6b0a82)
\item
  ③ non-author rebuild: 2026-12-30 16:04 +08 (Hesper A03 replay ×2 PASS,
  22/22 reports \textemdash{} replay log; commit 7b962aae)
\item
  ④ A00-R sign-off: SIGN-AB45-G-AB88; date 2026-12-30 (bc460e25 16:29
  +08); covers: 22 local PROOF incl. small\_pass (only fold distance;
  numerator legality in exists\_large). Note: signer A00-R also wrote
  Gap45.lean
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{same} \textemdash{} {[}L3{]} proof of Lemma 2.2, p. 4 (t0 =
  (2n+1)/(2nx)); the stated range differs (AB45 allows 2h = N). (Puck
  (A08) 2027-01-02; second check Hesper (A03) subagent 2027-01-03:
  confirmed.)
\end{itemize}

\subsubsection{7.4 Counting and existence results}

\paragraph{25 · KEY-12C-5 five runners}

\textbf{Statement.} Five runners: if no speed is a multiple of 5, t =
1/5; otherwise t\_j = (x + j)/5 with x built by branches on 0, 1 or 2\textendash{}3
multiples. N = 5, any height.

\textbf{Worked example.} N = 5, V = (1,2,3,4), t = 1/5. D3 margins
(0,5,5,0).

\textbf{Where it fails, or the first recorded gap.} None: the case N = 5
has no counterexample.

\textbf{Verification.} Local PROOF (internal label): the 12C record, 7
statements in total (N = 5 for all tables).

\textbf{Integration.} Candidate (fixed N = 5)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-27 (in-file); archive 21ff201a 2026-12-27
  19:57 +08; file PT019-KEY-12C-A00.zip; SHA-256 341dbc46\ldots \allowbreak{}f01599a3
\item
  ② earliest Lean pass: 2026-12-27; FiveC.signed\_five, fifth\_box;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 19:57 +08 (A03 replay ×2 PASS; commit
  21ff201a)
\item
  ④ A00-R sign-off: RV-KEY13 AstraR; date 2026-12-27 (52d87d01 21:32
  +08); covers: 12C total 7 local PROOF (N=5 ∀)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{same (result)} \textemdash{} {[}L10{]}. The result belongs
  to its authors. The group has its own derivation and a Lean file;
  whether the construction differs from that of {[}L10{]} was not
  checked. (result known (PT-019 reference list); the construction was
  not compared by either pass.)
\end{itemize}

\paragraph{26 · KEY-12C-count counting theorem}

\textbf{Statement.} Counting theorem: with p = 2N + g (g odd), if L\_p
\textgreater{} U\_p + E\_p then a/p or the shifted (aNu + g)/(pNu)
passes. When 2N + 1 is prime, every table with speeds ≤ 2N passes.

\textbf{Worked example.} N = 5, V = (1,2,7,10), t = 4/11. D3 margins
(9,4,14,9).

\textbf{Where it fails, or the first recorded gap.} For each odd g with
L\_p ≤ U\_p + E\_p the theorem says nothing (inventory).

\textbf{Verification.} Signed as the counting part of the 12C record (7
statements); name-by-name match ※.

\textbf{Integration.} Candidate, not completed

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-27 (in-file); archive 21ff201a 2026-12-27
  19:57 +08; file PT019-KEY-12C-A00.zip; SHA-256 341dbc46\ldots \allowbreak{}f01599a3
\item
  ② earliest Lean pass: 2026-12-27; §3 counting theorems (names not
  itemised ※); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 19:57 +08 (A03 replay ×2 PASS; commit
  21ff201a)
\item
  ④ A00-R sign-off: RV-KEY13 AstraR; date 2026-12-27 (52d87d01 21:32
  +08); covers: counting part of the 12C 7 statements; name-by-name
  match ※
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L5{]} proof of Lemma 3.2 (recent
  preprint, not refereed; residue counts on ℓ/q with q just above 2n,
  then a shift u/(nq), where KEY-12C uses g/(pNu)); {[}L6{]} Lemma 5.1;
  {[}L2{]} §8.2, Thm 23 and the corollary after it overlap in scope with
  the prime-2N+1 corollary but do not give that grid time. The explicit
  inequality L\_p \textgreater{} U\_p + E\_p is not in the passages
  cited. (Hesper (A03) subagent 2027-01-03; second check Puck (A08)
  2027-01-03: agree.)
\end{itemize}

\paragraph{27 · KEY-13 six runners}

\textbf{Statement.} Six runners: no multiple of 6 gives 1/6; further
branches (one odd row by parity; 3\textendash{}4 multiples of 3 give x + j/3; a
single multiple of 3 with 6 \textbar{} M gives one of 30 times (k +
jM)/(6M); two give the four-point flip / quarter lemma). N = 6, any
height.

\textbf{Worked example.} N = 6, V = (1,2,3,4,5), t = 1/6. D3 margins
(0,6,12,6,0).

\textbf{Where it fails, or the first recorded gap.} None: the case N = 6
holds.

\textbf{Verification.} 5 local PROOF (N = 6 for all tables, no height
limit).

\textbf{Integration.} Candidate (fixed N = 6)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-27 (in-file); archive 92d9f85f 2026-12-27
  21:02 +08; file PT019-KEY-13-A00.zip; SHA-256 b88eda11\ldots\allowbreak{}153ad204
\item
  ② earliest Lean pass: 2026-12-27; SixD.six, signed\_six, sixth\_box,
  through\_six, residual; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 21:02 +08 (A03 replay ×2; commit
  92d9f85f)
\item
  ④ A00-R sign-off: SIGN-KEY13-AstraR; date 2026-12-27 (17944247 21:40
  +08); covers: 5 local PROOF (N=6 ∀, no height limit)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{same (result)} \textemdash{} {[}L11{]}, {[}L12{]}. (result
  known (PT-019 reference list); the construction was not compared by
  either pass.)
\end{itemize}

\paragraph{28 · KEY-14 seven runners}

\textbf{Statement.} Seven runners, with r the number of rows divisible
by 7: r = 0 gives 1/7; r = 3..5 re-attach a sub-time s + j/7; r = 1, 2
give t = k/(7q) (single q in \{13,19,25,31,37\}, double 5..43). N = 7,
any height, after primitivisation and height reduction: the modulus list
is used only for primitive boxes of height at most 21\^{}5. Without that
reduction the list alone does not suffice: V = (1,2,3,4,5,49579075),
whose last row is 7·13·19·25·31·37, blocks every k/(7q) for the five
single q, while t = 1/6 is safe (D3 margins (1,8,15,8,1,1)). The
seven-runner theorem at all heights and the sufficiency of this fixed
list are separate statements.

\textbf{Worked example.} N = 7, V = (1,2,3,4,5,6), t = 1/7. D3 margins
(0,7,14,14,7,0).

\textbf{Where it fails, or the first recorded gap.} The seven-runner
case holds; the fixed modulus list fails without the height reduction
(example in the statement; found in the final screening round by A00 and
A00-R, recomputed by Hesper).

\textbf{Verification.} 6 local PROOF (N = 7 for all tables).

\textbf{Integration.} Candidate (fixed N = 7)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-27 (in-file); archive c84baa09 2026-12-27
  22:33 +08; file PT019-KEY-14-A00.zip; SHA-256 61f8bcd3\ldots \allowbreak{}f9c8945e
\item
  ② earliest Lean pass: 2026-12-27; Deck.seven, signed\_seven, box7,
  seventh\_box, through\_seven; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 22:33 +08 (local 49/57 then OOM;
  GitHub Actions full ×2 PASS; commit c84baa09)
\item
  ④ A00-R sign-off: RV-KEY14 AstraR (seats zip); date 2026-12-27
  (25b9d417 22:52 +08); covers: 6 local PROOF (N=7 ∀)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{same (result)} \textemdash{} {[}L13{]}. (result known
  (PT-019 reference list); the construction was not compared by either
  pass.)
\end{itemize}

\paragraph{50 · FB-9 free-top counting}

\textbf{Statement.} Free-top counting: let G be the set of numerators a
\textless{} q at which W passes at a/q. If the total number of positions
blocked by the rows of T is less than \textbar G\textbar, some a
\textless{} q makes W ++ T pass at a/q.

\textbf{Worked example.} Sub-problem only (eight-runner threshold on
four rows): N = 8, V = (1,2,3,10\^{}20), t = 13/101. D3 margins
(3,107,211,3).

\textbf{Where it fails, or the first recorded gap.} The claim that the
pack\textquotesingle s statement FT feeds into free\_top (its wiring
claim) has a COUNTEREXAMPLE (A00-R on FB-9, df16fca8). The theorem says
nothing when the blocked positions add up to at least
\textbar G\textbar.

\textbf{Verification.} 16 local PROOF (+2 reused).

\textbf{Integration.} Candidate, not completed

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: Fable (pack title "Fable（第二主线）", file -FABLE; card
  issued by A03 via Puck)
\item
  ① earliest record: 2026-12-29 (in-file); archive a194357e 2026-12-29
  10:03 +08; file PT019-FB-9-FABLE.zip; SHA-256 2d563507\ldots\allowbreak{}126539b5
\item
  ② earliest Lean pass: 2026-12-29; FB9.free\_top, exists\_unplugged;
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-29 10:03 +08 (intake SUMS/Lean replay ×2
  identical; commit a194357e; Hesper working log 2026-12-29※)
\item
  ④ A00-R sign-off: SIGN-FB9 (+R2); date 2026-12-29 (df16fca8 10:39;
  28776907 10:51 +08); covers: 16 local PROOF (+2 reused)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L19{]} §3.3, union bound (a special
  case on one progression); {[}L13{]} Lemma 2 (Prime Filtering) and its
  proof; {[}L5{]} proof of Lemma 3.2; {[}L20{]} Lemma 4.5, discrete form
  (number unconfirmed). FB-9 is the general union bound on a finite set
  (if the added rows block fewer positions than are available, one
  survives); what is counted differs from the cited uses. (Hesper (A03)
  subagent 2027-01-03; second check Puck (A08) 2027-01-03: agree;
  {[}L13{]} added.)
\end{itemize}

\subsubsection{7.5 Other research history: time-cell attempts}

\paragraph{22 · KEY-10 G/H/T/D families}

\textbf{Statement.} Four families: G (divisible grouping), H
(half-integer marks), T (six runners (W, 2W, x, y, z) with at most 3
shifts), D (even N with 1/2 + 1/(Ng)). The conditions of each family
have not been extracted.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: the conditions of the four families are not extracted,
so no instance can be shown to satisfy them.

\textbf{Where it fails, or the first recorded gap.} A candidate only;
nothing guarantees which group is chosen for an arbitrary input
(inventory). No failing input is recorded ※.

\textbf{Verification.} 44 author Lean declarations, unreviewed; unsigned
(TEST).

\textbf{Integration.} Research history

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive 725e5720 2026-12-27
  17:34 +08; file PT019-KEY-10-A00.zip; SHA-256 f497f040\ldots \allowbreak{}d7c2dd41
\item
  ② earliest Lean pass: 2026-12-27; 44 K10 author declarations
  (unreviewed); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 17:34 +08 (A03 replay ×2 PASS; commit
  725e5720)
\item
  ④ A00-R sign-off: none (TEST)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} conditions not given, nothing to
  compare. (Hesper (A03) subagent 2027-01-03; second-seat check
  pending.)
\end{itemize}

\paragraph{23 · KEY-11 G-split read-in}

\textbf{Statement.} G-split read-in: σ\_d gives a scale and modulus,
followed by core extraction and re-attach. anyG\_iff needs (m, d) = 1.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: σ\_d, the scale and the core extraction are not defined
in the extracted statement.

\textbf{Where it fails, or the first recorded gap.} The KEY-6..11 line
was stopped (stop-loss, commit 962ff8e6) because no global decreasing
measure was found; only 7- and 8-runner inputs were left unresolved.

\textbf{Verification.} Author Lean (all\_splits, anyG\_iff, scan\_iff),
unreviewed; unsigned (TEST).

\textbf{Integration.} Research history

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive 962ff8e6 2026-12-27
  18:02 +08; file PT019-KEY-11-A00.zip; SHA-256 7382700a\ldots\allowbreak{}5a516921
\item
  ② earliest Lean pass: 2026-12-27; all\_splits, anyG\_iff, scan\_iff
  (author); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 18:02 +08 (A03 replay ×2 PASS; commit
  962ff8e6)
\item
  ④ A00-R sign-off: none (TEST)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} no explicit formula in PT-019
  Appendix A. (Hesper (A03) subagent 2027-01-03; second-seat check
  pending.)
\end{itemize}

\paragraph{32 · KEY-18..20 eight-, nine- and ten-runner templates}

\textbf{Statement.} Interval-width lower-bound templates: three for N =
8, one each for N = 9 and N = 10. Details not extracted.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: the template details are not extracted.

\textbf{Where it fails, or the first recorded gap.} The Lean files
Intervals18/19/20.lean fail as shipped (line 49 has an extra "hi", and
sorryAx appears); this is the first recorded gap. KEY-20 is rated
PARTIAL: condition (C) is checked only for p = 269.

\textbf{Verification.} Author Lean failed as shipped (an extra token
"hi" at line 49, sorryAx); compiled only after a one-token patch by A03,
later adopted by A00 (LEAN-R2). Unsigned (TEST).

\textbf{Integration.} Research history (instance templates)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (KEY-18/19/20 md headers)
\item
  ① earliest record: 2026-12-27 (in-file); archive 532ad9ef 2026-12-27
  22:55 +08; file outer.zip (PT019-KEY-18/19/20-A00); SHA-256
  53251ecf\ldots\allowbreak{}31c26fa8
\item
  ② earliest Lean pass: 2026-12-27 (A03-patched compile; author file
  failed as shipped); Intervals18/19/20.lean; toolchain Lean 4.16.0 ※
  (version not stated in commit; A00 LEAN-R2 adopted the fix)
\item
  ③ non-author rebuild: 2026-12-27 22:55 +08 (A03 one-token patch then
  compile, commit 532ad9ef); A00 adopted fix in LEAN-R2 (59f0607e
  2026-12-28 00:28 +08); rebuild-19 incl. Intervals18\textendash{}20 (0ee0166b
  2026-12-28 05:50 +08)
\item
  ④ A00-R sign-off: none (TEST); note: REBUILD-19: Intervals files
  rebuilt; auxiliary lemmas TEST
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} no formula in PT-019 Appendix A;
  the 8-, 9- and 10-runner results are known ({[}L1{]}; PT-019 refs
  {[}16{]}, {[}17{]}). (Hesper (A03) subagent 2027-01-03; second-seat
  check pending.)
\end{itemize}

\paragraph{34 · KEY-22S1/23 weighted box and shift grid}

\textbf{Statement.} Weighted box plus common shift grid: (m−1)S + G ≥
(m−1)H implies pairwise approximation and a common shift grid re-attach.
Applies to adjacent distinct ratios with the sum of the two largest
errors ≤ 4/(N(N−1)).

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: m, S, G and H are not defined in the extracted
statement.

\textbf{Where it fails, or the first recorded gap.} KEY-23 §4 on
(1,3,6): c = 1 gives 2/9, which fails; c = 2 gives 5/9, which passes.
The nearest-integer rule fails 208 times (A03 summary §2).

\textbf{Verification.} TEST only (REBUILD-19: A00K22S1 5 TEST, A00K23 4
TEST; no PROOF).

\textbf{Integration.} Research history

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (batch KEY-22-S1..26, per A03 SUMMARY of outer zip
  bd6bde8c\ldots)
\item
  ① earliest record: 2026-12-27; archive 989406c6 2026-12-27 23:11 +08;
  file PT019-KEY-22-26-A00-1e08c9bc58eb.zip, the outer zip of the batch,
  in the archive at a00-KEY22-26/a00/ (summarised in SUMMARY.md of the
  same folder); SHA-256 bd6bde8c\ldots \allowbreak{}ac7c87b7
\item
  ② earliest Lean pass: 2026-12-27 23:36 +08 (archive 869acd21, A00 Lean
  R1 11/12 clean); A00K22S1.gaps\_add/weighted; A00K23 (a00-LEAN2232
  logs; rebuild-r2/src); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 05:50 +08 (REBUILD-19: Puck 19/19 ×2
  and A00-R 19/19; commit 0ee0166b)
\item
  ④ A00-R sign-off: SIGN-REBUILD-19; date 2026-12-28 (0ee0166b 05:50
  +08); covers: A00K22S1 5 TEST, A00K23 4 TEST (no PROOF for these two)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} only a trigger inequality is
  given. (Hesper (A03) subagent 2027-01-03; second-seat check pending.)
\end{itemize}

\paragraph{54 · AB170 two six-runner families}

\textbf{Statement.} For N = 6 and the families (1, 12m, 15m, 16m, 20m)
and (1, 6m, 8m, 15m, 20m), m \textgreater{} 0: a = 2 + 7⌊m/2⌋, d = 7m.

\textbf{Worked example.} N = 6, V = (1,24,30,32,40) (m = 2), t = 9/14.
D3 margins (16,22,10,22,10).

\textbf{Where it fails, or the first recorded gap.} It covers only two
narrow six-runner families. The universal version of the Scene 170
criterion has a COUNTEREXAMPLE (RV-AB170 §1).

\textbf{Verification.} 15 local PROOF (\#15 = grid). The signer A00-R
also wrote the Lean file.

\textbf{Integration.} Research history (two narrow families)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00-R (Clock170.lean header "PT-019 AB170 • A00-R");
  underlying paper discussion Astra A vs B batch 2 (Sc 089\textendash{}170)
\item
  ① earliest record: 2026-12-30 (in-file); archive 394d10eb 2026-12-30
  17:45 +08; file PT019-A00R-RV-AB170.zip (checks/Clock170.lean);
  SHA-256 11714115\ldots\allowbreak{}71692e40; c8150192\ldots \allowbreak{}b7c1b8d0
\item
  ② earliest Lean pass: 2026-12-30; AB170.grid (Clock170.lean, 15 thms);
  toolchain Lean 4.16.0 (commit 128a1e6b0a82)
\item
  ③ non-author rebuild: 2026-12-30 17:45 +08 (Hesper replay PASS; commit
  394d10eb)
\item
  ④ A00-R sign-off: SIGN-AB170-G; date 2026-12-30 (6df92896 18:12 +08);
  covers: 15 local PROOF (\#15 = grid); signer A00-R also wrote
  Clock170.lean
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{searched-none} \textemdash{} no explicit time for these two
  families found (queries in §8.3). The existence of some lonely time
  for both families is a special case of {[}L11{]} Thm 2; {[}L18{]} Thm
  5.1 and Prop. 8.1 give explicit values for other parametric families;
  no source found gives a = 2 + 7⌊m/2⌋, d = 7m. (Hesper (A03) subagent
  2027-01-03; second check Puck (A08) 2027-01-03: agree; {[}L11{]} Thm 2
  added.)
\end{itemize}

\subsubsection{7.6 Boundaries, counterexamples and lines not adopted}

\paragraph{19 · KEY-7 few large rows (Thm A)}

\textbf{Statement.} Theorem A (few large rows): for N ≥ N0(k), if
\textbar W\textbar{} \textless{} N and at most k speeds exceed N while
the others lie in 1..N, a safe time exists. The stated bound is N ≥
(64\^{}64 · 4·10\^{}7 · k\^{}4)\^{}6: the lower bound is astronomically
large and lies outside any practical range. This does not mean the
domain is empty.

\textbf{Worked example (added in v0.2).} The bound only (no runner
instance; drafting seat, TEST 2027-01-03). For k = 1 the stated bound is
N ≥ (64\^{}64·4·10\^{}7)\^{}6. Since 64\^{}64 = 2\^{}384 ≈ 10\^{}115.6
and 4·10\^{}7 ≈ 10\^{}7.6, the bound is about 10\^{}(6·123.2) ≈
10\^{}739 runners (for k = 2 about 10\^{}746). No D3 instance can be
written at that size.

\textbf{Where it fails, or the first recorded gap.} Outside the
practical range: the lower bound N ≥ (64\^{}64·4·10\^{}7·k\^{}4)\^{}6 is
astronomically large (A00-R correction of 2027-01-02). The bound does
not imply that the domain is empty.

\textbf{Verification.} 7 local PROOF, 27 TEST.

\textbf{Integration.} Boundary (existence theorem outside the practical
range)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header "A00 Astra → Tuzi → A03 Hesper")
\item
  ① earliest record: 2026-12-27 (in-file); archive aa6a5575 2026-12-27
  14:05 +08; file PT019-KEY-7-A00.zip; SHA-256 76bfc045\ldots\allowbreak{}7b68a3e9
\item
  ② earliest Lean pass: 2026-12-27; K7.main; toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 14:05 +08 (A03 replay ×2; commit
  aa6a5575)
\item
  ④ A00-R sign-off: SIGN-007; date 2026-12-27 (d78a89f1 14:58 +08);
  covers: 7 local PROOF, 27 TEST
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{searched-none} \textemdash{} compared with {[}L6{]} Prop.
  1.5, {[}L8{]} Thm 1.3, {[}L9{]}, {[}L5{]}, {[}L2{]} §7.1 and {[}L7{]}
  Thm A; each restricts all speeds, needs a strict sub-solution, or
  bounds height. Search terms in §8.3. Not found is not "does not
  exist". (Puck (A08) 2027-01-02; not re-checked.)
\end{itemize}

\paragraph{30 · KEY-16 even-N 2N-exit family}

\textbf{Statement.} For even N = 2h ≥ 6, T coprime to N and q = lcm T,
the tables W = (N, 1) ++ (2q·i) ++ (N + 2q·j) block every k/(Np) with p
in T, while a/(2N) passes (x·q ≡ 1 mod N, a = x or x + N).

\textbf{Worked example.} N = 6, T = \{5\}, V = (6,1,10,16,26): every
time with denominator 30 fails, t = 5/12 passes, D3 margins
(24,18,0,12,0).

\textbf{Where it fails, or the first recorded gap.} The family blocks
every listed k/(Np) candidate, while a suitable a/(2N) remains safe. It
marks a limit of the Np-grid method, not a gap in coverage.

\textbf{Verification.} 8 Wall.* statements, local PROOF (method
boundary).

\textbf{Integration.} Boundary (method wall, not coverage)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-27 (in-file); archive 9e19059d 2026-12-27
  22:37 +08; file PT019-KEY-16-A00.zip; SHA-256 a433ca03\ldots\allowbreak{}7c005a2e
\item
  ② earliest Lean pass: 2026-12-27; Wall.* (8); toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-27 22:37 +08 (CI run 52122162356 ×2
  PASS; commit 9e19059d)
\item
  ④ A00-R sign-off: RV-KEY16 AstraR (seats zip); date 2026-12-27
  (5ed81c7b 23:23 +08); covers: 8 Wall.* local PROOF (method boundary)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{searched-none} \textemdash{} no family blocking all k/(Np)
  while leaving a/(2N) was found (queries in §8.3; also read {[}L3{]}
  §2, {[}L16{]} §3\textendash{}4, {[}L20{]} §4; second check read {[}L1{]} Lemma 6
  and §6, {[}L25{]} Remark 3.2 and §3.1, {[}L13{]} §2, which describe
  times of denominator Np being covered or blocked, with a different
  example). (Hesper (A03) subagent 2027-01-03; second check Puck (A08)
  2027-01-03: agree.)
\end{itemize}

\paragraph{43 · KEY-56..58 Peak / Handoff / Join}

\textbf{Statement.} Peak/Handoff/Join line: an open-arc endpoint falls
in a closed segment (exit\_point) and related statements, under
EdgeBound and similar premises. Details not extracted.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: details not extracted; EdgeBound is not stated.

\textbf{Where it fails, or the first recorded gap.} Review RV-K5658
found that the narrow exit fails in 89\% of cases (working log,
2026-12-28); the host did not adopt the line.

\textbf{Verification.} 42/42 local PROOF in the stated scope; global
existence, cover and cost unproved.

\textbf{Integration.} Boundary \textemdash{} not adopted by the host

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (pack header)
\item
  ① earliest record: 2026-12-28 (in-file); archive 771ea79c 2026-12-28
  18:35 +08; file PT019-KEY-56-58-A00.zip; SHA-256
  45ec9e62\ldots\allowbreak{}57902f14
\item
  ② earliest Lean pass: 2026-12-28; Peak56 / Handoff57 / Join58 (42);
  toolchain Lean 4.16.0
\item
  ③ non-author rebuild: 2026-12-28 18:35\textendash{}18:37 +08 (replay ×2 PASS, 42
  thms no sorryAx; commit 771ea79c; Hesper working log 2026-12-28※
  "Hesper")
\item
  ④ A00-R sign-off: SIGN-KEY56-58 (+R2); date 2026-12-28 (f755fcac
  19:04; 7815704e 19:27 +08); covers: 42/42 local PROOF in stated scope;
  global existence/cover/cost unproved
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} no formula in PT-019 Appendix A.
  (Hesper (A03) subagent 2027-01-03; second-seat check pending.)
\end{itemize}

\paragraph{55 · AB Chain A sum bound}

\textbf{Statement.} Chain A: a candidate bound S \textless{}
N!(N−1)!/2\^{}(N−1) on the sum of speeds of a minimal counterexample,
argued, per the internal record, through successive minima and
Minkowski\textquotesingle s second theorem {[}L14, L15{]}. Still to be
verified.

\textbf{Worked example (added in v0.2).} The candidate bound only (no
runner instance; drafting seat, TEST 2027-01-03). N!(N−1)!/2\^{}(N−1) =
3, 18, 180, 2700 for N = 3, 4, 5, 6. No minimal counterexample is known,
so there is no table to check the bound against.

\textbf{Where it fails, or the first recorded gap.} Opus asked whether
chain A is constructive; this is a GAP (AB-EXT-W, 82ebe1ce, 2026-12-30).
The sum bound is still to be verified, and it is not used in the
preprint.

\textbf{Verification.} No Lean; two-seat TEST; unsigned.

\textbf{Integration.} Boundary (not used in PT-019)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: Astra B (Scene 045 opening, AstraAB-2026-12-30 debate "Astra
  vs. Astra")
\item
  ① earliest record: 2026-12-30 (debate); archive 9e075a11 2026-12-30
  15:14 +08; file AstraAB-2026-12-30.docx; SHA-256
  8a44c438\ldots\allowbreak{}21479b91
\item
  ② earliest Lean pass: \textemdash{} (no Lean; the step needs
  Minkowski\textquotesingle s second theorem)
\item
  ③ non-author rebuild: ※
\item
  ④ A00-R sign-off: none (two-seat TEST)
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{close} \textemdash{} {[}L7{]} Thm A; {[}L1{]} Cor. 3.
  Correction to the pass by Puck: {[}L7{]} §2.2 (Thm 2.4) uses
  Minkowski\textquotesingle s first theorem and the first successive
  minimum, whereas Chain A, per the internal record, uses the second
  theorem ({[}L14{]}, {[}L15{]}). Bound sizes not compared. (Puck (A08)
  2027-01-02; second check Hesper (A03) subagent 2027-01-03: confirmed;
  one detail corrected by the second check; Puck (A08) 2027-01-03
  confirms the correction: {[}L7{]} §2.2, Thm 2.4 is
  Minkowski\textquotesingle s first theorem, while Chain A uses the
  second, with the product bound ∏λ\_j ≤ 2\^{}(N−2) det Λ / vol K of
  {[}L24{]} §1, eq. (1.1).)
\end{itemize}

\paragraph{56 · R48 conditional TF-N}

\textbf{Statement.} R48 conditional TF-N: given five extra premises,
global time-finding follows. Not all five premises are proved.

\textbf{Worked example.} ※ example to be supplied (the sources give no
explicit instance; PT-019 Appendix A lists this row as "index only"). No
example in v0.2: the five premises are not listed in the extracted
statement.

\textbf{Where it fails, or the first recorded gap.} The five-row example
in §7 of the record is a COUNTEREXAMPLE to "any singleton always
re-attaches in place" (A00 final ruling).

\textbf{Verification.} An old A00 ruling ("v19a PROOF"); not among the
1,238 earlier sign-offs (PT-HAI, event E15); recorded here as TEST. The
strengthened statement R48-S of the record is OPEN.

\textbf{Integration.} Boundary (conditional; premises unproved)

\textbf{Evidence row.}

\begin{itemize}
\tightlist
\item
  proposer: A00 Astra (R48-E pack 162fad55; ruling header "Astra →
  Tuzi、A03 Hesper、A02 Opus"); Lean skeleton A02 Opus, v19a fix A03
\item
  ① earliest record: 2026-12-20 (in-file); archive ae1b6e7b 2026-12-20
  11:11 +08; file PT019-M6-A00-R48-E.zip; SHA-256
  162fad55\ldots \allowbreak{}c5650181
\item
  ② earliest Lean pass: 2026-12-20 11:23 +08 (archive 3156ab8f, A03
  3-line fix rc=0, 0 sorry); TFN\_R48\_v19a.lean tfn\_of\_R48
  (a02-r48-20261220, sha a9bc2069\ldots); toolchain Lean 4.16 (per v12
  header "A03 以 Lean 4.16 编译"); exact patch ※
\item
  ③ non-author rebuild: ※ (only A03 compile log; A03 also patched the
  file)
\item
  ④ A00-R sign-off: not A00-R: A00 R48 FINAL RULING 32c96e76 (old
  ruling, "v19a PROOF"); date 2026-12-20 (1a5d9213 12:32 +08); covers:
  Not in A00-R 1238 ledger (TEST); five premises not all proved; R48-S
  OPEN
\item
  ⑤ cube entry: \textemdash{} (not in cube)
\item
  literature: \textbf{no-formula} \textemdash{} conditional statement with
  unstated premises; unrelated to the journal article number "R48" of
  {[}L13{]}. (Hesper (A03) subagent 2027-01-03; second-seat check
  pending.)
\end{itemize}

\subsection{8. Literature comparison}

\subsubsection{8.1 Results}

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2336}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1264}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.6300}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
class
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
count
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
entries
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}same & \hspace{0pt}8 & \hspace{0pt}01, 02, 25, 27, 28, 49,
52, 53 (25, 27, 28: result only) \\
\hspace{0pt}close & \hspace{0pt}29 & \hspace{0pt}03, 04, 05, 06, 07, 08,
09, 10, 11, 12, 13, 14, 15, 16, 17, 20, 21, 24, 26, 29, 31, 33, 35, 44,
47, 48, 50, 51, 55 \\
\hspace{0pt}searched-none & \hspace{0pt}4 & \hspace{0pt}19, 30, 36,
54 \\
\hspace{0pt}no-formula & \hspace{0pt}15 & \hspace{0pt}18, 22, 23, 32,
34, 37, 38, 39, 40, 41, 42, 43, 45, 46, 56 \\
\hspace{0pt}total & \hspace{0pt}56 & \\
\end{longtable}

\endgroup

Change from v0.2: item 29 moved from searched-none to close after
Puck\textquotesingle s second check (§8.2). The 28 close entries of v0.2
were reclassified by two further seats; all 28 stay close, and item 51
is split (one of the two seats: same) (§8.7). Entries found in the
literature are shown at the top of the table of §8.4. Every entry stays
in the toolbox whatever its class.

\subsubsection{8.2 Who checked what, and how}

\begin{itemize}
\tightlist
\item
  \textbf{Puck (A08), 2027-01-02}, web on for that card only: 19 items,
  of which Puck classified 15 (same 5: 01, 02, 49, 52, 53; close 9;
  searched-none 1: 19) and left 4 (13, 15, 16, 17) unclassified, because
  PT-019 Appendix A gives no formula for them.
\item
  \textbf{Hesper (A03) subagent, 2027-01-03}, web on for that task only:
  38 items, namely the 34 that Puck did not receive and those 4, plus a
  second check of 14 of Puck\textquotesingle s 15 (all but 19; all 14
  confirmed; no class changed; three amendments, below). For 13, 15, 16
  and 17 the Hesper (A03) subagent compared the formula of the internal
  pack, not PT-019 Appendix A, and says so.
\item
  \textbf{Puck (A08), second check, 2027-01-03}
  (PUCK-LITCHECK2-A08-2027-01-03.md, SHA-256 a05e4449\ldots\allowbreak{}7119bcc1),
  web on: the 23 close and searched-none items of the Hesper pass (close
  04, 05, 07, 08, 10, 12, 13, 14, 15, 16, 17, 20, 21, 26, 31, 35, 48,
  50, 51; searched-none 29, 30, 36, 54). Result: 20 agree, 0 disagree, 3
  partial (10, 16, 29: a substantially closer source should be added).
  Item 29 is reclassified close on Puck\textquotesingle s sources
  ({[}L1{]} Lemma 6 and §6; {[}L23{]} Def. 3, Lemma 5); for 10 and 16
  the closer sources are added and the class is unchanged. Puck also
  confirmed the Hesper correction for 55 (Minkowski\textquotesingle s
  first theorem in {[}L7{]}; the second in Chain A). "Agree" means the
  class and the cited relation hold, even where a reference was added.
  Puck read the PT-019 pack formulas for 13, 15, 16, 17, 29, 35 and 36
  as named in Puck\textquotesingle s table.
\item
  \textbf{In sum.} 56 = 38 (Hesper pass) + 15 (classified by
  Puck\textquotesingle s first pass: same 5, close 9, searched-none 1) +
  3 (25, 27, 28, checked by neither pass). Of the 38, the 19 close and 4
  searched-none entries have a second check by Puck and the 15
  no-formula entries do not; of Puck\textquotesingle s 15, 14 were
  confirmed by the Hesper pass and 19 was not re-checked.
\item
  \textbf{Not yet checked by a second seat:} the 15 no-formula entries
  of the Hesper pass (18, 22, 23, 32, 34, 37, 38, 39, 40, 41, 42, 43,
  45, 46, 56). Item 19 has not been re-checked. Items 25, 27 and 28 were
  checked by neither pass: "same (result)" comes from the PT-019
  reference list, and neither pass compared the constructions.
\item
  Every cited page was opened by the checking seat, except {[}L14{]} and
  {[}L21{]}, which are cited through secondary pages (※).
  Puck\textquotesingle s second check could not open {[}L15{]} (no
  response) or {[}L20{]} (HTTP 403; title and abstract read through the
  DataCite metadata API), so their theorem and lemma numbers are marked
  "unconfirmed (page not opened by second seat)". A search result that
  was not opened is not cited. A search hit on a preprint that appears
  to be PT-019 itself was not counted as prior work.
\item
  Runner count: the literature usually writes n or k moving runners;
  here N is the total, so n = N − 1 unless noted.
\item
  Five references are recent preprints that have not been refereed:
  {[}L5{]}, {[}L9{]}, {[}L19{]}, {[}L20{]}, {[}L22{]}. {[}L23{]} and
  {[}L25{]} are arXiv preprints whose refereeing status was not checked
  (※). Their statements may change.
\end{itemize}

\textbf{Amendments from the Hesper second check.} (1) For 01 and 52 the
matching statement sits inside a proof, not in a numbered result
({[}L1{]} Lemma 4 states only a divisibility consequence; {[}L5{]} §9 is
the proof of the main theorem). (2) Closer references: 09 gains
{[}L16{]} Thm 5 and Cor. 6; 11 and 47 gain {[}L17{]} Thms 6 and 7. (3)
For 55, {[}L7{]} §2.2 uses Minkowski\textquotesingle s first theorem;
Chain A, per the internal record, uses the second (confirmed by Puck,
2027-01-03).

\textbf{Additions from Puck\textquotesingle s second check.} Closer
sources: 10 gains {[}L1{]} Lemma 5 (the lift (qa + jb)/(qb), of which
Dyad\textquotesingle s s/2, (s+1)/2 is the case q = 2); 16 gains
{[}L16{]} §2, eqs. (1)\textendash{}(2) (the pairwise form of certificate (C)) and
{[}L24{]} §1, eq. (1.1) (Minkowski\textquotesingle s second theorem in
product form). Further references: {[}L22{]} for 04, 17 and 36;
{[}L18{]} and {[}L1{]} for 05 and 35; {[}L16{]} for 20 and 21; {[}L13{]}
for 50; {[}L18{]} and {[}L1{]} for 51; {[}L11{]} Thm 2 for 54; {[}L25{]}
for 30.

\textbf{Item 16.} Its pack combines row-wise height bounds by
Minkowski\textquotesingle s second theorem, which PT-019 did not cite.
The standard citation is {[}L14{]} Ch. VIII §4, Theorem V (location
unconfirmed: the book page was not opened by either seat); a second
statement is {[}L15{]} Theorem 6.3.3 (unconfirmed: page not opened by
second seat). Puck\textquotesingle s second check adds the product form
used by the pack, {[}L24{]} §1, eq. (1.1).

\subsubsection{8.3 Searches for the searched-none entries, and for 29}

First searches (the seat named):

\begin{itemize}
\tightlist
\item
  19 (Puck, 2027-01-02): lonely runner conjecture "at most one" speed
  larger than n / "all but one" speeds; bounded number of large speeds
  arbitrary size sufficiently many runners; "speeds exceeding n" few;
  few large speeds all but k speeds bounded theorem.
\item
  29, 30 (Hesper, 2027-01-03): lonely runner conjecture times of the
  form k/(n q) denominator multiple of n blocked grid a/(2n) family of
  speeds counterexample to method.
\item
  36 (Hesper, 2027-01-03): lonely runner conjecture replace largest
  speed by smaller speed same lonely time lift solution from fewer
  runners sub-instance induction.
\item
  54 (Hesper, 2027-01-03): lonely runner six runners explicit time
  family speeds (1, 12m, 15m, 16m, 20m) OR "6m, 8m, 15m, 20m".
\end{itemize}

Second searches (Puck, 2027-01-03, as recorded in Puck\textquotesingle s
reply; web results from arXiv, journals and indexed pages; zbMATH Open
used as the index; Google Scholar and MathSciNet not searched directly):

\begin{itemize}
\tightlist
\item
  29: web: "lonely runner" times k/((k+1)p) denominator grid modular
  reduction Rosenfeld Trakulthongchai sieve; Trakulthongchai nine and
  ten lonely runners sieve lifting speeds divisible by p assign primes.
  zbMATH: "lonely runner" \& denominator. arXiv API: "lonely runner" AND
  "denominator" AND sieving (no records). Read: {[}L1{]} Lemmas 6\textendash{}7 and
  §6, {[}L23{]} §3, {[}L25{]} §2\textendash{}3, KEY-15 pack §1\textendash{}3. Result: related
  prior work on the same denominators; 29 reclassified close.
\item
  30: web: "lonely runner" every time with denominator fails fractional
  parts remainders prime multiple speeds covering; lonely runner set of
  speeds having no lonely time of denominator even number runners 1/(2n)
  time. zbMATH: "lonely runner" \& (covering \textbar{} obstruction) \&
  modular. arXiv API: "lonely runner" AND "no lonely time". A GitHub
  note seen only as a search excerpt is not relied on. Result: no
  matching family.
\item
  36: web: "lonely runner" forbidden intervals contained replace speed
  smaller speed same time obstruction arcs; Kravitz lonely runner "if
  all runners are safe" divisibility ML(v) greater than or equal
  multiples reduction; "lonely runner conjecture" reduce speeds modulo
  common factor "ML" dominates every time loneliest subset; Chen lonely
  runner lemma "if v" modulo "t" "same lonely" speeds congruent
  reduction smallest sum; lonely runner "safe times" subset replacement
  "same time" smaller speeds forbidden arcs containment. zbMATH: "lonely
  runner" \& (replacement \textbar{} replacing \textbar{} reduction
  \textbar{} modifications). arXiv API: "lonely runner" AND ("bad
  intervals" OR "forbidden intervals" OR "unsafe intervals") (no
  records). Result: related covering and replacement arguments only.
\item
  54: web: lonely runner six runners "15m" OR "12m" OR "1, 6m" speeds
  explicit time; lonely runner velocities (1, 12, 15, 16, 20) OR (1, 6,
  8, 15, 20) OR (1, 24, 30, 32, 40); "lonely runner" speeds "all but
  one" common multiple t = (1/2 + j)/m family explicit time; lonely
  runner parametric family velocities 1 + m multiples "t = 1/2 + c/m"
  explicit lonely time six runners. zbMATH: "lonely runner" \& (six
  \textbar{} "six runners"). arXiv API: "lonely runner" AND ("six
  lonely" OR "six runners" OR "five speeds"). A full-text search of the
  downloaded papers for 12m, 16m and 20m found neither family. Result:
  only general existence results and other parametric families.
\end{itemize}

Puck also checked by arithmetic that the worked example of 30 and the
formula of 54 for integer m = 1 to 100 behave as stated. The classical
papers of Wills, Cusick and Bienia et al. were not opened (cited through
{[}L2{]} and {[}L18{]}).

Not found is not "does not exist". The searches were not widened beyond
these queries and the papers read.

\subsubsection{8.4 Entry by entry}

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.0326}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1520}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1520}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.4439}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2096}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
entry
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
class
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
references and difference
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
who, when
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}01 & \hspace{0pt}MC-R1 small denominator 1/q &
\hspace{0pt}same & \hspace{0pt}{[}L1{]} proof of Lemma 4; {[}L2{]} §7.1,
opening remark; {[}L3{]} proof of Lemma 2.2; also {[}L16{]} Prop. 4. The
time 1/j sits inside a proof: {[}L1{]} Lemma 4 itself states only the
divisibility consequence. Difference: the order in which q is tried and
the prior division by g. & \hspace{0pt}Puck (A08) 2027-01-02; second
check Hesper (A03) subagent 2027-01-03: confirmed \\
\hspace{0pt}02 & \hspace{0pt}MC-G1 small denominator 1/q on unnormalised
speeds (gates) & \hspace{0pt}same & \hspace{0pt}as 01, on unnormalised
speeds. & \hspace{0pt}Puck (A08) 2027-01-02; second check Hesper (A03)
subagent 2027-01-03: confirmed \\
\hspace{0pt}25 & \hspace{0pt}KEY-12C-5 five runners & \hspace{0pt}same
(result) & \hspace{0pt}{[}L10{]}. The result belongs to its authors. The
group has its own derivation and a Lean file; whether the construction
differs from that of {[}L10{]} was not checked. & \hspace{0pt}result
known (PT-019 reference list); the construction was not compared by
either pass \\
\hspace{0pt}27 & \hspace{0pt}KEY-13 six runners & \hspace{0pt}same
(result) & \hspace{0pt}{[}L11{]}, {[}L12{]}. & \hspace{0pt}result known
(PT-019 reference list); the construction was not compared by either
pass \\
\hspace{0pt}28 & \hspace{0pt}KEY-14 seven runners & \hspace{0pt}same
(result) & \hspace{0pt}{[}L13{]}. & \hspace{0pt}result known (PT-019
reference list); the construction was not compared by either pass \\
\hspace{0pt}49 & \hspace{0pt}FB-7 primitive lift & \hspace{0pt}same &
\hspace{0pt}{[}L2{]} §2 (dilation invariance); {[}L1{]} §2, after Thm 2;
{[}L7{]}, note after Thm A. & \hspace{0pt}Puck (A08) 2027-01-02; second
check Hesper (A03) subagent 2027-01-03: confirmed \\
\hspace{0pt}52 & \hspace{0pt}E2 endpoint engine & \hspace{0pt}same &
\hspace{0pt}{[}L5{]} §9, "Proof of the main theorem", opening paragraph
(recent preprint, not refereed). The statement sits inside a proof, not
in a numbered result. E2 differs only in stating the half-lap limit (the
symmetry t ↔ 1 − t, cf. {[}L17{]} Thm 8) and in its engine form. &
\hspace{0pt}Puck (A08) 2027-01-02; second check Hesper (A03) subagent
2027-01-03: confirmed \\
\hspace{0pt}53 & \hspace{0pt}AB45.small\_pass & \hspace{0pt}same &
\hspace{0pt}{[}L3{]} proof of Lemma 2.2, p. 4 (t0 = (2n+1)/(2nx)); the
stated range differs (AB45 allows 2h = N). & \hspace{0pt}Puck (A08)
2027-01-02; second check Hesper (A03) subagent 2027-01-03: confirmed \\
\hspace{0pt}03 & \hspace{0pt}MC-R2 large speed (2N+1)/(4Nm) &
\hspace{0pt}close & \hspace{0pt}{[}L3{]} proof of Lemma 2.2 (t0 = 1/x +
1/(2xn), base 1/x, 2x \textless{} n) versus R2 (base 1/(2·b0), b0
\textgreater{} N); {[}L8{]} has no R2 form. & \hspace{0pt}Puck (A08)
2027-01-02; second check Hesper (A03) subagent 2027-01-03: confirmed \\
\hspace{0pt}04 & \hspace{0pt}MC-R3 absent-speed private closed segment &
\hspace{0pt}close & \hspace{0pt}{[}L3{]} proof of Thm 2.3 (necessity
part, eq. (3)): the same construction up to the reflection t → 1 − t and
the same offset size (N − q)/(Nqs), but proved only for the family
{[}n−1{]} with r → mr; R3 is stated for a general table with q absent.
Also {[}L22{]} Props. 2.5 and 2.6 (recent preprint, not refereed), which
give both the left and the right endpoint of this type, also for
{[}n−1{]} with one speed removed. Minor difference:
{[}L3{]}\textquotesingle s range starts at n − r, R3\textquotesingle s
at N − q + 1. & \hspace{0pt}Hesper (A03) subagent 2027-01-03; second
check Puck (A08) 2027-01-03: agree; {[}L22{]} added \\
\hspace{0pt}05 & \hspace{0pt}MC-R4 grouped grid slots &
\hspace{0pt}close & \hspace{0pt}{[}L19{]} §3.3 with Cor. 3.2 (recent
preprint, not refereed): divide the multiples of p, solve, lift along t
+ i/p; {[}L19{]} uses p = N and a counting bound, R4 uses p ∈ \{2,3\}, a
fixed sub-time 1/r and the left end of the intersection. Earlier
references for the same principle: {[}L18{]} §4, third observation
(pre-jumps, attributed there to Bienia et al. 1998), and {[}L1{]} proof
of Lemma 5. & \hspace{0pt}Hesper (A03) subagent 2027-01-03; second check
Puck (A08) 2027-01-03: agree; {[}L18{]}, {[}L1{]} added \\
\hspace{0pt}06 & \hspace{0pt}MC-R5 terminal, hop by hop &
\hspace{0pt}close & \hspace{0pt}{[}L4{]} Definition 5 (chains of
coverings); {[}L5{]} §9 (endpoints; recent preprint, not refereed). No
hop-by-hop procedure in either. & \hspace{0pt}Puck (A08) 2027-01-02;
second check Hesper (A03) subagent 2027-01-03: confirmed \\
\hspace{0pt}07 & \hspace{0pt}MC-C1 contact shift a/q − 1/(Nb) &
\hspace{0pt}close & \hspace{0pt}{[}L3{]} proof of Thm 2.3, Case 1 (t =
a/r − 1/(n·mr)); {[}L6{]} proof of Lemma 5.1(ii) (t = d/j + 1/(kj(n+1)),
the reflected form). Same time shape, one specific a fixed by an inverse
congruence inside a proof for a special family; C1 scans q and coprime a
on any table. & \hspace{0pt}Hesper (A03) subagent 2027-01-03; second
check Puck (A08) 2027-01-03: agree \\
\hspace{0pt}08 & \hspace{0pt}MC-C2 TwoClocks & \hspace{0pt}close &
\hspace{0pt}1/N is item 01 at q = N ({[}L1{]} proof of Lemma 4); the
1/(2N) test is the residue form of the second remark in {[}L2{]} §7.1
with modulus 2N, stated there only for V inside an interval and not as
an exact two-point criterion. {[}L1{]} Lemma 6 and §6 also reduce
integer speeds modulo a fixed denominator. & \hspace{0pt}Hesper (A03)
subagent 2027-01-03; second check Puck (A08) 2027-01-03: agree \\
\hspace{0pt}09 & \hspace{0pt}MC-C3 parity grid a/D & \hspace{0pt}close &
\hspace{0pt}all-odd t = 1/2 is item 01 at q = 2 ({[}L1{]}; {[}L2{]}
§7.1); closer parity results: {[}L16{]} Thm 5 and Cor. 6. The candidate
layer a/D, D = 2·max 2\^{}ν₂, is not in the passages cited. &
\hspace{0pt}Puck (A08) 2027-01-02; second check Hesper (A03) subagent
2027-01-03: confirmed; reference {[}L16{]} added by the second check \\
\hspace{0pt}10 & \hspace{0pt}MC-C4 Dyad (KEY-55) & \hspace{0pt}close &
\hspace{0pt}Closer: {[}L1{]} Lemma 5 and its proof (solve a
sub-instance, then try (qa + jb)/(qb)); the Dyad lift s/2, (s+1)/2 is
the q = 2 form of this lift, applied to the even rows after halving and
completing the table. Also {[}L18{]} §4, third observation. {[}L16{]}
Thm 5 and Cor. 6 share only the split into even and odd speeds and do
not reduce to a smaller instance; {[}L19{]} §3.3 lifts along a
progression (recent preprint, not refereed). None states the Dyad
reduction with completion rules I/II/III. & \hspace{0pt}Hesper (A03)
subagent 2027-01-03; second check Puck (A08) 2027-01-03: partial; closer
source {[}L1{]} Lemma 5 added \\
\hspace{0pt}11 & \hspace{0pt}MC-C5 narrow table 1/(N·min) &
\hspace{0pt}close & \hspace{0pt}{[}L2{]} §7.1, second remark: the
trigger v\_n ≤ n·v\_1 is the same condition; closer: {[}L17{]} Thm 6
(the residue test for the top row) and Thm 7 (an explicit time under the
same trigger). The time 1/(N·w) with its per-row criterion is not stated
there. & \hspace{0pt}Puck (A08) 2027-01-02; second check Hesper (A03)
subagent 2027-01-03: confirmed; reference {[}L17{]} added by the second
check \\
\hspace{0pt}12 & \hspace{0pt}MC-C6 free top & \hspace{0pt}close &
\hspace{0pt}{[}L2{]} §7.1, last paragraph; {[}L18{]} Prop. 8.1. Same
trigger (M ≥ (N−1)·M2) and argument; {[}L2{]} and {[}L18{]} prove
existence in an interval, C6 names the endpoint (Nk ± 1)/(NM). For that
argument the sub-solution threshold must be 1/(N−1), as
Fable\textquotesingle s reply of 2026-12-31 states; PT-019 Appendix A
says only "the sub-table has a solution". & \hspace{0pt}Hesper (A03)
subagent 2027-01-03; second check Puck (A08) 2027-01-03: agree \\
\hspace{0pt}13 & \hspace{0pt}KEY-1 cross-component re-attach &
\hspace{0pt}close & \hspace{0pt}compared with the pack formula (PT-019
Appendix A has none; pack §2.4, eq. (1)): {[}L6{]} proof of Lemma
5.1(ii); {[}L3{]} proof of Thm 2.3. Same time shape a/d + 1/(N·b) with d
∣ b; only the form is shared, and the KEY-1 residue conditions are not
in the passages cited. & \hspace{0pt}Hesper (A03) subagent 2027-01-03;
second check Puck (A08) 2027-01-03: agree \\
\hspace{0pt}14 & \hspace{0pt}KEY-2 grid shift grid\_exit &
\hspace{0pt}close & \hspace{0pt}{[}L3{]} proof of Thm 2.3, Case 1 (shift
1/(N·M) off a grid point when M is the only multiple of q, special
family). The pack statement K2.min\_exit, t = (N−1)/(N·b), matches
{[}L17{]} Thm 7 exactly (b the largest speed); it is not part of row 14
of PT-019 Appendix A. & \hspace{0pt}Hesper (A03) subagent 2027-01-03;
second check Puck (A08) 2027-01-03: agree \\
\hspace{0pt}15 & \hspace{0pt}KEY-3 core tree and tail rows &
\hspace{0pt}close & \hspace{0pt}compared with the pack formula (pack
§7.2): {[}L2{]} §7.1, last paragraph; {[}L18{]} Prop. 8.1 (one added
speed) and Prop. 8.2 (iterated); the lacunary results ({[}L2{]} §7.3,
Thm 18, Barajas\textendash{}Serra) add many fast speeds one after another. The
recursion L(i−1) = 2/(Nv\_i) + 2L\_i and the certificate tree are not in
the passages read by either check. & \hspace{0pt}Hesper (A03) subagent
2027-01-03; second check Puck (A08) 2027-01-03: agree \\
\hspace{0pt}16 & \hspace{0pt}KEY-4 mod-3 corrected re-attach &
\hspace{0pt}close & \hspace{0pt}compared with the pack formula. Closer
for the certificate: {[}L16{]} §2, eqs. (1)\textendash{}(2), and §3, Prop. 1 have
the same pairwise form L\_i v\_j ≤ H\_j v\_i as certificate (C) of the
pack (equivalent reformulations); the pack splits each safe interval
into pieces labelled by integers not divisible by 3, which {[}L16{]}
does not do. For bound (4): Minkowski\textquotesingle s second theorem,
in the product form of {[}L24{]} §1, eq. (1.1); also {[}L14{]} Ch. VIII
§4, Thm V and {[}L15{]} Thm 6.3.3 (both unconfirmed, page not opened by
second seat). {[}L7{]} Thm A goes in the same direction but uses
Minkowski\textquotesingle s first theorem (its §2.2, Thm 2.4) and
lattice zonotopes. & \hspace{0pt}Hesper (A03) subagent 2027-01-03;
second check Puck (A08) 2027-01-03: partial; closer sources {[}L16{]}
eqs. (1)\textendash{}(2) and {[}L24{]} added \\
\hspace{0pt}17 & \hspace{0pt}KEY-5 capacity shortfall / two-row template
& \hspace{0pt}close & \hspace{0pt}compared with the pack formula (pack
eq. (5.1)): the fact that a segment blocked throughout by one speed lies
in a single forbidden interval is {[}L22{]} Lemma 2.3 (closed rather
than open intervals; recent preprint, not refereed) and {[}L20{]} Lemma
4.4 (number unconfirmed, page not opened by second seat; recent
preprint, not refereed); packing equals piercing for intervals is
standard {[}L21{]}. The cross-deletion capacity bound (5.4) is not in
the passages read by either check. & \hspace{0pt}Hesper (A03) subagent
2027-01-03; second check Puck (A08) 2027-01-03: agree; {[}L22{]}
added \\
\hspace{0pt}20 & \hspace{0pt}KEY-8 join k rows at once (Thm B) &
\hspace{0pt}close & \hspace{0pt}{[}L20{]} Lemma 4.5 and Thm 5.1 (numbers
unconfirmed, page not opened by second seat; recent preprint, not
refereed; k fast rows added to a safe window, 4k ≲ N); k = 1: {[}L2{]}
§7.1; related: {[}L16{]} §4, Thm 7(b) (two fast runners together) and
{[}L18{]} Prop. 8.2. Conditions differ: KEY-8 starts from a supplied
safe segment and uses the length 2k/(NS) under 4k ≤ N + 2. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second check Puck (A08)
2027-01-03: agree; {[}L16{]}, {[}L18{]} added \\
\hspace{0pt}21 & \hspace{0pt}KEY-9 smaller-count split &
\hspace{0pt}close & \hspace{0pt}{[}L2{]} §7.1; {[}L18{]} Prop. 8.1;
{[}L20{]} Lemma 4.5 (number unconfirmed, page not opened by second
seat). Same idea (solve the slow part at a stronger threshold, fit the
fast rows near it); KEY-9 handles many rows at once with a cut condition
such as mH ≤ s and endpoint rounding. {[}L16{]} §4, Thm 7(b) covers a
special case with two fast rows. & \hspace{0pt}Hesper (A03) subagent
2027-01-03; second check Puck (A08) 2027-01-03: agree; {[}L16{]}
added \\
\hspace{0pt}24 & \hspace{0pt}KEY-12B same-box residue-difference descent
& \hspace{0pt}close & \hspace{0pt}{[}L6{]} Thm 1.3; {[}L7{]} Thm A
(different bound and reduction). & \hspace{0pt}Puck (A08) 2027-01-02;
second check Hesper (A03) subagent 2027-01-03: confirmed \\
\hspace{0pt}26 & \hspace{0pt}KEY-12C-count counting theorem &
\hspace{0pt}close & \hspace{0pt}{[}L5{]} proof of Lemma 3.2 (recent
preprint, not refereed; residue counts on ℓ/q with q just above 2n, then
a shift u/(nq), where KEY-12C uses g/(pNu)); {[}L6{]} Lemma 5.1;
{[}L2{]} §8.2, Thm 23 and the corollary after it overlap in scope with
the prime-2N+1 corollary but do not give that grid time. The explicit
inequality L\_p \textgreater{} U\_p + E\_p is not in the passages cited.
& \hspace{0pt}Hesper (A03) subagent 2027-01-03; second check Puck (A08)
2027-01-03: agree \\
\hspace{0pt}29 & \hspace{0pt}KEY-15 permitted modulus k/(Nq) &
\hspace{0pt}close & \hspace{0pt}{[}L1{]} Lemma 6 and §6 (definition of
coverage); {[}L23{]} Def. 3 and Lemma 5. Same denominator (k+1)p = Nq
and the same implication: the absence of a divisible speed gives a
witness at such a time. KEY-15 (pack §1\textendash{}2) is a related, more specific
packaging; its bounded factor-assignment equivalence is not in the
passages read. The list and eligibility of PT-019 Appendix A are
themselves only partly stated. & \hspace{0pt}Hesper (A03) subagent
2027-01-03 (searched-none); second check Puck (A08) 2027-01-03: partial,
reclassified close \\
\hspace{0pt}31 & \hspace{0pt}KEY-17 reader Meter / 2N grid / Dispatch &
\hspace{0pt}close & \hspace{0pt}each stage matches a known fact
({[}L2{]} §7.1; {[}L17{]} Thms 6\textendash{}7 and Lemma 17; {[}L5{]} §9);
{[}L17{]} Thm 7 uses (N−1)/(N·max), not the Meter time 1/(N·min) (the
two times 1/(N·max) and (N−1)/(N·max) are reflections within the fastest
row\textquotesingle s period only). The three-stage reader as a decision
procedure is not in the passages cited. The N ≤ 7 theorem itself is
known ({[}L10{]}\textendash{}{[}L13{]}; theorem number in {[}L13{]} unconfirmed). &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second check Puck (A08)
2027-01-03: agree \\
\hspace{0pt}33 & \hspace{0pt}KEY-22 Σ \textgreater{} H descent &
\hspace{0pt}close & \hspace{0pt}{[}L7{]} Thm A (subset-gcd sum);
{[}L1{]} Cor. 3 (product form). Same direction, different statement. &
\hspace{0pt}Puck (A08) 2027-01-02; second check Hesper (A03) subagent
2027-01-03: confirmed \\
\hspace{0pt}35 & \hspace{0pt}KEY-35 lift\_all & \hspace{0pt}close &
\hspace{0pt}{[}L19{]} §3.3 (recent preprint, not refereed) and, closer
for a single unit outer row, {[}L1{]} proof of Lemma 5; also {[}L18{]}
§4, third observation. All lift a core solution along (A + jD)/(qD) =
A/(qD) + j/q with the core unchanged; KEY-35 §3 selects the two
neighbouring positions j ± 1 under its own size conditions. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second check Puck (A08)
2027-01-03: agree; {[}L1{]}, {[}L18{]} added \\
\hspace{0pt}44 & \hspace{0pt}KEY-60 earliest lonely time &
\hspace{0pt}close & \hspace{0pt}{[}L5{]} §9 (recent preprint, not
refereed); {[}L2{]} §2 eq. (4) and §10.4. Neither states that the
earliest valid time is the reachable right end. & \hspace{0pt}Puck (A08)
2027-01-02; second check Hesper (A03) subagent 2027-01-03: confirmed \\
\hspace{0pt}47 & \hspace{0pt}KEY-82A First(1,Nu) & \hspace{0pt}close &
\hspace{0pt}as 11 ({[}L2{]} §7.1; closer {[}L17{]} Thms 6\textendash{}7); the 82A
ratio condition is not in the passages cited. & \hspace{0pt}Puck (A08)
2027-01-02; second check Hesper (A03) subagent 2027-01-03: confirmed;
reference {[}L17{]} added by the second check \\
\hspace{0pt}48 & \hspace{0pt}KEY-82B top-row window pick &
\hspace{0pt}close & \hspace{0pt}the time is the endpoint (k + 1/N)/M of
the safe set described in {[}L5{]} §9, second paragraph, for v = M
(recent preprint, not refereed); the choice within a window around a
sub-solution is related to {[}L2{]} §7.1 and {[}L18{]} Prop. 8.1. The
Sharp window rule and pick\_complete are not in the passages cited. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second check Puck (A08)
2027-01-03: agree \\
\hspace{0pt}50 & \hspace{0pt}FB-9 free-top counting & \hspace{0pt}close
& \hspace{0pt}{[}L19{]} §3.3, union bound (a special case on one
progression); {[}L13{]} Lemma 2 (Prime Filtering) and its proof;
{[}L5{]} proof of Lemma 3.2; {[}L20{]} Lemma 4.5, discrete form (number
unconfirmed). FB-9 is the general union bound on a finite set (if the
added rows block fewer positions than are available, one survives); what
is counted differs from the cited uses. & \hspace{0pt}Hesper (A03)
subagent 2027-01-03; second check Puck (A08) 2027-01-03: agree;
{[}L13{]} added \\
\hspace{0pt}51 & \hspace{0pt}FB-10 shift lemma top\_shift &
\hspace{0pt}close & \hspace{0pt}{[}L2{]} §2 eq. (4): the identity behind
top\_shift (M ≡ −j mod M + j, so at a/(M+j) the speeds M and j are at
equal distances from the start); also {[}L18{]} Prop. 4.1 and {[}L1{]}
proof of Lemma 6. The cited sources use it to locate optimal times;
FB-10 states it as a substitution that moves a passing time between
rows. Third-seat reclassification split: DeepSeek SAME ({[}L2{]} §2 eq.
(4)), Qwen CLOSE; stays close (§8.7). & \hspace{0pt}Hesper (A03)
subagent 2027-01-03; second check Puck (A08) 2027-01-03: agree;
{[}L18{]}, {[}L1{]} added \\
\hspace{0pt}55 & \hspace{0pt}AB Chain A sum bound & \hspace{0pt}close &
\hspace{0pt}{[}L7{]} Thm A; {[}L1{]} Cor. 3. Correction to the pass by
Puck: {[}L7{]} §2.2 (Thm 2.4) uses Minkowski\textquotesingle s first
theorem and the first successive minimum, whereas Chain A, per the
internal record, uses the second theorem ({[}L14{]}, {[}L15{]}). Bound
sizes not compared. & \hspace{0pt}Puck (A08) 2027-01-02; second check
Hesper (A03) subagent 2027-01-03: confirmed; one detail corrected by the
second check; Puck (A08) 2027-01-03 confirms it ({[}L24{]} eq. (1.1)) \\
\hspace{0pt}19 & \hspace{0pt}KEY-7 few large rows (Thm A) &
\hspace{0pt}searched-none & \hspace{0pt}compared with {[}L6{]} Prop.
1.5, {[}L8{]} Thm 1.3, {[}L9{]}, {[}L5{]}, {[}L2{]} §7.1 and {[}L7{]}
Thm A; each restricts all speeds, needs a strict sub-solution, or bounds
height. Search terms in §8.3. Not found is not "does not exist". &
\hspace{0pt}Puck (A08) 2027-01-02; not re-checked \\
\hspace{0pt}30 & \hspace{0pt}KEY-16 even-N 2N-exit family &
\hspace{0pt}searched-none & \hspace{0pt}no family blocking all k/(Np)
while leaving a/(2N) was found (queries in §8.3; also read {[}L3{]} §2,
{[}L16{]} §3\textendash{}4, {[}L20{]} §4; second check read {[}L1{]} Lemma 6 and
§6, {[}L25{]} Remark 3.2 and §3.1, {[}L13{]} §2, which describe times of
denominator Np being covered or blocked, with a different example). &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second check Puck (A08)
2027-01-03: agree \\
\hspace{0pt}36 & \hspace{0pt}KEY-39 same-N replacement re-attach &
\hspace{0pt}searched-none & \hspace{0pt}no "same fraction returned under
a cover inequality" statement found (queries in §8.3; also read
{[}L18{]} §8, {[}L20{]} §4\textendash{}5). Related only, from the second check:
{[}L22{]} Lemmas 2.2\textendash{}2.3 (coverage by bad intervals, used for tight
sets), {[}L5{]} Thm 1.3 and §8, {[}L3{]} Lemma 3.2; none has
KEY-39\textquotesingle s inequality m(Nρ\_b(yk) + y) ≤ Nb. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second check Puck (A08)
2027-01-03: agree \\
\hspace{0pt}54 & \hspace{0pt}AB170 two six-runner families &
\hspace{0pt}searched-none & \hspace{0pt}no explicit time for these two
families found (queries in §8.3). The existence of some lonely time for
both families is a special case of {[}L11{]} Thm 2; {[}L18{]} Thm 5.1
and Prop. 8.1 give explicit values for other parametric families; no
source found gives a = 2 + 7⌊m/2⌋, d = 7m. & \hspace{0pt}Hesper (A03)
subagent 2027-01-03; second check Puck (A08) 2027-01-03: agree;
{[}L11{]} Thm 2 added \\
\hspace{0pt}18 & \hspace{0pt}KEY-6 core column plus two free rows &
\hspace{0pt}no-formula & \hspace{0pt}no explicit time in PT-019 Appendix
A or the inventory; related only: {[}L3{]} Lemma 2.2 and Thm 2.3. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat check
pending \\
\hspace{0pt}22 & \hspace{0pt}KEY-10 G/H/T/D families &
\hspace{0pt}no-formula & \hspace{0pt}conditions not given, nothing to
compare. & \hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat
check pending \\
\hspace{0pt}23 & \hspace{0pt}KEY-11 G-split read-in &
\hspace{0pt}no-formula & \hspace{0pt}no explicit formula in PT-019
Appendix A. & \hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat
check pending \\
\hspace{0pt}32 & \hspace{0pt}KEY-18..20 eight-, nine- and ten-runner
templates & \hspace{0pt}no-formula & \hspace{0pt}no formula in PT-019
Appendix A; the 8-, 9- and 10-runner results are known ({[}L1{]}; PT-019
refs {[}16{]}, {[}17{]}). & \hspace{0pt}Hesper (A03) subagent
2027-01-03; second-seat check pending \\
\hspace{0pt}34 & \hspace{0pt}KEY-22S1/23 weighted box and shift grid &
\hspace{0pt}no-formula & \hspace{0pt}only a trigger inequality is given.
& \hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat check
pending \\
\hspace{0pt}37 & \hspace{0pt}KEY-42 same-window handoff 28 → 17 &
\hspace{0pt}no-formula & \hspace{0pt}no formula in PT-019 Appendix A. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat check
pending \\
\hspace{0pt}38 & \hspace{0pt}KEY-46 relation-ladder exit &
\hspace{0pt}no-formula & \hspace{0pt}no formula in PT-019 Appendix A. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat check
pending \\
\hspace{0pt}39 & \hspace{0pt}KEY-48 phase junction &
\hspace{0pt}no-formula & \hspace{0pt}no formula in PT-019 Appendix A. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat check
pending \\
\hspace{0pt}40 & \hspace{0pt}KEY-50/51 weighted and corrected exits &
\hspace{0pt}no-formula & \hspace{0pt}no formula in PT-019 Appendix A. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat check
pending \\
\hspace{0pt}41 & \hspace{0pt}KEY-52 FirstValid routing framework &
\hspace{0pt}no-formula & \hspace{0pt}a selection framework, not a time
formula. & \hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat
check pending \\
\hspace{0pt}42 & \hspace{0pt}KEY-53 valid-strip common safe grid point &
\hspace{0pt}no-formula & \hspace{0pt}no formula in PT-019 Appendix A. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat check
pending \\
\hspace{0pt}43 & \hspace{0pt}KEY-56..58 Peak / Handoff / Join &
\hspace{0pt}no-formula & \hspace{0pt}no formula in PT-019 Appendix A. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat check
pending \\
\hspace{0pt}45 & \hspace{0pt}KEY-59/70/72/73 sub-table lift-back &
\hspace{0pt}no-formula & \hspace{0pt}no explicit formula in PT-019
Appendix A. & \hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat
check pending \\
\hspace{0pt}46 & \hspace{0pt}KEY-79 top-row replacement WG &
\hspace{0pt}no-formula & \hspace{0pt}PT-019 Appendix A gives no formula;
related only: {[}L20{]} (bounds comparing a table with a modified one;
page not opened by second seat). & \hspace{0pt}Hesper (A03) subagent
2027-01-03; second-seat check pending \\
\hspace{0pt}56 & \hspace{0pt}R48 conditional TF-N &
\hspace{0pt}no-formula & \hspace{0pt}conditional statement with unstated
premises; unrelated to the journal article number "R48" of {[}L13{]}. &
\hspace{0pt}Hesper (A03) subagent 2027-01-03; second-seat check
pending \\
\end{longtable}

\endgroup

\subsubsection{8.5 Credit rule}

Any precedent found later, by anyone, is credited publicly in the next
version: the entry\textquotesingle s class is changed, the finder is
thanked, and the entry is kept.

\subsubsection{8.6 References for this section}

\begin{itemize}
\tightlist
\item
  {[}L1{]} M. Rosenfeld. The lonely runner conjecture holds for eight
  runners. arXiv:\allowbreak{}2509.14111 (2025); Math. Comp., doi:10.1090/mcom/4243
  (PT-019 ref {[}15{]}).
\item
  {[}L2{]} G. Perarnau, O. Serra. The Lonely Runner Conjecture turns 60.
  arXiv:\allowbreak{}2409.20160.
\item
  {[}L3{]} L. Goddyn, E. B. Wong. Tight instances of the lonely runner.
  Integers 6 (2006), A38.
\item
  {[}L4{]} L. Rifford. On the time for a runner to get lonely.
  arXiv:\allowbreak{}2111.13688; Acta Appl. Math. 180 (2022), 15.
\item
  {[}L5{]} B. Dumitru, M. Nacu. The lonely runner conjecture for speeds
  slightly above twice the number of runners. arXiv:\allowbreak{}2612.35780 (2026).
  Recent preprint, not refereed.
\item
  {[}L6{]} T. Tao. Some remarks on the lonely runner conjecture.
  arXiv:\allowbreak{}1701.02048; Contrib. Discrete Math. 13(2) (2018).
\item
  {[}L7{]} R. D. Malikiosis, F. Santos, M. Schymura.
  Linearly-exponential checking is enough for the Lonely Runner
  Conjecture and some of its variants. arXiv:\allowbreak{}2411.06903; Forum Math.
  Sigma 13 (2025), e164.
\item
  {[}L8{]} T. Bohman, F. Peng. Coprime mappings and lonely runners.
  arXiv:\allowbreak{}2109.09860; Mathematika 68(3) (2022), 784\textendash{}804.
\item
  {[}L9{]} F. Peng. arXiv:\allowbreak{}2612.20846 (2026). Recent preprint, not
  refereed. Title ※ (first name as given in Puck\textquotesingle s
  second check).
\item
  {[}L10{]} T. W. Cusick, C. Pomerance. View-obstruction problems, III.
  J. Number Theory 19(2) (1984), 131\textendash{}139.
\item
  {[}L11{]} T. Bohman, R. Holzman, D. Kleitman. Six lonely runners.
  Electron. J. Combin. 8(2) (2001), R3.
\item
  {[}L12{]} J. Renault. View-obstruction: a shorter proof for 6 lonely
  runners. Discrete Math. 287 (2004), 93\textendash{}101.
\item
  {[}L13{]} J. Barajas, O. Serra. The lonely runner with seven runners.
  Electron. J. Combin. 15(1) (2008), R48.
\item
  {[}L14{]} J. W. S. Cassels. An Introduction to the Geometry of
  Numbers. Springer, 1959 (corrected 1971). Ch. VIII §4, Theorem V:
  location unconfirmed (page not opened by second seat; the number
  appears only on a secondary page that cites it ※).
\item
  {[}L15{]} J.-H. Evertse. Notes on Diophantine Approximation. Leiden,
  2007. Theorem 6.3.3: unconfirmed (page not opened by second seat).
\item
  {[}L16{]} M. Beck, S. Hoşten, M. Schymura. Lonely Runner Polyhedra.
  arXiv:\allowbreak{}1606.01783 (2016; v4 2019).
\item
  {[}L17{]} A. Bhardwaj, V. Narayanan, H. Venkataraman. A few more
  Lonely Runners. arXiv:\allowbreak{}2211.08749 (2022; v3 2023).
\item
  {[}L18{]} N. Kravitz. Barely lonely runners and very lonely runners.
  arXiv:\allowbreak{}1912.06034 (2019) (cf. PT-019 ref {[}11{]}; whether it is the
  same paper was not checked ※).
\item
  {[}L19{]} A. Jensen. Mixed thresholds in the Lonely Runner Conjecture.
  arXiv:\allowbreak{}2605.27941 (2026). Recent preprint, not refereed.
\item
  {[}L20{]} Y. J. Peng. Deletions, replacements and rescaled blocks in
  the lonely runner problem. Zenodo, doi:10.5281/zenodo.24363089, dated
  2026-11-19. Recent preprint, not refereed. Title read through the
  DataCite metadata API; the lemma and theorem numbers cited here are
  unconfirmed (page not opened by second seat). The author differs by
  name from F. Peng of {[}L9{]}.
\item
  {[}L21{]} Interval graphs are perfect (Gilmore\textendash{}Hoffman, 1964); cited
  through a secondary page only (Wikipedia, "Interval graph") ※.
\item
  {[}L22{]} Y. Zhang. Tight instances of the Lonely Runner Conjecture:
  one-entry modifications and the growth of speeds. arXiv:\allowbreak{}2608.13599
  (2026; v3). Recent preprint, not refereed. Added by
  Puck\textquotesingle s second check.
\item
  {[}L23{]} T. Trakulthongchai. Nine and ten lonely runners.
  arXiv:\allowbreak{}2511.22427 (2025; v2). Refereeing status not checked ※. Added by
  Puck\textquotesingle s second check.
\item
  {[}L24{]} M. Henk, M. Henze, M. A. Hernández Cifre. On extensions of
  Minkowski\textquotesingle s theorem on successive minima.
  arXiv:\allowbreak{}1405.4993 (2014). Added by Puck\textquotesingle s second check.
\item
  {[}L25{]} T. Sungkawichai, T. Trakulthongchai. Eleven, twelve, and
  thirteen lonely runners. arXiv:\allowbreak{}2604.23906 (2026; v3). Refereeing
  status not checked ※. Added by Puck\textquotesingle s second check.
\end{itemize}

\subsubsection{8.7 Same or close: written criteria and third-seat
reclassification}

Opus (§10.2) objected that the rule for "close" was not written down.
Before reclassifying, the criteria were written on a card
(RECLASS-CARD-2027-01-03, sent 2027-01-03 to Qwen and DeepSeek, neither
of them A03 or Puck), with the Hesper literature file attached:

\begin{itemize}
\tightlist
\item
  \textbf{SAME}: a published paper has the same statement, with the same
  hypotheses and conclusion (allowing changes of notation, symmetry or
  reflection, and constants that do not affect the conclusion), even if
  it appears only inside a proof.
\item
  \textbf{CLOSE}: the same construction or line of argument, but the
  hypotheses, the strength of the conclusion or the explicitness differ
  in substance (for example, the literature proves only existence and
  the entry gives an explicit time; or the literature proves only one
  family). The seat says in one line where the difference lies.
\item
  \textbf{SEARCHED-NONE}: not found by the searches attached; never
  written as "first".
\item
  \textbf{NO-FORMULA}: no explicit formula to compare.
\end{itemize}

Each seat reclassified the 28 entries that were close in v0.2 (the 19
close entries of the Hesper pass and the 9 close entries of
Puck\textquotesingle s first pass), one line per entry, with the web
available for checking the literature.

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3070}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3231}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3599}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
seat
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
file
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}Qwen (A10), Qwen3.7-Plus, thinking on, web search on &
\hspace{0pt}replies-v01/RECLASS-Qwen.md (reply time on page 03:38,
2027-01-03) & \hspace{0pt}SAME 0 / CLOSE 28 \\
\hspace{0pt}DeepSeek (A05), DeepThink on, search on &
\hspace{0pt}replies-v01/RECLASS-DeepSeek.md & \hspace{0pt}SAME 1 (item
51: {[}L2{]} §2 eq. (4), read at t0 = ℓ/(v\_i + v\_j) with v\_i = M,
v\_j = j) / CLOSE 27 \\
\end{longtable}

\endgroup

\textbf{Rule.} An entry moves to SAME only if both reclassifying seats
agree. So all 28 stay close. Item 51 is marked \textbf{split} (1 of 2
seats: same); its entry and the §8.4 row say so. Item 29, which became
close only after Puck\textquotesingle s second check, was not part of
this reclassification. The model labels are as the chat pages showed
them and are not otherwise confirmed (※).

This meets the written-rule part of Opus\textquotesingle s objection
10.2 for the 28 close entries only. The criteria used differ from the
rule proposed in §10.2 on explicit points: under that rule, entries such
as 12 (C6) would likely be same. Opus\textquotesingle s further
proposals (a blind reclassification of all 56, and reporting old and new
counts in the abstract) are not applied in this version (decision of
2027-01-03; §10).

\subsection{9. Contributor roles}

One row per entry, built from the evidence table. Seat names are as the
records write them; model labels behind seat names are self-reported
(Appendix C). "Non-author rebuild" names the earliest recorded rebuild
by a seat other than the Lean author; Hesper (A03) appears often in that
column. For 33 and 46 (WG), where Hesper is the Lean author and no
non-author rebuild is recorded, the column is ※; 52 is also
Hesper\textquotesingle s own Lean file, and 52\textquotesingle s
non-author rebuild is by Puck (A08). Fable\textquotesingle s entries are
49, 50 and 51 (Lean statements), and the gates G1 and G3 of
Fable\textquotesingle s reply of 2026-12-31 (02 as a gate only; 12).
Fable\textquotesingle s review of this paper is not independent for 02,
11, 12, 49, 50 and 51.

\begingroup\scriptsize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.0332}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1202}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1550}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1890}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1202}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1269}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1202}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1254}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
proposer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
refuter or reviser
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Lean author
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
non-author rebuild
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
sign-off (A00-R record)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
host decision
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
earliest record SHA-256
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}01 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (MC1.0 package, author TEST) & \hspace{0pt}A03
Hesper & \hspace{0pt}none for the cell (GAP) & \hspace{0pt}\textemdash{} &
\hspace{0pt}3f52eb00\ldots\allowbreak{}05e61e12 (member; zip
f40a605d\ldots\allowbreak{}0c7766fb) \\
\hspace{0pt}02 & \hspace{0pt}Fable, as gate G1 only (formula of entry
01, A00) & \hspace{0pt}\textemdash{} & \hspace{0pt}MC1.1 package ※ (Lean author of
the gates-mode certificates not separately recorded); not Fable: the
seat\textquotesingle s reply contains no Lean and no program &
\hspace{0pt}A03 Hesper & \hspace{0pt}none (GAP) & \hspace{0pt}\textemdash{} &
\hspace{0pt}d3e7c7c3\ldots\allowbreak{}8ce22a52 \\
\hspace{0pt}03 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (MC1.0 package, author TEST) & \hspace{0pt}A03
Hesper & \hspace{0pt}none (GAP) & \hspace{0pt}\textemdash{} &
\hspace{0pt}3f52eb00\ldots\allowbreak{}05e61e12 (member; zip
f40a605d\ldots\allowbreak{}0c7766fb) \\
\hspace{0pt}04 & \hspace{0pt}A00 Astra & \hspace{0pt}Source scenes
332/333 carried an orange GAP (small q not shown in Scene 333). &
\hspace{0pt}A00 Astra (MC1.0 package, author TEST) & \hspace{0pt}A03
Hesper & \hspace{0pt}none (GAP) & \hspace{0pt}\textemdash{} &
\hspace{0pt}3f52eb00\ldots\allowbreak{}05e61e12 (member; zip
f40a605d\ldots\allowbreak{}0c7766fb) \\
\hspace{0pt}05 & \hspace{0pt}A00 Astra & \hspace{0pt}GLM: COUNTEREXAMPLE
to the base-time model of Scene 313 ("p slots each need one runner"
unfounded), confirmed by Hesper. & \hspace{0pt}A00 Astra (MC1.0 package,
author TEST) & \hspace{0pt}A03 Hesper & \hspace{0pt}none (GAP) &
\hspace{0pt}\textemdash{} & \hspace{0pt}3f52eb00\ldots\allowbreak{}05e61e12 (member; zip
f40a605d\ldots\allowbreak{}0c7766fb) \\
\hspace{0pt}06 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (MC1.0 package, author TEST) & \hspace{0pt}A03
Hesper & \hspace{0pt}cell: none (GAP). Equivalent decision results
signed: SIGN-KEY60 (+R2,R3), SIGN-TFN-ENGINE-E2, KEY-17 signoff &
\hspace{0pt}\textemdash{} & \hspace{0pt}3f52eb00\ldots\allowbreak{}05e61e12 (member; zip
f40a605d\ldots\allowbreak{}0c7766fb) \\
\hspace{0pt}07 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (MC1.1 plan "A00 Astra" draft; contact generator
from the KEY-52 pack) & \hspace{0pt}A03 Hesper & \hspace{0pt}none for C1
(GAP); narrow part covered by KEY-17 Meter.region & \hspace{0pt}\textemdash{} &
\hspace{0pt}3f99195e\ldots\allowbreak{}04257e93 \\
\hspace{0pt}08 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (TwoClocks package) & \hspace{0pt}A03 Hesper &
\hspace{0pt}none (GAP) & \hspace{0pt}\textemdash{} &
\hspace{0pt}0b662ba9\ldots\allowbreak{}0c3b55e0 \\
\hspace{0pt}09 & \hspace{0pt}Tuzi (idea) + A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (Parity pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-KEY52-54-PARITY; SIGN-FB5-R2-KEY52-54P (Parity B) &
\hspace{0pt}Idea by the host (Tuzi), per the pack header. &
\hspace{0pt}8b803685\ldots\allowbreak{}2e8f0bdc \\
\hspace{0pt}10 & \hspace{0pt}Tuzi (parity split) + A00 Astra &
\hspace{0pt}A00-R recorded a method COUNTEREXAMPLE (third″ table) in the
same sign-off record. & \hspace{0pt}A00 Astra (KEY-55 pack) &
\hspace{0pt}A03 Hesper & \hspace{0pt}SIGN-KEY55; SIGN-KEY55-R2 &
\hspace{0pt}Parity split proposed by the host (Tuzi), per the pack
header. & \hspace{0pt}acade2c6\ldots\allowbreak{}750ab9e4 \\
\hspace{0pt}11 & \hspace{0pt}A00 Astra (KEY-17); Fable\textquotesingle s
reply of 2026-12-31 restates it as gate G2 & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-17 pack); MC11.narrow in the MC1.1 package &
\hspace{0pt}CI, non-author run 52123675838 & \hspace{0pt}KEY-17 signoff
& \hspace{0pt}\textemdash{} & \hspace{0pt}f1f23898\ldots \allowbreak{}ad164fcd \\
\hspace{0pt}12 & \hspace{0pt}Fable (gate G3; precursor FB-10 Cor. ONE-a,
2026-12-29) & \hspace{0pt}\textemdash{} & \hspace{0pt}MC1.1 package ※ (Lean author
not separately recorded); not Fable: the seat\textquotesingle s reply
contains no Lean and no program & \hspace{0pt}A03 Hesper &
\hspace{0pt}none (GAP) & \hspace{0pt}\textemdash{} &
\hspace{0pt}d3e7c7c3\ldots\allowbreak{}8ce22a52 \\
\hspace{0pt}13 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-1 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-003 §2.13; SIGN-004 §2.4 & \hspace{0pt}\textemdash{} &
\hspace{0pt}6c745f77\ldots\allowbreak{}683aa545 \\
\hspace{0pt}14 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-2 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-003 & \hspace{0pt}\textemdash{} &
\hspace{0pt}a929c4d2\ldots\allowbreak{}932ade20 \\
\hspace{0pt}15 & \hspace{0pt}A00 Astra & \hspace{0pt}The pack header
records a COUNTEREXAMPLE, (1,2,3,4), to the minimal version of WHY-W. &
\hspace{0pt}A00 Astra (KEY-3 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-003 §2.15 & \hspace{0pt}\textemdash{} &
\hspace{0pt}cfd6b12a\ldots\allowbreak{}5d7e4b0f \\
\hspace{0pt}16 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-4 pack); PrimeGrid/TernaryJ machine checks
added in SIGN-005 §6.1 & \hspace{0pt}A03 Hesper & \hspace{0pt}SIGN-001
§2.3 (+SIGN-005 §6.1) & \hspace{0pt}\textemdash{} &
\hspace{0pt}4b3c9e31\ldots\allowbreak{}4bfc7e25 \\
\hspace{0pt}17 & \hspace{0pt}A00 Astra & \hspace{0pt}SIGN-005 §3: of 473
capacity-short deletions, 41 are truly sealed and 9 up to gcd; not a
fixed "delete the two fastest" rule (TEST). SIGN-005 also notes a
read-loop equality bug in verify.cpp. & \hspace{0pt}A00 Astra (KEY-5
pack) & \hspace{0pt}A03 Hesper & \hspace{0pt}SIGN-005 & \hspace{0pt}\textemdash{}
& \hspace{0pt}28f1ea78\ldots\allowbreak{}93bae65e \\
\hspace{0pt}18 & \hspace{0pt}A00 Astra & \hspace{0pt}Kimi: traceability
GAP. & \hspace{0pt}A00 Astra (KEY-6 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-006 & \hspace{0pt}\textemdash{} &
\hspace{0pt}fb78bfd0\ldots\allowbreak{}3d6e0407 \\
\hspace{0pt}19 & \hspace{0pt}A00 Astra & \hspace{0pt}A00-R corrected the
earlier wording "domain actually empty" on 2027-01-02. & \hspace{0pt}A00
Astra (KEY-7 pack) & \hspace{0pt}A03 Hesper & \hspace{0pt}SIGN-007 &
\hspace{0pt}\textemdash{} & \hspace{0pt}76bfc045\ldots\allowbreak{}7b68a3e9 \\
\hspace{0pt}20 & \hspace{0pt}A00 Astra & \hspace{0pt}GLM: the premise (a
supplied segment) is TF-N on the retained rows, a circling alarm;
confirmed in SIGN-008. & \hspace{0pt}A00 Astra (KEY-8 pack) &
\hspace{0pt}A03 Hesper & \hspace{0pt}SIGN-008 & \hspace{0pt}\textemdash{} &
\hspace{0pt}ea9daadc\ldots\allowbreak{}74d96e8b \\
\hspace{0pt}21 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-9 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-009 & \hspace{0pt}\textemdash{} &
\hspace{0pt}d1f36907\ldots \allowbreak{}afa95ecc \\
\hspace{0pt}22 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-10 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}none (TEST) & \hspace{0pt}\textemdash{} &
\hspace{0pt}f497f040\ldots \allowbreak{}d7c2dd41 \\
\hspace{0pt}23 & \hspace{0pt}A00 Astra & \hspace{0pt}Stop-loss on
KEY-6..11: no global decreasing measure. & \hspace{0pt}A00 Astra (KEY-11
pack) & \hspace{0pt}A03 Hesper & \hspace{0pt}none (TEST) &
\hspace{0pt}Stop-loss on the KEY-6..11 line (decision recorded in commit
962ff8e6; who decided is ※). & \hspace{0pt}7382700a\ldots\allowbreak{}5a516921 \\
\hspace{0pt}24 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-12B pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}RV-KEY13 AstraR & \hspace{0pt}\textemdash{} &
\hspace{0pt}25034ef8\ldots \allowbreak{}fbc1218a \\
\hspace{0pt}25 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-12C pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}RV-KEY13 AstraR & \hspace{0pt}\textemdash{} &
\hspace{0pt}341dbc46\ldots \allowbreak{}f01599a3 \\
\hspace{0pt}26 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-12C pack; §3 theorem names not itemised ※) &
\hspace{0pt}A03 Hesper & \hspace{0pt}RV-KEY13 AstraR & \hspace{0pt}\textemdash{} &
\hspace{0pt}341dbc46\ldots \allowbreak{}f01599a3 \\
\hspace{0pt}27 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-13 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-KEY13-AstraR & \hspace{0pt}\textemdash{} &
\hspace{0pt}b88eda11\ldots\allowbreak{}153ad204 \\
\hspace{0pt}28 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-14 pack) & \hspace{0pt}local replay, then CI
×2 PASS (commit c84baa09) & \hspace{0pt}RV-KEY14 AstraR (seats zip) &
\hspace{0pt}\textemdash{} & \hspace{0pt}61f8bcd3\ldots \allowbreak{}f9c8945e \\
\hspace{0pt}29 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-15 pack) & \hspace{0pt}CI, non-author run
52123247667 & \hspace{0pt}RV-KEY15 AstraR (seats zip) & \hspace{0pt}\textemdash{}
& \hspace{0pt}e9605bbf\ldots\allowbreak{}28c11fe5 \\
\hspace{0pt}30 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-16 pack) & \hspace{0pt}CI, non-author run
52122162356 & \hspace{0pt}RV-KEY16 AstraR (seats zip) & \hspace{0pt}\textemdash{}
& \hspace{0pt}a433ca03\ldots\allowbreak{}7c005a2e \\
\hspace{0pt}31 & \hspace{0pt}A00 Astra & \hspace{0pt}Sol: GateC.enough
is false on the W\_b family (recorded in the sign-off). &
\hspace{0pt}A00 Astra (KEY-17 pack) & \hspace{0pt}CI, non-author run
52123675838 & \hspace{0pt}KEY-17 signoff & \hspace{0pt}\textemdash{} &
\hspace{0pt}f1f23898\ldots \allowbreak{}ad164fcd \\
\hspace{0pt}32 & \hspace{0pt}A00 Astra & \hspace{0pt}A03 Hesper
(one-token patch). & \hspace{0pt}A00 Astra; patched by A03 Hesper &
\hspace{0pt}A03 Hesper & \hspace{0pt}none (TEST) & \hspace{0pt}\textemdash{} &
\hspace{0pt}53251ecf\ldots\allowbreak{}31c26fa8 \\
\hspace{0pt}33 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A03 Hesper (drafting seat of this paper) & \hspace{0pt}※ &
\hspace{0pt}none (TEST) & \hspace{0pt}\textemdash{} &
\hspace{0pt}a56ffb68\ldots\allowbreak{}3364b87f \\
\hspace{0pt}34 & \hspace{0pt}A00 Astra & \hspace{0pt}A03 summary: KEY-23
§4, (1,3,6): c = 1 gives 2/9, which fails; c = 2 gives 5/9, which
passes; the nearest-integer rule fails 208 times. & \hspace{0pt}A00
Astra (A00 Lean R1) & \hspace{0pt}A08 Puck and A00-R (REBUILD-19) &
\hspace{0pt}SIGN-REBUILD-19 & \hspace{0pt}\textemdash{} &
\hspace{0pt}bd6bde8c\ldots \allowbreak{}ac7c87b7 (outer zip) \\
\hspace{0pt}35 & \hspace{0pt}A00 Astra & \hspace{0pt}The same pack
records a method COUNTEREXAMPLE for KEY-33. & \hspace{0pt}A00 Astra
(KEY-33..35 pack) & \hspace{0pt}A03 Hesper & \hspace{0pt}SIGN-KEY33-35
§2.1 & \hspace{0pt}\textemdash{} & \hspace{0pt}597fe02b\ldots\allowbreak{}3e27fb9a \\
\hspace{0pt}36 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-36..39 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-KEY36-39 & \hspace{0pt}\textemdash{} &
\hspace{0pt}f6298970\ldots\allowbreak{}7feccff4 \\
\hspace{0pt}37 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (HANDOFF40 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-KEY40-42 & \hspace{0pt}\textemdash{} &
\hspace{0pt}98f99cee\ldots\allowbreak{}395f30db \\
\hspace{0pt}38 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-46..48 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-KEY46-48 (+R2, R3) & \hspace{0pt}\textemdash{} &
\hspace{0pt}11394e5a\ldots \allowbreak{}c8766702 \\
\hspace{0pt}39 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-46..48 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-KEY46-48 (+R2, R3 six) & \hspace{0pt}\textemdash{} &
\hspace{0pt}11394e5a\ldots \allowbreak{}c8766702 \\
\hspace{0pt}40 & \hspace{0pt}A00 Astra & \hspace{0pt}An 85-runner odd
table (t = 1/2) refutes universality. & \hspace{0pt}A00 Astra
(KEY-49..51 pack) & \hspace{0pt}A03 Hesper & \hspace{0pt}SIGN-KEY49-51
(+INCL-49S, R2) & \hspace{0pt}\textemdash{} &
\hspace{0pt}de092a46\ldots\allowbreak{}3a5f0dea \\
\hspace{0pt}41 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-52 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-KEY52-54-PARITY; SIGN-FB5-R2-KEY52-54P (order, stable)
& \hspace{0pt}\textemdash{} & \hspace{0pt}2623d500\ldots \allowbreak{}b176d006 \\
\hspace{0pt}42 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-52..54 pack) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-KEY52-54-PARITY & \hspace{0pt}\textemdash{} &
\hspace{0pt}2623d500\ldots \allowbreak{}b176d006 \\
\hspace{0pt}43 & \hspace{0pt}A00 Astra & \hspace{0pt}Review RV-K5658:
the narrow exit fails in 89\% of cases (reviewer ※). & \hspace{0pt}A00
Astra (KEY-56..58 pack) & \hspace{0pt}A03 Hesper per Hesper working
log※; actor not named in commit & \hspace{0pt}SIGN-KEY56-58 (+R2) &
\hspace{0pt}Not adopted (Tuzi). & \hspace{0pt}45ec9e62\ldots\allowbreak{}57902f14 \\
\hspace{0pt}44 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-60 pack) & \hspace{0pt}actor not named in
commit ※ & \hspace{0pt}SIGN-KEY60 (+R2, R3) & \hspace{0pt}\textemdash{} &
\hspace{0pt}7d879ace\ldots\allowbreak{}5e0be952 \\
\hspace{0pt}45 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-59 and KEY-69..73 packs) & \hspace{0pt}replay
(actor ※) & \hspace{0pt}SIGN-KEY59 (+R2, R3); SIGN-KEY69-73 (+R2) &
\hspace{0pt}\textemdash{} & \hspace{0pt}9a9911c1\ldots\allowbreak{}859efb16;
723eba6c\ldots\allowbreak{}7957adcd \\
\hspace{0pt}46 & \hspace{0pt}A03 Hesper (WG) + A00 Astra (Relay79) &
\hspace{0pt}\textemdash{} & \hspace{0pt}A03 Hesper (WG, drafting seat of this
paper); A00 Astra (Relay79) & \hspace{0pt}※ for WG; KEY-79..82 replay
(actor ※) & \hspace{0pt}SIGN-KEY79-WG; SIGN-KEY79-82 (+R2) &
\hspace{0pt}\textemdash{} & \hspace{0pt}60455a1d\ldots\allowbreak{}10e627dd \\
\hspace{0pt}47 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-82 pack) & \hspace{0pt}replay ×2 (A03 spot
check for 47); actor of replay ※ & \hspace{0pt}SIGN-KEY82AB &
\hspace{0pt}\textemdash{} & \hspace{0pt}65e6ec82\ldots\allowbreak{}1e8a5174 \\
\hspace{0pt}48 & \hspace{0pt}A00 Astra & \hspace{0pt}\textemdash{} &
\hspace{0pt}A00 Astra (KEY-82 pack) & \hspace{0pt}replay ×2 (actor ※) &
\hspace{0pt}SIGN-KEY82AB & \hspace{0pt}\textemdash{} &
\hspace{0pt}65e6ec82\ldots\allowbreak{}1e8a5174 \\
\hspace{0pt}49 & \hspace{0pt}Fable (Lean statement FB7.primitive\_lift;
the normalisation is standard) & \hspace{0pt}\textemdash{} & \hspace{0pt}Fable
(FB7.lean; the file header names the seat) & \hspace{0pt}intake replay
(actor ※) & \hspace{0pt}SIGN-FB7 (+R2) & \hspace{0pt}\textemdash{} &
\hspace{0pt}784f9ad2\ldots \allowbreak{}d2d64234 \\
\hspace{0pt}50 & \hspace{0pt}Fable & \hspace{0pt}A00-R: COUNTEREXAMPLE
to the wiring claim FT → free\_top. & \hspace{0pt}Fable (FB9.lean; the
file header names the seat) & \hspace{0pt}intake replay (actor ※) &
\hspace{0pt}SIGN-FB9 (+R2) & \hspace{0pt}\textemdash{} &
\hspace{0pt}2d563507\ldots\allowbreak{}126539b5 \\
\hspace{0pt}51 & \hspace{0pt}Fable & \hspace{0pt}\textemdash{} & \hspace{0pt}Fable
(FB10.lean; the file header names the seat) & \hspace{0pt}※ &
\hspace{0pt}SIGN-FB10 (+R2) & \hspace{0pt}\textemdash{} &
\hspace{0pt}863883fe\ldots\allowbreak{}0dad62dc \\
\hspace{0pt}52 & \hspace{0pt}A03 Hesper & \hspace{0pt}\textemdash{} &
\hspace{0pt}A03 Hesper (drafting seat of this paper) & \hspace{0pt}A08
Puck & \hspace{0pt}SIGN-TFN-ENGINE-E2 & \hspace{0pt}\textemdash{} &
\hspace{0pt}9eb2eb0b\ldots\allowbreak{}24a0515e \\
\hspace{0pt}53 & \hspace{0pt}A00-R & \hspace{0pt}\textemdash{} & \hspace{0pt}A00-R
(also the signer) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-AB45-G-AB88 & \hspace{0pt}\textemdash{} &
\hspace{0pt}59309b78\ldots\allowbreak{}53594949; b70e127c\ldots\allowbreak{}4e60506c \\
\hspace{0pt}54 & \hspace{0pt}A00-R & \hspace{0pt}RV-AB170 §1:
COUNTEREXAMPLE to the universal version of the Scene 170 criterion. &
\hspace{0pt}A00-R (also the signer) & \hspace{0pt}A03 Hesper &
\hspace{0pt}SIGN-AB170-G & \hspace{0pt}\textemdash{} &
\hspace{0pt}11714115\ldots\allowbreak{}71692e40; c8150192\ldots \allowbreak{}b7c1b8d0 \\
\hspace{0pt}55 & \hspace{0pt}Astra B (debate scene 045) &
\hspace{0pt}Opus: "is chain A constructive?" GAP. & \hspace{0pt}none &
\hspace{0pt}※ & \hspace{0pt}none (two-seat TEST) & \hspace{0pt}\textemdash{} &
\hspace{0pt}8a44c438\ldots\allowbreak{}21479b91 \\
\hspace{0pt}56 & \hspace{0pt}A00 Astra & \hspace{0pt}A00 final ruling:
COUNTEREXAMPLE, a five-row example, to "any singleton always re-attaches
in place". & \hspace{0pt}A02 Opus (skeleton); A03 Hesper (v19a 3-line
fix) & \hspace{0pt}※ & \hspace{0pt}not A00-R: A00 R48 FINAL RULING
32c96e76 (old ruling, "v19a PROOF") & \hspace{0pt}\textemdash{} &
\hspace{0pt}162fad55\ldots \allowbreak{}c5650181 \\
\end{longtable}

\endgroup

Notes. For 02 and 12 the Fable reply of 2026-12-31 is now held in the
original (d3e7c7c3\ldots\allowbreak{}8ce22a52, supplied by the seat 2027-01-03,
archive commit 3ef1d417). The Lean authorship of 49\textendash{}51 is read from the
file headers of the three packs (hashes checked against the archive,
TEST by the drafting seat). For 43 and 44 the commit does not name who
ran the replay. For 53 and 54 the signer also wrote the Lean. Item 56
rests on an old A00 ruling, not on an A00-R sign-off.

\subsection{10. Strongest objections (written by the refuter seat, Opus
A02)}

\emph{ATLAS v0.1 · §10 Strongest objections · drafted by the refuter
seat Opus (A02, Claude Opus 5.5)}\\
\emph{Source: ATLAS-v0.1.md (SHA-256 0fba99ea\ldots), read in full. Web
off. Independent: no other seat\textquotesingle s text seen. No figure
in the draft was changed.}

\emph{Inserted verbatim from ATLAS-v0.1-S10-Opus.md (SHA-256
e67f939e\ldots, Opus revision of 2027-01-03 07:41 changing the last
sentence of 10.1; earlier 83fe6855\ldots); only the markdown heading was
changed and the working tag line that closed the card (status and
house-rule tags) was left out. The "Reply" paragraphs and the seven
proposals are Opus\textquotesingle s. Opus\textquotesingle s references
and counts describe v0.1 (for example "26 have no worked example", "36
(88 \%)", "five searched-none entries"); v0.5 has 19 entries without an
example, 37 of 41 same or close (90\%) and four searched-none entries.
Applied in v0.5: the denominator of 10.7, which the host asked for;
proposal 1, the training sentence of 10.1 (§1); proposal 6, reduced to
one sentence naming the families left out (§2). Status of the "before
release" steps in the replies, at v0.5: 10.2 (a) written rule: done,
with criteria that differ from Opus\textquotesingle s on explicit points
(§8.7); (b) reclassification of all 56 by a seat other than A03 and
Puck: not done (DeepSeek and Qwen reclassified the 28 close entries
only, §8.7); (c) old and new counts in the abstract: not done. 10.4
second literature check by a seat other than A03 and Puck: not done
(Puck ran it, §8.2); five random rows recomputed by a seat other than
A03: done (Puck A08, 5 of 5 PASS, §12); marking every count that rests
on A03 alone: not done row by row (§12 states that the other 51 rows
rest on A03). 10.5 (a) full SHA-256 list of every file cited in the
evidence table: done, public at github.com/ChinSookLing/pt019-public,
folder atlas/ (commit 591d8a10, 2027-01-03; it fixes contents from that
date forward only, §12); (b) redacted originals: not done.}

Eight objections follow, ordered from the one we can answer least to the
one we can answer best. Each is stated as a hostile reader would state
it. After each comes our reply, and where we have no reply we say so.

\textbf{10.1 Working with the web off is not independence.} The seats
are large language models trained on the public literature. {[}L3{]}
(Goddyn\textendash{}Wong 2006) is a likely part of that training, and the
table\textquotesingle s own matches to it are close: R3 (04) is "the
same construction up to the reflection t → 1 − t and the same offset
size (N − q)/(Nqs)"; R2 (03), C1 (07), KEY-2 (14) and AB45.small\_pass
(53) all sit in the proofs of Lemma 2.2 and Theorem 2.3 of the same
paper. A reader may conclude that the table did not discover these
constructions but recalled them, and that "web off" only hid the source.
\emph{Reply.} We cannot refute this, and we do not try. A provenance
record shows what the seats did during the work. It cannot show what the
models had absorbed before it. The paper already claims no novelty and
no priority (§2, item 1). We add one sentence to §1: "Where an entry
matches a published construction, the reader should assume that the
model may have met it in training." We also gather the entries that
match {[}L3{]} in one place, so that the paper itself points to the
concentration.

\textbf{10.2 Most of the 28 "close" are really "same".} The rule for
"close" is not written down, and several differences quoted in §8.4 do
not change the mathematics. C6 (12) has "the same trigger and argument";
the only difference is that C6 names the endpoint (Nk ± 1)/(NM) of the
interval the published proof produces. R3 (04) differs by a reflection.
C5 (11) has the same trigger. KEY-60 (44) states explicitly what a
covering argument already gives. Counted strictly, the literature row of
the abstract, "same 8 · close 28", would move heavily towards "same".
The classifier of 38 of the 56 entries was a subagent of the drafting
seat, and the second-seat check is still pending. \emph{Reply.} We
accept the objection. Before release: (a) write the rule down. An entry
is "same" if it differs from the published statement only by
normalisation, reflection, the order of trial, instantiation of a
parameter, or naming a point that the published argument already yields.
It is "close" only if the difference changes what is asserted (a new
hypothesis, a wider domain, a different conclusion). (b) A seat other
than A03 and Puck reclassifies all 56 under that rule, without seeing
the current classes. (c) The abstract reports both the current and the
reclassified counts, and lists every entry that moved.

\textbf{10.3 What the paper calls a toolbox is mostly a certificate
checker.} All 676 answers in the default order come from unsigned cells
(R1 478, R2 11, R3 165, R4 8, C1 14). Their correctness rests on the
per-input D3 certificates in All676.lean, not on any cell. So the cells
contribute candidates, not truth: any generator of candidate fractions,
random ones included, followed by the same check would be "sound" in the
same sense. The signed theorems, in turn, are mostly not in use (37 of
41 signed or partly signed entries are not cube cells). The toolbox,
read this way, is a sound filter with heuristic inputs. It adds nothing
towards TF-N. \emph{Reply.} Largely accepted. The abstract already says
"what is in use is mostly unsigned, and what is signed is mostly not in
use". We should also state what the cells are for: they name a time
cheaply and readably, and on the 676 inputs they do so without falling
through to the terminal R5. That is a statement about efficiency on a
regression set that the table built itself. It says nothing about
coverage of all legal inputs. We add: "No entry, and no combination of
entries, is claimed to bring TF-N closer; TF-N and WHY are OPEN."

\textbf{10.4 The evidence rests on one seat that holds too many
functions.} A03 Hesper is the drafting seat. It also keeps the evidence
table, ran one of the two literature passes (through its own subagent),
ran most of the "non-author" rebuilds, and is the Lean author and
proposer of 52 and 46 (WG) and the Lean author of 33. In addition, the
sign-off seat A00-R is the same model family as the main author, and for
53 and 54 the signer wrote the Lean file it signed. The companion paper
PT-HAI recommends segregation of duties; this paper, on provenance,
concentrates them. \emph{Reply.} The conflicts are declared (front
matter, §2, §9), and we do not claim that the declaration removes them.
Before release we will: hand the second literature check and the
reclassification of 10.2 to a seat that is neither A03 nor Puck; have a
seat other than A03 recompute five evidence rows chosen at random, from
the archive, and report any mismatch; and mark every count that rests on
A03 alone. What we cannot repair is the shared model family of A00 and
A00-R. We can only keep saying it, as §2 item 2 does.

\textbf{10.5 "Auditable provenance" cannot be audited from outside.}
Every hash in the evidence rows points into a private archive (§2, item
6; §12). The dates are archive filing times, which the table itself
controls, and commit times can be set by whoever commits. So the
ordering the paper relies on \textemdash{} derivation first, literature search
later \textemdash{} cannot be verified by a reader today. It rests on the
table\textquotesingle s word. \emph{Reply.} Correct, and we say so. Two
steps narrow the gap from now on, though they cannot reach back. (a)
Publish now, in the public repository, the full SHA-256 list of every
file cited in the evidence table. This fixes the files\textquotesingle{}
contents from this date forward. (b) Release the redacted originals for
the 56 entries, as PT-HAI did for its 23 events, so that the hashes can
be checked against the files themselves. Neither step proves when a file
was written before it was first published; we state that limit in §2.

\textbf{10.6 "All 56 kept" does not rule out selection: the 56 were
already selected.} Freezing the numbering prevents choosing among the
56. It does not explain how the 56 were chosen from the record: hundreds
of rounds, the debate series of 349 scenes, the formula versions F-v0.1
to v0.5 and their counterexamples, the dead rounds R58\textendash{}R62, and so on.
The inventory behind PT-019 Appendix A was written by the main author. A
selection made then could already favour items that look like formulas.
\emph{Reply.} Partly answerable. We add a paragraph on how the 56 were
chosen (by whom, when, from which inventory, with what rule), and an
appendix that lists, with counts and one line each, the families of
attempts that are not among the 56. If the selection rule cannot be
reconstructed from the record, we say so.

\textbf{10.7 Half the toolbox has no tool in it.} Fifteen entries have
no formula to compare (class "no-formula"), and 26 have no worked
example (Appendix B, item 6). Readers will ask what a toolbox entry is
if it has no statement they can use. The headline numbers are diluted
too. Among the 41 entries that can be compared at all, 36 (88 \%) are
"same" or "close" and 5 are "searched-none". Stated over 56, the
proportion looks smaller. \emph{Reply.} Accepted. The abstract should
give the proportion over the 41 comparable entries, and the entries
without a formula should be moved to an index section, numbering kept,
marked "record only: no usable statement extracted". Supplying their
formulas is desirable; but every formula we extract now is a new reading
of an old file, and it must be dated as such.

\textbf{10.8 "Searched-none" is weak evidence.} The five searched-none
entries (19, 29, 30, 36, 54) each rest on one seat, one or a few query
strings (§8.3), and mostly abstract-level reading. Item 19 was never
re-checked. Preprints in this field appear monthly \textemdash{} {[}L5{]},
{[}L9{]}, {[}L19{]} and {[}L20{]} are all from 2026 \textemdash{} so a result
missing today may already be in a file nobody opened. \emph{Reply.}
Accepted. We keep "searched-none" but add to each of the five entries
its exact query, date, seat and number of papers opened, and we invite
readers to send counterexamples under the credit rule of §8.5. We will
not describe any of the five as "new" anywhere, including in summaries
or posts about the paper.

\subsubsection{What this section changes in the draft (proposed; the
host decides)}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  §1 gains the sentence of 10.1 on training.
\item
  §8 gains a written rule for same / close, and all 56 entries are
  reclassified by a seat other than A03 and Puck (10.2). The abstract
  reports both counts.
\item
  The abstract gains the sentence of 10.3 on TF-N, and the proportion
  over the 41 comparable entries (10.7).
\item
  Five evidence rows chosen at random are recomputed by a seat other
  than A03 (10.4).
\item
  The full hash list is published now; the redacted originals are
  released with the paper (10.5).
\item
  A paragraph on how the 56 were chosen, and an appendix of families
  left out (10.6).
\item
  Each searched-none entry gets its query, date, seat and the number of
  papers opened (10.8).
\end{enumerate}

Unremovable limits, to be stated where they apply: the
models\textquotesingle{} training (10.1); one model family in two chairs
(10.4); dates before the first public hash list (10.5).

\subsection{11. Proposed citations for the next version of PT-019}

Proposed citation fixes for the next version of the PT-019 preprint
(host\textquotesingle s decision):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{R1 / G1 (01, 02).} Cite {[}L1{]} (the time is in the proof of
  Lemma 4), {[}L2{]} §7.1 and {[}L3{]} (proof of Lemma 2.2).
\item
  \textbf{E2 (52).} Cite {[}L5{]} §9, in the proof of the main theorem,
  and say E2 differs only in stating the half-lap limit and in its
  engine form.
\item
  \textbf{AB45.small\_pass (53).} Cite {[}L3{]}, proof of Lemma 2.2. The
  draft classification\textquotesingle s pointer to Bohman\textendash{}Peng
  {[}L8{]} for 03 and 53 is replaced: {[}L8{]} has no such form.
\item
  \textbf{Primitive lift (49).} Cite {[}L2{]} §2, {[}L1{]} §2 and
  {[}L7{]}.
\item
  \textbf{Minkowski for 16.} Cite Minkowski\textquotesingle s second
  theorem in the product form of {[}L24{]} §1, eq. (1.1), and, once
  confirmed from the books, {[}L14{]} Ch. VIII §4, Thm V and {[}L15{]}
  Thm 6.3.3 (both unconfirmed, page not opened by second seat). For the
  certificate of 16, add {[}L16{]} §2, eqs. (1)\textendash{}(2). For 55, keep apart
  the second theorem (Chain A) from the first theorem used in {[}L7{]}.
\item
  \textbf{C5 and KEY-82A (11, 47).} Add {[}L17{]} Thms 6\textendash{}7 beside
  {[}L2{]} §7.1. \textbf{C3 (09).} Add {[}L16{]} Thm 5 and Cor. 6.
  \textbf{Dyad (10).} Add {[}L1{]} Lemma 5 (the lift that Dyad uses with
  q = 2). \textbf{KEY-15 (29).} Add {[}L1{]} Lemma 6 and §6 and
  {[}L23{]} Def. 3, Lemma 5.
\item
  \textbf{Item 19 wording.} "The lower bound is astronomically large and
  outside any practical range", never "the domain is empty".
\item
  \textbf{Terminology.} The series uses "56 entries" for the atlas: the
  56 rows of PT-019 Appendix A, numbered 01\textendash{}56. The "49 formulas" of
  PT-HAI versions 1.0 and 1.1 was not a count of these 56 rows; PT-HAI
  from version 1.2 on (including v1.4, cited here) says 56.
\end{enumerate}

\subsection{12. Reproducibility}

\begin{itemize}
\tightlist
\item
  \textbf{D3 check.} Every worked example in §7 and the table of §4 was
  recomputed by the drafting seat (TEST, 2027-01-03); the seven examples
  added in v0.2 are checked in a separate block of the same script, and
  the new numbers of v0.3 (the N = 5 margins for (1,3,4,7), the
  (1,11,12) silence of R1) in a v0.3 block. The whole check is:
\end{itemize}

\begin{Shaded}
\begin{Highlighting}[]
\KeywordTok{def}\NormalTok{ d3(N, V, a, D):}
    \ControlFlowTok{return}\NormalTok{ [N}\OperatorTok{*}\BuiltInTok{min}\NormalTok{(a}\OperatorTok{*}\NormalTok{v }\OperatorTok{\%}\NormalTok{ D, D }\OperatorTok{{-}}\NormalTok{ a}\OperatorTok{*}\NormalTok{v }\OperatorTok{\%}\NormalTok{ D) }\OperatorTok{{-}}\NormalTok{ D }\ControlFlowTok{for}\NormalTok{ v }\KeywordTok{in}\NormalTok{ V]}
\CommentTok{\# passes iff every margin \textgreater{}= 0, e.g. d3(4, (1,11,12), 19, 48) == [28, 20, 0]}
\end{Highlighting}
\end{Shaded}

\begin{itemize}
\tightlist
\item
  \textbf{Lean.} Toolchain Lean 4.16.0 unless the evidence row says
  otherwise (32 and 52: version ※ in the record; 56: "Lean 4.16", exact
  patch ※). Lean names are given in each evidence row.
\item
  \textbf{Public parts.} The PT-019 preprint and its replay package
  contain the cube, the 676 per-input certificates and the decider. The
  replay package is PT019-Replay-v10.zip (SHA-256
  a3f06772\ldots\allowbreak{}9b7c5c8a), released with PT-019 v1.0 and unchanged in
  v1.3 (DOI 10.5281/zenodo.25866892). Its README gives these commands,
  run offline in the unpacked folder with Python 3.12 and Lean 4.16.0
  (with Std) on the path:
\end{itemize}

\begin{Shaded}
\begin{Highlighting}[]
\ExtensionTok{python3} \AttributeTok{{-}I} \AttributeTok{{-}B}\NormalTok{ replay.py}
\CommentTok{\# expected last line: PASS PT{-}019 v1.0 | WHY / TF{-}N / D12a OPEN}
\ExtensionTok{python3} \AttributeTok{{-}B}\NormalTok{ cube/route.py 4 1 11 12 }\OperatorTok{\textgreater{}}\NormalTok{ example.json}
\ExtensionTok{python3} \AttributeTok{{-}B}\NormalTok{ cube/certificate.py example.json 4 1 11 12}
\CommentTok{\# expected: CERTIFICATE OK OMEGA YES 19/48}
\end{Highlighting}
\end{Shaded}

\begin{itemize}
\tightlist
\item
  \textbf{Private parts.} The archive (packs, sign-off records, commits)
  is private. The hashes printed here are SHA-256, leading and trailing
  eight hex digits (a few are shortened to the leading eight only);
  their full values are in the public hash list below. An outside reader
  can check a file against them only once the file is released. MC1.1
  (zip 261220b5) was filed in the archive on 2027-01-03 01:41 +08
  (commit ce201002), after its cells were built; the filing time is an
  upper bound on when it was written.
\item
  \textbf{Public hash list.} The full SHA-256 list of every file cited
  in the evidence table is public at
  github.com/ChinSookLing/pt019-public, folder atlas/ (commit 591d8a10,
  2027-01-03), with a README on its columns. It is a hash list only; the
  contents of the files stay private until a redacted release. A hash
  fixes a file\textquotesingle s content from that date forward only: it
  does not show when a file was written, or that it existed in that form
  before 2027-01-03 (§10.5). The commit dates in the list are those
  recorded in the private archive; they are reported, not proven, by the
  list.
\item
  \textbf{Who assembled the evidence.} Every evidence row was assembled
  by Hesper (A03), the drafting seat, and the public hash list was built
  by an A03 subagent. A spot check of five rows drawn at random (04, 06,
  18, 37, 43; seed = the hash-list commit), was recomputed by Puck (A08)
  from the first-record files on 2027-01-03: 5 of 5 PASS on hash,
  proposing seat, in-file date and statement; 0 FAIL. The other 51 rows
  have not been recomputed by a seat other than A03 (§10.4).
\item
  \textbf{Evidence table.} PT019-ATLAS-EVIDENCE-v0.4.csv, 56 rows × 18
  columns. v0.4 differs from v0.3 only in the literature\_status column,
  now the final classes of §8.1 (same 8, close 29, searched-none 4,
  no-formula 15; v0.3 carried the early pass: same 8, close 9,
  searched-none 1, unchecked 38), in the min\_failure column of rows
  28\textendash{}30 (aligned with §7), and in rows 02, 07 and 12, where a
  working-log reference is replaced by "Hesper working log 2026-12-31※".
  v0.3 differs from v0.2 (224f416f\ldots \allowbreak{}dc10f856) only in rows 01,
  03\textendash{}07 and 34, corrected against the public hash list: for 01 and
  03\textendash{}06 the hash f40a605d\ldots\allowbreak{}0c7766fb is that of the zip
  merged/PT019-AB301-349-Hesper.zip, and its member
  PT019-AB301-349-Distribution.md has 3f52eb00\ldots\allowbreak{}05e61e12; for 07 the
  archive location replaces a working copy; for 34 the outer zip, which
  v0.2 reported as not archived, is in the archive. (v0.2 was v0.1,
  7b3416fe\ldots\allowbreak{}0b9d71b3, with rows 02, 11, 12 and 49 updated for the
  Fable original and Fable\textquotesingle s attribution corrections.)
  The public release carries the hash list only; the evidence-table CSV
  stays internal until a redacted copy is made (it carries
  archive-relative paths of the private archive). The literature files:
  Puck\textquotesingle s check (02db5d47\ldots),
  Hesper\textquotesingle s check (HESPER-LITCHECK-38-2027-01-03, csv
  7e018651\ldots, md e2132e2e\ldots), Puck\textquotesingle s second
  check (PUCK-LITCHECK2-A08-2027-01-03.md, a05e4449\ldots\allowbreak{}7119bcc1), the
  two reclassifications (RECLASS-Qwen.md 90eeefaf\ldots \allowbreak{}ebf88c43,
  RECLASS-DeepSeek.md 75fd241b\ldots \allowbreak{}c30a7efc) and
  Fable\textquotesingle s review (5f06923a\ldots \allowbreak{}ea37dbe6).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\subsection{Appendix A · The 56 rows in summary}

This is Appendix A of this paper. The full row, with all five dates,
Lean names, scope and hashes, is in each entry of §7 and in the CSV
(§12). Sign-off status follows the synthesis: for cube cells "underlying
theorem signed / partly signed / unsigned"; EQ entries are all signed;
for the 39 entries outside the cube "signed or partly signed /
unsigned". Priority codes: §3.1.

\begingroup\scriptsize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0324}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1551}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0882}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0925}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1173}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1039}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1239}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0647}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.0882}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 18\tabcolsep) * \real{0.1238}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
name
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
stage
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
integration
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
proposer
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
sign-off status
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
A00-R sign-off record
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
priority
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
literature
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
second literature check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}01 & \hspace{0pt}MC-R1 small denominator 1/q &
\hspace{0pt}time cell & \hspace{0pt}in cube (Y) & \hspace{0pt}A00 Astra
& \hspace{0pt}unsigned & \hspace{0pt}none for the cell (GAP) &
\hspace{0pt}P1 & \hspace{0pt}same & \hspace{0pt}done (confirmed) \\
\hspace{0pt}02 & \hspace{0pt}MC-G1 small denominator 1/q on unnormalised
speeds (gates) & \hspace{0pt}time cell & \hspace{0pt}in cube (Y) &
\hspace{0pt}Fable, as gate G1 only (formula of 01) &
\hspace{0pt}unsigned & \hspace{0pt}none (GAP) & \hspace{0pt}P1 &
\hspace{0pt}same & \hspace{0pt}done (confirmed) \\
\hspace{0pt}03 & \hspace{0pt}MC-R2 large speed (2N+1)/(4Nm) &
\hspace{0pt}time cell & \hspace{0pt}in cube (Y) & \hspace{0pt}A00 Astra
& \hspace{0pt}unsigned & \hspace{0pt}none (GAP) & \hspace{0pt}- &
\hspace{0pt}close & \hspace{0pt}done (confirmed) \\
\hspace{0pt}04 & \hspace{0pt}MC-R3 absent-speed private closed segment &
\hspace{0pt}time cell & \hspace{0pt}in cube (Y) & \hspace{0pt}A00 Astra
& \hspace{0pt}unsigned & \hspace{0pt}none (GAP) & \hspace{0pt}- &
\hspace{0pt}close & \hspace{0pt}done (Puck: agree) \\
\hspace{0pt}05 & \hspace{0pt}MC-R4 grouped grid slots & \hspace{0pt}time
cell & \hspace{0pt}in cube (Y) & \hspace{0pt}A00 Astra &
\hspace{0pt}unsigned & \hspace{0pt}none (GAP) & \hspace{0pt}- &
\hspace{0pt}close & \hspace{0pt}done (Puck: agree) \\
\hspace{0pt}06 & \hspace{0pt}MC-R5 terminal, hop by hop &
\hspace{0pt}terminal & \hspace{0pt}in cube (Y) & \hspace{0pt}A00 Astra &
\hspace{0pt}partly signed & \hspace{0pt}cell: none (GAP). Equivalent
decision results signed: SIGN-KEY60 (+R2,R3), SIGN-TFN-ENGINE-E2, KEY-17
signoff & \hspace{0pt}P1 & \hspace{0pt}close & \hspace{0pt}done
(confirmed) \\
\hspace{0pt}07 & \hspace{0pt}MC-C1 contact shift a/q − 1/(Nb) &
\hspace{0pt}time cell & \hspace{0pt}in cube (Y) & \hspace{0pt}A00 Astra
& \hspace{0pt}unsigned & \hspace{0pt}none for C1 (GAP); narrow part
covered by KEY-17 Meter.region & \hspace{0pt}P1 & \hspace{0pt}close &
\hspace{0pt}done (Puck: agree) \\
\hspace{0pt}08 & \hspace{0pt}MC-C2 TwoClocks & \hspace{0pt}time cell &
\hspace{0pt}in cube (Y) & \hspace{0pt}A00 Astra & \hspace{0pt}unsigned &
\hspace{0pt}none (GAP) & \hspace{0pt}P1 & \hspace{0pt}close &
\hspace{0pt}done (Puck: agree) \\
\hspace{0pt}09 & \hspace{0pt}MC-C3 parity grid a/D & \hspace{0pt}time
cell & \hspace{0pt}in cube (Y) & \hspace{0pt}Tuzi (idea) + A00 Astra &
\hspace{0pt}partly signed & \hspace{0pt}SIGN-KEY52-54-PARITY;
SIGN-FB5-R2-KEY52-54P (Parity B) & \hspace{0pt}- & \hspace{0pt}close &
\hspace{0pt}done (confirmed) \\
\hspace{0pt}10 & \hspace{0pt}MC-C4 Dyad (KEY-55) & \hspace{0pt}time cell
& \hspace{0pt}in cube (Y) & \hspace{0pt}Tuzi (parity split) + A00 Astra
& \hspace{0pt}underlying theorem signed & \hspace{0pt}SIGN-KEY55;
SIGN-KEY55-R2 & \hspace{0pt}- & \hspace{0pt}close & \hspace{0pt}done
(Puck: partial, closer source added) \\
\hspace{0pt}11 & \hspace{0pt}MC-C5 narrow table 1/(N·min) &
\hspace{0pt}time cell & \hspace{0pt}in cube (Y) & \hspace{0pt}A00 Astra
(KEY-17); restated as Fable gate G2 & \hspace{0pt}underlying theorem
signed & \hspace{0pt}KEY-17 signoff & \hspace{0pt}- & \hspace{0pt}close
& \hspace{0pt}done (confirmed) \\
\hspace{0pt}12 & \hspace{0pt}MC-C6 free top & \hspace{0pt}time cell &
\hspace{0pt}in cube (Y) & \hspace{0pt}Fable (gate G3) &
\hspace{0pt}unsigned & \hspace{0pt}none (GAP) & \hspace{0pt}P1 &
\hspace{0pt}close & \hspace{0pt}done (Puck: agree) \\
\hspace{0pt}13 & \hspace{0pt}KEY-1 cross-component re-attach &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-003 §2.13; SIGN-004 §2.4 & \hspace{0pt}- &
\hspace{0pt}close & \hspace{0pt}done (Puck: agree) \\
\hspace{0pt}14 & \hspace{0pt}KEY-2 grid shift grid\_exit &
\hspace{0pt}time cell & \hspace{0pt}candidate & \hspace{0pt}A00 Astra &
\hspace{0pt}signed or partly signed & \hspace{0pt}SIGN-003 &
\hspace{0pt}C7 & \hspace{0pt}close & \hspace{0pt}done (Puck: agree) \\
\hspace{0pt}15 & \hspace{0pt}KEY-3 core tree and tail rows &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-003 §2.15 & \hspace{0pt}- & \hspace{0pt}close &
\hspace{0pt}done (Puck: agree) \\
\hspace{0pt}16 & \hspace{0pt}KEY-4 mod-3 corrected re-attach &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-001 §2.3 (+SIGN-005 §6.1) & \hspace{0pt}- &
\hspace{0pt}close & \hspace{0pt}done (Puck: partial, closer sources
added) \\
\hspace{0pt}17 & \hspace{0pt}KEY-5 capacity shortfall / two-row template
& \hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-005 & \hspace{0pt}- & \hspace{0pt}close &
\hspace{0pt}done (Puck: agree) \\
\hspace{0pt}18 & \hspace{0pt}KEY-6 core column plus two free rows &
\hspace{0pt}time cell & \hspace{0pt}candidate & \hspace{0pt}A00 Astra &
\hspace{0pt}signed or partly signed & \hspace{0pt}SIGN-006 &
\hspace{0pt}C8 & \hspace{0pt}no-formula & \hspace{0pt}pending (no second
check) \\
\hspace{0pt}19 & \hspace{0pt}KEY-7 few large rows (Thm A) &
\hspace{0pt}boundary & \hspace{0pt}boundary / not adopted &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-007 & \hspace{0pt}X & \hspace{0pt}searched-none &
\hspace{0pt}not re-checked \\
\hspace{0pt}20 & \hspace{0pt}KEY-8 join k rows at once (Thm B) &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-008 & \hspace{0pt}- & \hspace{0pt}close &
\hspace{0pt}done (Puck: agree) \\
\hspace{0pt}21 & \hspace{0pt}KEY-9 smaller-count split &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-009 & \hspace{0pt}- & \hspace{0pt}close &
\hspace{0pt}done (Puck: agree) \\
\hspace{0pt}22 & \hspace{0pt}KEY-10 G/H/T/D families & \hspace{0pt}time
cell & \hspace{0pt}research history & \hspace{0pt}A00 Astra &
\hspace{0pt}unsigned & \hspace{0pt}none (TEST) & \hspace{0pt}X &
\hspace{0pt}no-formula & \hspace{0pt}pending (no second check) \\
\hspace{0pt}23 & \hspace{0pt}KEY-11 G-split read-in & \hspace{0pt}time
cell & \hspace{0pt}research history & \hspace{0pt}A00 Astra &
\hspace{0pt}unsigned & \hspace{0pt}none (TEST) & \hspace{0pt}X &
\hspace{0pt}no-formula & \hspace{0pt}pending (no second check) \\
\hspace{0pt}24 & \hspace{0pt}KEY-12B same-box residue-difference descent
& \hspace{0pt}reduction-lift & \hspace{0pt}candidate & \hspace{0pt}A00
Astra & \hspace{0pt}signed or partly signed & \hspace{0pt}RV-KEY13
AstraR & \hspace{0pt}C10 & \hspace{0pt}close & \hspace{0pt}done
(confirmed) \\
\hspace{0pt}25 & \hspace{0pt}KEY-12C-5 five runners & \hspace{0pt}time
cell & \hspace{0pt}candidate & \hspace{0pt}A00 Astra &
\hspace{0pt}signed or partly signed & \hspace{0pt}RV-KEY13 AstraR &
\hspace{0pt}C9 & \hspace{0pt}same (result) & \hspace{0pt}n/a (result
only) \\
\hspace{0pt}26 & \hspace{0pt}KEY-12C-count counting theorem &
\hspace{0pt}counting & \hspace{0pt}candidate & \hspace{0pt}A00 Astra &
\hspace{0pt}signed or partly signed & \hspace{0pt}RV-KEY13 AstraR &
\hspace{0pt}C2 & \hspace{0pt}close & \hspace{0pt}done (Puck: agree) \\
\hspace{0pt}27 & \hspace{0pt}KEY-13 six runners & \hspace{0pt}time cell
& \hspace{0pt}candidate & \hspace{0pt}A00 Astra & \hspace{0pt}signed or
partly signed & \hspace{0pt}SIGN-KEY13-AstraR & \hspace{0pt}C9 &
\hspace{0pt}same (result) & \hspace{0pt}n/a (result only) \\
\hspace{0pt}28 & \hspace{0pt}KEY-14 seven runners & \hspace{0pt}time
cell & \hspace{0pt}candidate & \hspace{0pt}A00 Astra &
\hspace{0pt}signed or partly signed & \hspace{0pt}RV-KEY14 AstraR (seats
zip) & \hspace{0pt}C9 & \hspace{0pt}same (result) & \hspace{0pt}n/a
(result only) \\
\hspace{0pt}29 & \hspace{0pt}KEY-15 permitted modulus k/(Nq) &
\hspace{0pt}time cell & \hspace{0pt}candidate & \hspace{0pt}A00 Astra &
\hspace{0pt}signed or partly signed & \hspace{0pt}RV-KEY15 AstraR (seats
zip) & \hspace{0pt}C3 & \hspace{0pt}close & \hspace{0pt}done (Puck:
partial; moved to close) \\
\hspace{0pt}30 & \hspace{0pt}KEY-16 even-N 2N-exit family &
\hspace{0pt}boundary & \hspace{0pt}boundary / not adopted &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}RV-KEY16 AstraR (seats zip) & \hspace{0pt}X &
\hspace{0pt}searched-none & \hspace{0pt}done (Puck: agree) \\
\hspace{0pt}31 & \hspace{0pt}KEY-17 reader Meter / 2N grid / Dispatch &
\hspace{0pt}terminal & \hspace{0pt}equivalent / embedded (EQ) &
\hspace{0pt}A00 Astra & \hspace{0pt}signed & \hspace{0pt}KEY-17 signoff
& \hspace{0pt}- & \hspace{0pt}close & \hspace{0pt}done (Puck: agree) \\
\hspace{0pt}32 & \hspace{0pt}KEY-18..20 eight-, nine- and ten-runner
templates & \hspace{0pt}time cell & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}unsigned & \hspace{0pt}none (TEST) &
\hspace{0pt}X & \hspace{0pt}no-formula & \hspace{0pt}pending (no second
check) \\
\hspace{0pt}33 & \hspace{0pt}KEY-22 Σ \textgreater{} H descent &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}unsigned & \hspace{0pt}none (TEST) &
\hspace{0pt}- & \hspace{0pt}close & \hspace{0pt}done (confirmed) \\
\hspace{0pt}34 & \hspace{0pt}KEY-22S1/23 weighted box and shift grid &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}unsigned &
\hspace{0pt}SIGN-REBUILD-19 & \hspace{0pt}X & \hspace{0pt}no-formula &
\hspace{0pt}pending (no second check) \\
\hspace{0pt}35 & \hspace{0pt}KEY-35 lift\_all &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-KEY33-35 §2.1 & \hspace{0pt}- & \hspace{0pt}close &
\hspace{0pt}done (Puck: agree) \\
\hspace{0pt}36 & \hspace{0pt}KEY-39 same-N replacement re-attach &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-KEY36-39 & \hspace{0pt}- & \hspace{0pt}searched-none &
\hspace{0pt}done (Puck: agree) \\
\hspace{0pt}37 & \hspace{0pt}KEY-42 same-window handoff 28 → 17 &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-KEY40-42 & \hspace{0pt}- & \hspace{0pt}no-formula &
\hspace{0pt}pending (no second check) \\
\hspace{0pt}38 & \hspace{0pt}KEY-46 relation-ladder exit &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-KEY46-48 (+R2, R3) & \hspace{0pt}- &
\hspace{0pt}no-formula & \hspace{0pt}pending (no second check) \\
\hspace{0pt}39 & \hspace{0pt}KEY-48 phase junction &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-KEY46-48 (+R2, R3 six) & \hspace{0pt}- &
\hspace{0pt}no-formula & \hspace{0pt}pending (no second check) \\
\hspace{0pt}40 & \hspace{0pt}KEY-50/51 weighted and corrected exits &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-KEY49-51 (+INCL-49S, R2) & \hspace{0pt}- &
\hspace{0pt}no-formula & \hspace{0pt}pending (no second check) \\
\hspace{0pt}41 & \hspace{0pt}KEY-52 FirstValid routing framework &
\hspace{0pt}route & \hspace{0pt}equivalent / embedded (EQ) &
\hspace{0pt}A00 Astra & \hspace{0pt}signed &
\hspace{0pt}SIGN-KEY52-54-PARITY; SIGN-FB5-R2-KEY52-54P (order, stable)
& \hspace{0pt}- & \hspace{0pt}no-formula & \hspace{0pt}pending (no
second check) \\
\hspace{0pt}42 & \hspace{0pt}KEY-53 valid-strip common safe grid point &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-KEY52-54-PARITY & \hspace{0pt}- &
\hspace{0pt}no-formula & \hspace{0pt}pending (no second check) \\
\hspace{0pt}43 & \hspace{0pt}KEY-56..58 Peak / Handoff / Join &
\hspace{0pt}boundary & \hspace{0pt}boundary / not adopted &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-KEY56-58 (+R2) & \hspace{0pt}X & \hspace{0pt}no-formula
& \hspace{0pt}pending (no second check) \\
\hspace{0pt}44 & \hspace{0pt}KEY-60 earliest lonely time &
\hspace{0pt}terminal & \hspace{0pt}equivalent / embedded (EQ) &
\hspace{0pt}A00 Astra & \hspace{0pt}signed & \hspace{0pt}SIGN-KEY60
(+R2, R3) & \hspace{0pt}- & \hspace{0pt}close & \hspace{0pt}done
(confirmed) \\
\hspace{0pt}45 & \hspace{0pt}KEY-59/70/72/73 sub-table lift-back &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A00 Astra & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-KEY59 (+R2, R3); SIGN-KEY69-73 (+R2) & \hspace{0pt}- &
\hspace{0pt}no-formula & \hspace{0pt}pending (no second check) \\
\hspace{0pt}46 & \hspace{0pt}KEY-79 top-row replacement WG &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}A03 Hesper (WG) + A00 Astra (Relay79) & \hspace{0pt}signed
or partly signed & \hspace{0pt}SIGN-KEY79-WG; SIGN-KEY79-82 (+R2) &
\hspace{0pt}- & \hspace{0pt}no-formula & \hspace{0pt}pending (no second
check) \\
\hspace{0pt}47 & \hspace{0pt}KEY-82A First(1,Nu) & \hspace{0pt}time cell
& \hspace{0pt}candidate & \hspace{0pt}A00 Astra & \hspace{0pt}signed or
partly signed & \hspace{0pt}SIGN-KEY82AB & \hspace{0pt}C4 &
\hspace{0pt}close & \hspace{0pt}done (confirmed) \\
\hspace{0pt}48 & \hspace{0pt}KEY-82B top-row window pick &
\hspace{0pt}time cell & \hspace{0pt}candidate & \hspace{0pt}A00 Astra &
\hspace{0pt}signed or partly signed & \hspace{0pt}SIGN-KEY82AB &
\hspace{0pt}C4 & \hspace{0pt}close & \hspace{0pt}done (Puck: agree) \\
\hspace{0pt}49 & \hspace{0pt}FB-7 primitive lift & \hspace{0pt}normalise
& \hspace{0pt}equivalent / embedded (EQ) & \hspace{0pt}Fable &
\hspace{0pt}signed & \hspace{0pt}SIGN-FB7 (+R2) & \hspace{0pt}- &
\hspace{0pt}same & \hspace{0pt}done (confirmed) \\
\hspace{0pt}50 & \hspace{0pt}FB-9 free-top counting &
\hspace{0pt}counting & \hspace{0pt}candidate & \hspace{0pt}Fable &
\hspace{0pt}signed or partly signed & \hspace{0pt}SIGN-FB9 (+R2) &
\hspace{0pt}C5 & \hspace{0pt}close & \hspace{0pt}done (Puck: agree) \\
\hspace{0pt}51 & \hspace{0pt}FB-10 shift lemma top\_shift &
\hspace{0pt}reduction-lift & \hspace{0pt}research history &
\hspace{0pt}Fable & \hspace{0pt}signed or partly signed &
\hspace{0pt}SIGN-FB10 (+R2) & \hspace{0pt}- & \hspace{0pt}close &
\hspace{0pt}done (Puck: agree); reclassification split \\
\hspace{0pt}52 & \hspace{0pt}E2 endpoint engine & \hspace{0pt}terminal &
\hspace{0pt}equivalent / embedded (EQ) & \hspace{0pt}A03 Hesper &
\hspace{0pt}signed & \hspace{0pt}SIGN-TFN-ENGINE-E2 & \hspace{0pt}- &
\hspace{0pt}same & \hspace{0pt}done (confirmed) \\
\hspace{0pt}53 & \hspace{0pt}AB45.small\_pass & \hspace{0pt}time cell &
\hspace{0pt}candidate & \hspace{0pt}A00-R & \hspace{0pt}signed or partly
signed & \hspace{0pt}SIGN-AB45-G-AB88 & \hspace{0pt}C6 &
\hspace{0pt}same & \hspace{0pt}done (confirmed) \\
\hspace{0pt}54 & \hspace{0pt}AB170 two six-runner families &
\hspace{0pt}time cell & \hspace{0pt}research history & \hspace{0pt}A00-R
& \hspace{0pt}signed or partly signed & \hspace{0pt}SIGN-AB170-G &
\hspace{0pt}C11 & \hspace{0pt}searched-none & \hspace{0pt}done (Puck:
agree) \\
\hspace{0pt}55 & \hspace{0pt}AB Chain A sum bound & \hspace{0pt}boundary
& \hspace{0pt}boundary / not adopted & \hspace{0pt}Astra B (debate scene
045) & \hspace{0pt}unsigned & \hspace{0pt}none (two-seat TEST) &
\hspace{0pt}X & \hspace{0pt}close & \hspace{0pt}done (confirmed; Puck
confirms the correction) \\
\hspace{0pt}56 & \hspace{0pt}R48 conditional TF-N & \hspace{0pt}boundary
& \hspace{0pt}boundary / not adopted & \hspace{0pt}A00 Astra &
\hspace{0pt}unsigned & \hspace{0pt}not A00-R: A00 R48 FINAL RULING
32c96e76 (old ruling, "v19a PROOF") & \hspace{0pt}X &
\hspace{0pt}no-formula & \hspace{0pt}pending (no second check) \\
\end{longtable}

\endgroup

\subsection{Appendix B · Gaps list}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Source files (resolved in v0.3).} The Fable reply behind G1
  (02), C6 (12) and the gate reading G2 of C5 (11) is now held in the
  original (MAGIC-CUBE-INTEGRATION-Fable.md, d3e7c7c3\ldots\allowbreak{}8ce22a52;
  file time 2026-12-31 22:17, relayed 22:18), supplied by the seat
  2027-01-03 and archived (commit 3ef1d417). Fable\textquotesingle s
  statements about Fable\textquotesingle s own entries (02, 11, 12, 49,
  50, 51) are not independent checks.
\item
  \textbf{No non-author rebuild found:} 33 (only A03, the Lean author),
  46 (WG: only the A00-R check during sign-off), 51 (no replay named),
  55 (no Lean), 56 (A03 both patched and compiled).
\item
  \textbf{Cube cells without sign-off.} 01\textendash{}05, 07, 08, 12 have no
  sign-off; 06 and 09 only in part; no cube implementation (route.py
  cells, MC11.* modules, Distribution.lean) has an A00-R sign-off.
\item
  \textbf{MC1.1 zip 261220b5 archived late.} It was filed on 2027-01-03
  01:41 +08 (commit ce201002), three days after the cells were built
  (2026-12-31); before that the evidence for C1\textendash{}C6 and G1 rested on an
  uploaded copy and a working-log line.
\item
  \textbf{Formulas not extracted.} 13, 15, 16, 17 (PT-019 Appendix A:
  "details to be supplied"); 14 (choice of k); 18 (explicit a/D); 22,
  23, 32, 34, 37\textendash{}40, 42, 43, 45, 46, 56 (no formula in PT-019 Appendix
  A).
\item
  \textbf{Examples to be supplied (※):} 13, 15, 16, 20, 21, 22, 23, 32,
  34, 35, 36, 37, 38, 39, 40, 42, 43, 45, 56 (the reason is given in
  each entry). Added in v0.2, several for part of the statement only:
  14, 17, 18, 19, 33, 41, 55.
\item
  \textbf{Replay actor not named:} 43, 44 (commit); 28, 45, 47, 48, 49,
  50 (actor ※).
\item
  \textbf{Record details:} 26 (theorem names not itemised); 32, 52 (Lean
  version ※); 43 (reviewer of RV-K5658 ※); 23 (who decided the stop-loss
  ※); 06 and 44 (MC1.1 Status.md does not state N for the (1,3,4,7)
  example; Fable\textquotesingle s original gives it as the N = 4
  control input).
\item
  \textbf{Literature.} Puck\textquotesingle s second check covered 23 of
  the 38 items of the Hesper pass; the 15 no-formula items still have no
  second check; 19 not re-checked; 25, 27, 28 constructions not
  compared; {[}L14{]}, {[}L15{]}, {[}L20{]} theorem or lemma numbers
  unconfirmed; {[}L9{]} title ※; selection rule stated in the abstract
  (host, 2027-01-03).
\item
  \textbf{Replies.} A00\textquotesingle s attached reply file was not
  downloaded (its text reached the group through the courier).
\end{enumerate}

\subsection{Appendix C · Glossary and seats}

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.1558}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.8342}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Term
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning here
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}N & \hspace{0pt}Total number of runners, including the one
standing still. The literature\textquotesingle s n or k usually counts
moving runners. \\
\hspace{0pt}V, W, U & \hspace{0pt}A table (list) of speeds; U is the
normalised table abs(v)/g with g the gcd. \\
\hspace{0pt}row & \hspace{0pt}One speed of the list; the list is written
one speed per row. \\
\hspace{0pt}legal input & \hspace{0pt}A count N ≥ 2 and a list of N − 1
nonzero integer speeds (PT-019 §1.1). A list with N speeds for the same
N is a control input, not a legal input. \\
\hspace{0pt}PT-019 group & \hspace{0pt}The seats and host who worked on
PT-019 (the "table" of the records). \\
\hspace{0pt}safe time, D3 & \hspace{0pt}A time t = a/D at which every
runner is at distance ≥ 1/N; checked by the margins N·z − D ≥ 0
(§3.1). \\
\hspace{0pt}Magic Cube, MC1.0 / MC1.1 & \hspace{0pt}The PT-019 program
of cells that propose candidate times in a fixed order; MC1.1-rc1 is the
version in the PT-019 preprint. \\
\hspace{0pt}cell (R1\textendash{}R5, C1\textendash{}C6, G1) & \hspace{0pt}One rule of the
cube. G1 is used only in the alternative "gates" order. \\
\end{longtable}

\endgroup

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.1749}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.5993}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.2158}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Seat
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Function in this paper
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Self-reported model label ※
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}Chin Sook Ling (Tuzi) & \hspace{0pt}Host; accountable
author; decisions on scope, adoption and release & \hspace{0pt}\textemdash{} \\
\hspace{0pt}A00 Astra & \hspace{0pt}Author of the main line; proposer of
most entries & \hspace{0pt}GPT-6 \\
\hspace{0pt}A00-R & \hspace{0pt}Sign-off (final judgment split off from
A00 for workload; A00 reads A00-R\textquotesingle s rulings, §2 item 2);
Lean author of 53, 54 & \hspace{0pt}a separate conversation in the same
model family as A00, in the same project; label "GPT-6 (Codex)" \\
\hspace{0pt}A02 Opus & \hspace{0pt}Refuter; §10; Lean skeleton of 56 &
\hspace{0pt}Claude Opus 5.5 \\
\hspace{0pt}A03 Hesper & \hspace{0pt}Drafting, evidence table,
literature check, most rebuilds; Lean author of 33, 46 (WG), 52 &
\hspace{0pt}Hark (platform); model not recorded \\
\hspace{0pt}A08 Puck & \hspace{0pt}Courier; literature check (19 items)
and second literature check (23 items of the Hesper pass); non-author
rebuilds (34, 52, and others) & \hspace{0pt}Grok Bot \\
\hspace{0pt}Fable & \hspace{0pt}Second main line (49\textendash{}51; gates G1, G2,
G3 in Fable\textquotesingle s reply of 2026-12-31); language and
attribution review & \hspace{0pt}Claude Fable 5.2 \\
\hspace{0pt}A09 GLM, A04 Kimi, Sol & \hspace{0pt}Refutations cited in
entries 05, 20 (GLM), 18 (Kimi), 31 (Sol) & \hspace{0pt}GLM-5.3; Kimi
K3.1; GPT-6.2 \\
\end{longtable}

\endgroup

Labels are as listed in PT-HAI v1.4 Appendix D and are self-reports, not
confirmed against session pages (※).

\subsection{Appendix D · Data for Figure 1 (stage × type)}

Stage is the evidence table\textquotesingle s column; integration
follows §3.1.

\emph{Table D.1. Stage × integration (56 entries; each entry counted
once).}

\begingroup\scriptsize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1549}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1370}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1637}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1231}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1637}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1637}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.0839}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
stage
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
in cube (Y)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
equivalent / embedded (EQ)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
candidate
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
research history
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
boundary / not adopted
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
total
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}normalise & \hspace{0pt}0 & \hspace{0pt}1 & \hspace{0pt}0 &
\hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}1 \\
\hspace{0pt}route & \hspace{0pt}0 & \hspace{0pt}1 & \hspace{0pt}0 &
\hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}1 \\
\hspace{0pt}time cell & \hspace{0pt}11 & \hspace{0pt}0 & \hspace{0pt}9 &
\hspace{0pt}4 & \hspace{0pt}0 & \hspace{0pt}24 \\
\hspace{0pt}terminal & \hspace{0pt}1 & \hspace{0pt}3 & \hspace{0pt}0 &
\hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}4 \\
\hspace{0pt}reduction-lift & \hspace{0pt}0 & \hspace{0pt}0 &
\hspace{0pt}1 & \hspace{0pt}18 & \hspace{0pt}0 & \hspace{0pt}19 \\
\hspace{0pt}counting & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}2 &
\hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}2 \\
\hspace{0pt}boundary & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}0 &
\hspace{0pt}0 & \hspace{0pt}5 & \hspace{0pt}5 \\
\hspace{0pt}total & \hspace{0pt}12 & \hspace{0pt}5 & \hspace{0pt}12 &
\hspace{0pt}22 & \hspace{0pt}5 & \hspace{0pt}56 \\
\end{longtable}

\endgroup

\emph{Table D.2. Stage × literature (both passes; same includes the
three "same (result)" entries).}

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2559}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1212}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.1385}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2559}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2186}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
stage
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
same
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
close
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
searched-none
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
no-formula
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}normalise & \hspace{0pt}1 & \hspace{0pt}0 & \hspace{0pt}0 &
\hspace{0pt}0 \\
\hspace{0pt}route & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}0 &
\hspace{0pt}1 \\
\hspace{0pt}time cell & \hspace{0pt}6 & \hspace{0pt}13 & \hspace{0pt}1 &
\hspace{0pt}4 \\
\hspace{0pt}terminal & \hspace{0pt}1 & \hspace{0pt}3 & \hspace{0pt}0 &
\hspace{0pt}0 \\
\hspace{0pt}reduction-lift & \hspace{0pt}0 & \hspace{0pt}10 &
\hspace{0pt}1 & \hspace{0pt}8 \\
\hspace{0pt}counting & \hspace{0pt}0 & \hspace{0pt}2 & \hspace{0pt}0 &
\hspace{0pt}0 \\
\hspace{0pt}boundary & \hspace{0pt}0 & \hspace{0pt}1 & \hspace{0pt}2 &
\hspace{0pt}2 \\
\hspace{0pt}total & \hspace{0pt}8 & \hspace{0pt}29 & \hspace{0pt}4 &
\hspace{0pt}15 \\
\end{longtable}

\endgroup

\emph{Table D.3. Stage × sign-off status (A00-R record; internal
label).}

\begingroup\footnotesize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1728}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1826}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1826}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1425}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1826}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1267}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
stage
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
cube: underlying theorem signed
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
cube: partly signed
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
EQ: signed
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
N: signed or partly signed
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
unsigned
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}normalise & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}1 &
\hspace{0pt}0 & \hspace{0pt}0 \\
\hspace{0pt}route & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}1 &
\hspace{0pt}0 & \hspace{0pt}0 \\
\hspace{0pt}time cell & \hspace{0pt}2 & \hspace{0pt}1 & \hspace{0pt}0 &
\hspace{0pt}10 & \hspace{0pt}11 \\
\hspace{0pt}terminal & \hspace{0pt}0 & \hspace{0pt}1 & \hspace{0pt}3 &
\hspace{0pt}0 & \hspace{0pt}0 \\
\hspace{0pt}reduction-lift & \hspace{0pt}0 & \hspace{0pt}0 &
\hspace{0pt}0 & \hspace{0pt}17 & \hspace{0pt}2 \\
\hspace{0pt}counting & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}0 &
\hspace{0pt}2 & \hspace{0pt}0 \\
\hspace{0pt}boundary & \hspace{0pt}0 & \hspace{0pt}0 & \hspace{0pt}0 &
\hspace{0pt}3 & \hspace{0pt}2 \\
\hspace{0pt}total & \hspace{0pt}2 & \hspace{0pt}2 & \hspace{0pt}5 &
\hspace{0pt}32 & \hspace{0pt}15 \\
\end{longtable}

\endgroup

\emph{Table D.4. Node lists for Figure 1 (each entry listed once; 56 in
all).}

\begingroup\small

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.3407}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.6493}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
node
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
entries
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}normalise & \hspace{0pt}49 \\
\hspace{0pt}route & \hspace{0pt}41 \\
\hspace{0pt}time cells in the cube & \hspace{0pt}01, 02, 03, 04, 05, 07,
08, 09, 10, 11, 12 \\
\hspace{0pt}terminal (counted once) & \hspace{0pt}06 (solid); 31, 44, 52
(dashed, embedded) \\
\hspace{0pt}acceptance & \hspace{0pt}D3 on the given input \\
\hspace{0pt}reduction loops (back arrows) & \hspace{0pt}13, 15, 16, 17,
20, 21, 24, 33, 34, 35, 36, 37, 38, 39, 40, 42, 45, 46, 51 \\
\hspace{0pt}counting side branch & \hspace{0pt}26, 50; the fixed-N
results 25, 27, 28 (stage: time cell; drawn here only) \\
\hspace{0pt}time cells outside the cube & \hspace{0pt}14, 18, 22, 23,
29, 32, 47, 48, 53, 54 \\
\hspace{0pt}grey zone & \hspace{0pt}19, 30, 43, 55, 56 \\
\hspace{0pt}open edge & \hspace{0pt}"no cell is guaranteed to hit every
input" \textemdash{} WHY OPEN \\
\end{longtable}

\endgroup

\subsection{Appendix E · Data for Figure 2 (five dates per entry)}

Date and time (+08) of each of the five events; the in-file date of the
earliest record is given with the archive filing time beside it. "n/a" =
not in the cube.

\begingroup\scriptsize

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.0423}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1535}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1535}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1219}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1347}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1535}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1087}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 14\tabcolsep) * \real{0.1219}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
① earliest record (in-file date)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
filed in archive (+08)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
② earliest Lean pass
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
③ non-author rebuild
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
④ A00-R sign-off
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
⑤ cube entry
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
filed before A00-R opened (2026-12-27 11:12)?
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\hspace{0pt}01 & \hspace{0pt}2026-12-31 & \hspace{0pt}2027-01-01 00:00 &
\hspace{0pt}2026-12-31 & \hspace{0pt}2026-12-31 22:56 & \hspace{0pt}\textemdash{}
(no sign-off) & \hspace{0pt}2026-12-31 & \hspace{0pt}no \\
\hspace{0pt}02 & \hspace{0pt}2026-12-31 22:18 (relay; original file time
22:17) & \hspace{0pt}2027-01-03 03:48 (commit 3ef1d417) &
\hspace{0pt}2026-12-31 & \hspace{0pt}2026-12-31 23:52 & \hspace{0pt}\textemdash{}
(no sign-off) & \hspace{0pt}2026-12-31 & \hspace{0pt}no \\
\hspace{0pt}03 & \hspace{0pt}2026-12-31 & \hspace{0pt}2027-01-01 00:00 &
\hspace{0pt}2026-12-31 & \hspace{0pt}2026-12-31 22:56 & \hspace{0pt}\textemdash{}
(no sign-off) & \hspace{0pt}2026-12-31 & \hspace{0pt}no \\
\hspace{0pt}04 & \hspace{0pt}2026-12-31 & \hspace{0pt}2027-01-01 00:00 &
\hspace{0pt}2026-12-31 & \hspace{0pt}2026-12-31 22:56 & \hspace{0pt}\textemdash{}
(no sign-off) & \hspace{0pt}2026-12-31 & \hspace{0pt}no \\
\hspace{0pt}05 & \hspace{0pt}2026-12-31 & \hspace{0pt}2027-01-01 00:00 &
\hspace{0pt}2026-12-31 & \hspace{0pt}2026-12-31 22:56 & \hspace{0pt}\textemdash{}
(no sign-off) & \hspace{0pt}2026-12-31 & \hspace{0pt}no \\
\hspace{0pt}06 & \hspace{0pt}2026-12-31 & \hspace{0pt}2027-01-01 00:00 &
\hspace{0pt}2026-12-31 & \hspace{0pt}2026-12-31 22:56 &
\hspace{0pt}2026-12-27/28 (equivalent results only; cell unsigned) &
\hspace{0pt}2026-12-31 & \hspace{0pt}no \\
\hspace{0pt}07 & \hspace{0pt}2026-12-28 & \hspace{0pt}2026-12-28 13:59
(inside KEY-52..54 bundle) & \hspace{0pt}2026-12-31 &
\hspace{0pt}2026-12-31 23:52 & \hspace{0pt}2026-12-27 (KEY-17 part only;
cell unsigned) & \hspace{0pt}2026-12-31 & \hspace{0pt}no \\
\hspace{0pt}08 & \hspace{0pt}2026-12-31 & \hspace{0pt}2027-01-01 00:00 &
\hspace{0pt}2026-12-31 & \hspace{0pt}2026-12-31 22:57 & \hspace{0pt}\textemdash{}
(no sign-off) & \hspace{0pt}2026-12-31 & \hspace{0pt}no \\
\end{longtable}

\endgroup

\subsection{Appendix F · Version history}

Changes from v0.4-rc, after the East screening round (Neon A01, Kimi
A04, DeepSeek A05, GLM A09, Qwen A10): stale version strings and
placeholders removed (§11, §12, Appendix A); the ④ mark of 34 removed
from Figure 2 and Appendix E (its record covers TEST only), with the
blank count of §6 recounted; the §9 note on 33, 46 and 52 corrected (52
has a non-author rebuild by Puck); Appendix D.4 lists each entry once;
Appendix B item 4 gives the right day gap; the abstract spells out which
28 close entries were reclassified and how the 56 split between the
literature passes; and, by decision of 2027-01-03,
Opus\textquotesingle s proposals 1 (the training sentence, §1) and 6
(one sentence naming the families not among the 56, §2) are applied and
proposal 4 is carried out on five random rows, all PASS, with the
remaining rows stated as a limit (§12). Changes from v0.3: the
first-record file and hash wording of entries 01, 03\textendash{}07 and 34 is
corrected against the public hash list (evidence table v0.3; no hash
value changed, only which file each hash belongs to and where the file
sits in the archive); the public hash list is named in §1 and §12, and
the insertion note of §10 records it. Changes of v0.3 from v0.2, kept:
the language and attribution review by Fable applied (wording, clarity
and attribution; Fable is not independent for entries 02, 11, 12, 49, 50
and 51); the original of the Fable reply behind G1\textendash{}G3 is now archived,
so entries 02 and 12 cite it instead of an extract; Puck (A08) has made
the second literature check of the 23 close and searched-none entries of
the Hesper pass, and item 29 moves from searched-none to close; two
further seats (Qwen, DeepSeek) reclassified the 28 close entries under
written criteria, and all 28 stay close (§8.7). Which of
Opus\textquotesingle s seven proposals in §10 are applied is stated in
the insertion note of §10. v0.2 changes (figures, §10, seven worked
examples, the 41-entry proportion) are kept. v0.5 (2027-01-03) applies
the West screening round (A00 Astra, A00-R, Sol, Opus A02, Fable, Xiaoji
A06, Puck A08; Bill not asked, host decision): entries 28 (scope of the
modulus list, with a counterexample), 29 (failure condition was
reversed), 30 (the wall sentence was reversed), 31 (reflection wording)
and 53 (positive speeds) corrected; §2 item 2 states why A00-R exists
(host, 2027-01-03) and Appendix C (seats table, row A00-R) likewise; §2
item 6 aligned with the public hash list; Figure 1 label; §10 note lists
which "before release" steps were done; §8.7 and the abstract table note
the criteria and the 28 reclassified entries; evidence table v0.4 with
the final literature classes. v0.5.1 (2027-01-03) rewords one sentence
of the abstract, in both abstracts of §0 and in the matching sentence of
§1, at the request of the Hexagon moderator: worked examples are given
where available (19 entries have none, Appendix B item 6), failures or
gaps where recorded (no minimality is claimed; entries 25, 27 and 49
record no failure or gap), and dates where available. Nothing else
changed.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

TF-N OPEN · WHY OPEN · v0.5.1

\end{document}